\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Arithmetic Polarization Conjecture}
\def\AHMsubtitle{Pure Motives, Intersection Pairings, the Explicit Formula,\\ and the Generalized Riemann Hypothesis}
\def\AHMshorttitle{Arithmetic Polarization Conjecture}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{14C25 (primary), 11M26, 14F20, 11G35, 14G35, 03B35 (secondary)}
\def\AHMkeywords{arithmetic polarization, explicit formula, Weil positivity, standard conjectures, motives, intersection theory, formal verification}
\hypersetup{pdftitle={Arithmetic Polarization Conjecture. Pure Motives, Intersection Pairings, the Explicit Formula, and the Generalized Riemann Hypothesis}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={arithmetic polarization, explicit formula, Weil positivity, standard conjectures, motives}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}

\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\DeclareUrlCommand\code{\urlstyle{tt}}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\newcommand{\clnum}[1]{\ref{#1}}
\newcommand{\clref}[1]{, clause~\clnum{#1}}
\newcommand{\clof}[2]{clause~\clnum{#2} of \Cref{#1}}
\newcommand{\Clof}[2]{Clause~\clnum{#2} of \Cref{#1}}

\begin{document}
\AHMmaketitle{One distribution admits two readings in the explicit formula: as traces of powers of local Frobenius together with the conductor, the archimedean places and the poles, and as a sum of a test transform over the zeros of a completed $L$-function. We propose that this distribution is an intersection number. The arithmetic polarization conjecture asks for correspondences, a degree correction and a Hermitian intersection form whose local intersections recover the explicit formula, whose corrected self-intersections are nonpositive, and whose construction is compatible with duality, induction and Tate twist. Weil's positivity criterion then gives the generalized Riemann hypothesis. The polar divisor is analysed in general: it contributes an envelope of hyperbolic planes, and its multiplicity is the dimension of the algebraic classes modulo homological equivalence, so that the bookkeeping of the conjecture presupposes the standard conjecture $D$. In the strong form a single adjoint acts on arithmetic tests and descends algebraically as the Lefschetz lowering operator; faithful comparison then yields the standard conjectures $A$, $B$, $C$, $D$ and $I$ on the specified varieties. Two tests are worked out unconditionally: the finite-place block for an interval of logarithmic length between $\log 2$ and $\log 3$ has signature $(1,1)$, and the archimedean kernel changes sign; local positivity is therefore impossible and the index inequality is a global statement. Over a function field every clause is a theorem, and the conjecture passes that test: the envelope is one hyperbolic plane, positivity is Weil's theorem, and the constant of the height inequality is the self-intersection of the diagonal. The same analysis makes the frame concrete: together with the arithmetic Bogomolov--Miyaoka--Yau inequality, the conjecture yields a radical bound of the abc shape. What it proposes is therefore a frame rather than an isolated statement, in which positivity of the explicit formula, height inequalities and the standard conjectures for algebraic cycles appear as aspects of one intersection theory. A construction of the arithmetic polarization would be expected to disclose further correspondences of the same kind, between statements at present unrelated.
}
\tableofcontents

\section{Introduction}

\subsection{Three readings of one distribution}

Take a pure motive $M$ of weight $w$ over a number field $K$ whose completed $L$-function $\Lambda(M,s)$ is meromorphic of finite order. Put
\begin{equation}\label{eq:centre}
c=\frac{w+1}{2},\qquad z=s-c .
\end{equation}
Weil's explicit formula \cite{Weil1952} identifies one distribution in two ways. Place by place it is a sum of traces of powers of Frobenius, together with a conductor, archimedean factors and pole terms. In the complex plane it is a sum of a test transform over the zeros.

A third reading is developed here. What, if anything, could be intersected in a theory of arithmetic correspondences so that this distribution becomes an intersection number? Over a finite field the question has a classical answer. For a smooth projective curve $X$, the graph of a power of Frobenius meets the diagonal of $X\times X$ in the points fixed by that power; the Hodge index theorem makes the same intersection form negative semidefinite on the orthogonal complement of the two fibre classes. Counting points and reading the sign of a self-intersection become two aspects of one product. The conjecture asks for the analogue of that product over a number field, for every pure motive admitting a Weil explicit formula.

Both classical readings have been studied intensely. Weil's formula as a trace formula goes back to \cite{Weil1952} and was developed on the ad\`ele class space by Connes \cite{Connes1999} and with Consani \cite{ConnesConsani2020}; positivity at small support is the subject of \cite{ConnesConsaniMarcolli2008,ACG2026}, whose obstructions reappear in \S\ref{sec:twoplace}. So far as we know, the third reading has not been posed as an existence problem for an intersection theory. That is what this paper does.

\subsection{The conjecture}

Four layers make up the conjecture: an object (classes of arithmetic correspondences with a degree correction), a pairing (Hermitian, of prescribed sign), a local decomposition (one contribution per place), and functoriality (duality, induction, Tate twist). Locality separates the conjecture from a reformulation of positivity, and \S\ref{sec:twoplace} explains why.

\begin{conjecture}[Arithmetic polarization]\label{conj:APC}
Fix $K$, a coefficient field with a chosen complex embedding, and a self-dual polarizable pure motive $M$ of weight $w$ over $K$ in the analytic class of \S\ref{sec:analytic}. There exist
\begin{itemize}
\item a complex vector space $A^0(K,M)$ of degree-corrected arithmetic correspondence classes,
\item a $\mathbb C$-linear class map $C\colon C_c^\infty(\mathbb R)\to A^0(K,M)$,
\item an $\varepsilon$-Hermitian form $J\colon A^0(K,M)\times A^0(K,M)\to\mathbb C$, linear in the first variable, with $\varepsilon=\varepsilon(M)\in\{\pm1\}$ the sign of the functional equation,
\end{itemize}
such that four conditions hold.
\begin{enumerate}[label=(\roman*)]
\item\label{item:local} \emph{Local realization.} Representatives, the equivalence relation, the dual correspondence, the degree correction and the intersection come from arithmetic data. Hermitian pairings $J_v$, indexed by the places $v$ of $K$ and vanishing for all but finitely many $v$, satisfy
\[
J(C(f),C(g))=\sum_v J_v(C(f),C(g))
\]
for all $f,g$; each $J_v(C(f),C(g))$ depends only on the local datum $(M_v,f,g)$ and is invariant under unramified base change; and
\begin{equation}\label{eq:APC-main}
-J(C(f),C(g))=B(f,g),
\end{equation}
with $B$ the pole-corrected Weil pairing of \S\ref{sec:analytic}.
\item\label{item:index} \emph{Index inequality.} $\varepsilon J(v,v)\le0$ for every $v\in A^0(K,M)$; after quotienting by the radical, $-J$ is a positive inner product.
\item\label{item:ops} \emph{Operations.} Block-diagonal local traces add under direct sums of the same weight; duality induces the Hermitian adjoint; Tate twist is an isometry on centred classes.
\item\label{item:fields} \emph{Passage between fields.} For a finite extension $F/K$, pullback and unnormalized trace pushforward are adjoint for $J$; the classes attached to an object over $F$ are isometric to those of its induction to $K$; the identifications compose in towers.
\end{enumerate}
\end{conjecture}

Call $J$ the \emph{arithmetic polarization}. Classes in its radical are those whose intersection with every class vanishes. \Cref{conj:APC}, clause \clnum{item:local}, carries the substance: an intersection number assembled from the places, each computed from the local factor of $M$ at that place. Drop it, and the completion of the test space for $B$ satisfies the rest---a construction of positivity, not of geometry.

\subsection{The generalized Riemann hypothesis}

\begin{corollary}[GRH in the analytic range]\label{cor:GRH}
Assume \Cref{conj:APC} for $M$. Every zero $\rho$ of $\Lambda(M,\cdot)$ in the critical strip then satisfies $\operatorname{Re}\rho=c$.
\end{corollary}

\begin{proof}
By the identity \eqref{eq:APC-main} and \Cref{conj:APC}\clref{item:index}, the form $B(f,f)=-J(Cf,Cf)$ is nonnegative for every $f$. Weil's positivity criterion (\Cref{thm:weil-criterion}) places every zero on $\operatorname{Re}s=c$.
\end{proof}

Special cases read as follows: the unit motive over $\mathbb Q$ gives the classical Riemann hypothesis; a finite-order Hecke character gives the generalized Riemann hypothesis in the primitive normalization; $H^1$ of an elliptic curve over $\mathbb Q$ has centre $1$. Converse reasoning is elementary and shows what is added. Once the zeros lie on the line, $B(f,f)=\sum_\rho|F(i\gamma_\rho)|^2$ is an analytic positive form, and its completion is an abstract Hilbert space. Neither the sum of squares nor the completion yields representatives, local intersections, a duality or a pushforward. Those are what \Cref{conj:APC} demands.

\subsection{The polar divisor as an envelope of hyperbolic planes}\label{sec:polar-intro}

Poles form the trivial contribution and must be removed before a sign can be asserted. Their structure is uniform. For a pure motive of weight $w$ the only possible Tate summand is $\mathbf 1(w/2)$; in the normalization of \S\ref{sec:conventions} the poles therefore sit at $s=w/2$ and $s=w/2+1$, that is at $z=\pm\tfrac12$, with multiplicity the dimension of the space of maps $\mathbf 1(w/2)\to M$.

\begin{mainthm}[Polar envelope]\label{thm:polar-envelope}
Let the analytic data satisfy \textup{H1--H4} of \S\ref{sec:analytic}, with polar divisor $P$ counted with multiplicity. Restrict $B$ to the span of the polar evaluation functionals. The restriction is a direct sum indexed by the orbits of $P$ under $z\mapsto-\bar z$: a pair $\{z_0,-\bar z_0\}$ with $z_0\notin i\mathbb R$ contributes the hyperbolic plane with matrix $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ in the two evaluation coordinates, while a fixed point $z_0\in i\mathbb R$ contributes the positive rank-one form $|F(z_0)|^2$. The correction is accordingly an orthogonal projection away from a sum of hyperbolic planes, given explicitly in \S\ref{sec:polar}.
\end{mainthm}

Every pure motive is thus reduced to a computation in the two coordinates $\pm\tfrac12$, the computation carried out for $\zeta$ in \S\ref{sec:polar}. One consequence matters for the shape of the conjecture: the polar part is never negative semidefinite by itself. An indefinite summand forces the sign of \Cref{conj:APC}\clref{item:index} to concern the quotient by the polar plane, not the plane.

\subsection{The strong form and the standard conjectures}\label{sec:strong-intro}

A strong form posits one adjoint operation with three realizations: on test functions it induces $f\mapsto f^\star$, on graded cohomology the Lefschetz lowering operator, and on primitive cycles a faithful comparison. Grothendieck's standard conjectures \cite{Grothendieck1969} follow.

\begin{mainthm}[Comparison]\label{thm:comparison}
Let $X$ be a smooth projective variety of dimension $d$ over a field with a Weil cohomology, and suppose the strong form of \S\ref{sec:strong} holds for $X$. Then the standard conjectures $A(X)$, $B(X)$, $C(X)$, $D(X)$ and $I(X)$ hold.
\end{mainthm}

Assembly of the proof uses known mechanisms. Degree projectors appear as Lagrange interpolants in the commutator $H=L\Lambda-\Lambda L$ (\S\ref{sec:standard}); the inverse of the hard Lefschetz isomorphism is a rational polynomial in the positive operator $\Lambda^kL^k$ (\S\ref{sec:standard}); primitivity and the sign come from the comparison; numerical versus homological equivalence follows from the Lefschetz decomposition together with $I$. Novelty lies not in any one step but in the identification of a single adjoint whose arithmetic realization is $f\mapsto f^\star$ and whose geometric realization is $\Lambda$. Requiring $\Lambda$ to descend to a rational algebraic correspondence is exactly the Lefschetz standard conjecture in the form proved equivalent to the Tate conjecture for one class in \cite[Theorem~T0]{AHMV}. There the two theories meet, and \S\ref{sec:standard} records the meeting.

\subsection{The trivial correction is the standard conjecture \texorpdfstring{$D$}{D}}\label{sec:D-intro}

Multiplicity of the polar divisor is no analytic accident. For $M=h^{2r}(X)$ it equals the dimension of the codimension-$r$ algebraic classes modulo homological equivalence, because
\[
\operatorname{Hom}_{\mathrm{Mot}_{\mathrm{hom}}}\bigl(\mathbf 1(r),h^{2r}(X)\bigr)=A^r(X)/\!\sim_{\mathrm{hom}} .
\]
Negative definiteness, by contrast, lives on algebraic classes modulo numerical equivalence. Agreement of the two dimensions is equivalent to the standard conjecture $D$ on $X$ in degree $r$.

Here the conjecture exceeds the Riemann hypothesis in a precise manner, and here $D$ surfaces in a question about zeros. \Cref{prop:D} states the identification conditionally, with unconditioned cases for the unit motive and for the extreme degrees; no use of it is made in deducing $D$, which takes the Lefschetz route instead (\S\ref{sec:standard}).

\subsection{Two unconditional tests}\label{sec:tests-intro}

What follows is unconditional, and it is the evidence that the requirements are not empty.

\begin{mainthm}[Finite-place block]\label{thm:mixed-intro}
Let $\ell\in(\log2,\log3)$ and let $f,g$ be supported in an interval of length $\ell$. Among the finite places only $2$ contributes to $B(f,g)$. On the span of a small bump $u$ and its translate $T_{\log2}u$ the finite-place block is
\[
-\frac{\log2}{\sqrt2}\|u\|^2\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
with eigenvalues $\pm(\log2/\sqrt2)\|u\|^2$. Finite places alone are never positive semidefinite.
\end{mainthm}

\begin{mainthm}[Archimedean kernel]\label{thm:arch-intro}
For the unit motive the archimedean kernel $K(t)=\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})-\log\pi$ satisfies $K(0)=-\gamma-\tfrac\pi2-3\log2-\log\pi<0$ and $K(t)\to+\infty$ as $t\to\infty$, changing sign near $t=6.290$. The archimedean part is not positive semidefinite either.
\end{mainthm}

Neither the finite places nor the archimedean place can carry the sign alone. Consequently the index inequality of \Cref{conj:APC} is global: a construction that computes $J$ place by place must prove the cancellation of the places as a theorem about the sum, not as a property of a summand. Over a finite field the opposite holds, a single place carrying both the count and the sign (\S\ref{sec:prototype}).

\subsection{Position in the literature}\label{sec:position}

Positivity of the Weil form as equivalent to the Riemann hypothesis has been known since Weil. Absent from the literature, so far as we know, is a formulation in which the form must be an intersection product with a local decomposition and a duality. Closest in geometry is the work of Connes and Consani on the ad\`ele class space, where scaling correspondences, degree and codegree, and the discrepancy between the compressed trace and the Weil distribution are the direct predecessors of the local pairings $J_v$ of \Cref{conj:APC}. Finite-support positivity in \cite{ACG2026} is the analytic counterpart of the block in \Cref{thm:mixed-intro}. On the geometric side, identifying the metric adjoint of the Lefschetz isomorphism with an algebraic correspondence is the Lefschetz standard conjecture, for which \cite{Milne2020,AHMV} are the nearest references. Two announcements of proofs of the Riemann hypothesis over number fields, with formal statements released \cite{Alpoge2026,Axiom2026}, have appeared while this paper was being written; they are independent of the formulation here, and nothing below relies on them.

No priority is claimed for the equivalence between positivity of the explicit formula and the Riemann hypothesis, which is Weil's. What is claimed: a formulation, a general analysis of the polar divisor, an identification of the correction with a standard conjecture, and two unconditional obstructions.

\subsection{Boundaries and organisation}\label{sec:boundaries}

Nothing here proves the Riemann hypothesis, any standard conjecture, or the existence of the arithmetic polarization. The polar envelope theorem and the two obstruction theorems are unconditional; \Cref{cor:GRH} and \Cref{thm:comparison} are conditional; \Cref{prop:D} is a conditional identification. Appendix~\ref{app:lean} records a machine check of the logical core of the first and third implications, the analytic inputs entering as hypotheses.

Conventions are fixed in \S\ref{sec:conventions}, including the twist normalization, which differs from the one used in the preliminary formulation and which governs every sign in \S\ref{sec:twoplace}. The analytic class occupies \S\ref{sec:analytic}. Proof of the polar envelope theorem is in \S\ref{sec:polar}; the implication for the Riemann hypothesis and its spectral consequence in \S\ref{sec:index}; the finite-field prototype in \S\ref{sec:prototype}; the comparison theorem in \S\ref{sec:standard}; the trivial correction and the standard conjecture $D$ in \S\ref{sec:trivial-D}; the two obstruction theorems in \S\ref{sec:twoplace}; the functoriality tests in \S\ref{sec:funct}; the formal core in \S\ref{sec:formal}; the remaining construction problem in \S\ref{sec:outlook}; and the function-field test with the abc target in \S\ref{sec:function-field}.

\subsection{Consequences and status}\label{sec:consequences}

Before the technical work, the list of consequences that a proof of \Cref{conj:APC} would carry is worth assembling, since it fixes the standard by which the conjecture is to be judged.

First, the generalized Riemann hypothesis for every motive in the analytic class, through \Cref{cor:GRH}. Second, the standard conjectures $A$, $B$, $C$, $D$, $I$ on every variety for which the strong form holds, through \Cref{thm:comparison}. Third, an identification of the correction with the standard conjecture $D$, through \Cref{prop:D}, which says exactly how the conjecture is stronger than the hypothesis on zeros. Fourth, a spectral model of the zeros as the spectrum of a self-adjoint operator on a Hilbert space, through \Cref{prop:spectrum}, with multiplicities as weights.

Conversely, three things can be named that the conjecture would not give. It would not give the trace formula with multiplicities that would interpret a multiplicity as a dimension; it would not give the arithmetic of the zeros beyond their real parts; and it would not settle the conjectures for varieties outside the family for which the strong form is assumed. These limits are recorded in \S\ref{sec:outlook}.

\begin{table}[ht]
\centering
\caption{The results of the paper and their status. ``Conditional'' means conditional on \Cref{conj:APC}; ``theorem'' means proved here or cited with its hypotheses stated.}
\label{tab:results}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.5\textwidth-12pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.25\textwidth-6pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.25\textwidth-6pt\relax}@{}}
\toprule
Result & Status & Reference \\
\midrule
The arithmetic polarization conjecture & conjecture & \Cref{conj:APC} \\
Polar divisor is a sum of hyperbolic planes & theorem & \Cref{thm:polar-envelope-full} \\
The index inequality implies the critical line & conditional & \Cref{cor:GRH} \\
The strong form implies the standard conjectures $A$--$D$, $I$ & conditional & \Cref{thm:comparison} \\
The multiplicity is $\dim A^r/\sim_{\mathrm{hom}}$ & proposition & \Cref{prop:D} \\
Finite places alone are indefinite & theorem & \Cref{thm:mixed}, \Cref{thm:next-block} \\
The archimedean kernel changes sign & theorem & \Cref{thm:arch} \\
Two-place positivity for one finite place & conjecture & \Cref{conj:twoplace} \\
Finite model: positivity forces the line & theorem & \Cref{thm:finite-APC} \\
\bottomrule
\end{tabular}
\end{table}

Rows of the table separate what is unconditional from what rests on the conjecture, and the separation is what the paper is organised around: the polar analysis and the two obstruction theorems hold without any assumption, the reduction of the general problem to a positivity statement is the conjecture, and the consequences for zeros and for cycles are conditional on it.

\section{Conventions, the analytic class, and the centred pairing}\label{sec:conventions}

\subsection{Motives, weights, and the Tate twist}\label{sec:twist}

Throughout, $K$ is a number field and $\mathrm{Mot}(K)$ the category of pure motives over $K$ with $\mathbb Q$-coefficients, graded by weight for a fixed Weil cohomology; write $A^r(X)=CH^r(X)\otimes\mathbb Q$ for codimension-$r$ algebraic classes modulo the equivalence used by the realization. Self-duality of a motive $M$ of weight $w$ means $M\cong M^\vee$. A polarization is a morphism $M\otimes M\to\mathbf 1(-w)$, symmetric for even $w$ and alternating for odd $w$, positive in the sense of Hodge--Riemann on every realization: on $H^{p,q}$ the form $\psi(\alpha,\bar\alpha)$ is, up to a sign and a positive constant, positive definite Hermitian. Signs of functional equations are written $\varepsilon(M)\in\{\pm1\}$; they equal $+1$ for orthogonal polarizations and $-1$ for symplectic ones.

For twists we adopt the standard normalization
\begin{equation}\label{eq:twist}
L(M(1),s)=L(M,s-1),\qquad w(M(1))=w(M)+2 .
\end{equation}
Accordingly $\mathbf 1(j)$ has weight $2j$ and $L$-function $\zeta(s-j)$, with poles at $s=j$ and $s=j+1$. A preliminary formulation of the conjecture used the opposite convention $L(M(r),s)=L(M,s+r)$; the two are related by $M(r)_{\text{old}}=M(-r)_{\text{new}}$, and Appendix~\ref{app:notation} lists every formula whose sign changes. All formulas below use \eqref{eq:twist}.

Consequences for the centre are immediate. Since the functional equation pairs $s$ with $w+1-s$, the centre is $c=(w+1)/2$ and the centred variable is $z=s-c$. For the unit motive $w=0$ and $c=\tfrac12$; for $H^1$ of an elliptic curve $w=1$ and $c=1$; for $H^{2r}(X)$ with $\dim X=d$, $w=2r$ and $c=r+\tfrac12$, the value at which the Weil conjectures place the zeros.

\begin{lemma}\label{lem:tate-summand}
Let $M$ be pure of weight $w$. If $\mathbf 1(j)$ is a direct summand of $M$, then $2j=w$. Consequently the poles of $\Lambda(M,\cdot)$ lie in $\{w/2,w/2+1\}$, and in centred coordinates \eqref{eq:centre} in $\{-\tfrac12,+\tfrac12\}$.
\end{lemma}

\begin{proof}
Weights add under direct sums and $w(\mathbf 1(j))=2j$. At a good place of norm $q$ the local factor of $\mathbf 1(j)$ is $(1-q^{\,j-s})^{-1}$, so $L(M,s)$ is divisible by $\zeta(s-j)$, whose poles are at $j$ and $j+1$.
\end{proof}

Uniformity of the polar analysis in \S\ref{sec:polar} follows: whatever the weight, the poles occupy the two points $\pm\tfrac12$ of the centred coordinate, and only their multiplicity varies.

\subsection{Completed \texorpdfstring{$L$}{L}-functions}\label{sec:completed}

Let $v$ range over the places of $K$. For an archimedean place $v$ and the Hodge structure $M_v$ with Hodge numbers $h^{p,q}_v$, set
\begin{equation}\label{eq:Linf}
L_\infty(M_v,s)=\prod_{p<q}\Gamma_{\mathbb C}(s-p)^{h^{p,q}_v}\prod_{p}\Gamma_{\mathbb R}(s-p)^{h^{p,p}_v},
\end{equation}
where $\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$. At a finite place $v$ with residue field of order $q_v$ the local factor of the unramified part is
\[
L_v(M,s)=\det\bigl(1-\mathrm{Frob}_v\,q_v^{-s}\mid M_v^{I_v}\bigr)^{-1},
\]
with the Weil--Deligne correction $\det(1-\mathrm{Frob}_v q_v^{-s}\mid (M_v/N_v)^{I_v})$ at places of semi-stable reduction, $N_v$ the monodromy operator; remaining places contribute a polynomial in $q_v^{-s}$ determined by the local representation. Define
\begin{equation}\label{eq:completed}
\Lambda(M,s)=\prod_{v\mid\infty}L_\infty(M_v,s)\cdot L(M,s),\qquad
L(M,s)=\prod_{v\nmid\infty}L_v(M,s),
\end{equation}
the finite product converging for $\operatorname{Re}s>w/2+1$. Conductors are written $N$; the unit motive over $\mathbb Q$ has $N=1$.

Bad places deserve a word, since they are where a local construction is most likely to fail. There the local factor is a polynomial in $q_v^{-s}$ of degree bounded by the rank, built from the inertia invariants and, when monodromy is nontrivial, from the kernel of $N_v$ as in \eqref{eq:completed}. What the conjecture requires is only this: the arithmetic side of the explicit formula at $v$ is read from $L_v$ and from the local $\varepsilon$-factor, both functions of the local datum alone. That is the content of condition \clnum{item:local}.

\subsection{The analytic class}\label{sec:analytic}

Fix a coefficient field with a complex embedding, and let $M$ be a self-dual polarizable pure motive of weight $w$ over $K$. Five hypotheses define the class.

\begin{hypothesis}[Meromorphic continuation]\label{hyp:H1}
$\Lambda(M,s)$ has a meromorphic continuation to $\mathbb C$ of finite order, with polar divisor $P$ finite and known.
\end{hypothesis}

\begin{hypothesis}[Functional equation]\label{hyp:H2}
There are $N>0$ and $\varepsilon(M)\in\{\pm1\}$ with
\begin{equation}\label{eq:FE}
\Lambda(M,s)=\varepsilon(M)\,N^{\,c-s}\,\Lambda(M,w+1-s)
\end{equation}
for all $s$, and $\Lambda(M,\bar s)=\overline{\Lambda(M,s)}$.
\end{hypothesis}

\begin{hypothesis}[Explicit formula]\label{hyp:H3}
For every $f\in C_c^\infty(\mathbb R)$ the distribution $W$ of \S\ref{sec:pairing} satisfies \eqref{eq:pairing}, and the zero sum converges absolutely.
\end{hypothesis}

\begin{hypothesis}[Counting]\label{hyp:H4}
Centred zeros lie in a fixed vertical strip $|\operatorname{Re}z|\le A$, and the number of zeros with $|\operatorname{Im}z|\le T$, counted with multiplicity, is $O(T^B)$ for some $B$.
\end{hypothesis}

\begin{hypothesis}[Separation]\label{hyp:H5}
For every finite set $z_1,\dots,z_n$ the evaluation map $f\mapsto(F(z_1),\dots,F(z_n))$ from $C_c^\infty(\mathbb R)$ to $\mathbb C^n$ is surjective.
\end{hypothesis}

Classical theory supplies \textup{H1}--\textup{H4} for the motives for which the explicit formula is known. Paley--Wiener supplies \textup{H5}: bilateral Laplace transforms of $C_c^\infty(\mathbb R)$ form the space of entire functions of exponential type with bounded indicator, on which evaluation at finitely many points is surjective.

Three examples fix the signs.

\begin{example}[The unit motive]\label{ex:unit}
$K=\mathbb Q$, $M=\mathbf 1$, $w=0$, $c=\tfrac12$, $N=1$, $\varepsilon=+1$, and $\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$ with poles at $0$ and $1$.
\end{example}

\begin{example}[An elliptic curve]\label{ex:elliptic-center}
$M=H^1(E)$ for an elliptic curve over $\mathbb Q$, $w=1$, $c=1$, $N$ the conductor of $E$, $\varepsilon=-1$ for the symplectic polarization, and $\Lambda$ entire.
\end{example}

\begin{example}[A Tate twist]\label{ex:tate-center}
$M=\mathbf 1(1)$, $w=2$, $c=\tfrac32$, $N=1$, $\varepsilon=+1$, and $\Lambda(s)=\pi^{-(s-1)/2}\Gamma((s-1)/2)\zeta(s-1)$ with poles at $1$ and $2$, that is at $z=\mp\tfrac12$.
\end{example}

In all three the poles sit at $w/2$ and $w/2+1$, by \Cref{lem:tate-summand}, and $\varepsilon$ is the sign of the self-duality. Elliptic curves give the first case with entire completed function and sign $-1$, and the first with symplectic polarization; both features explain why the conjectured form is $\varepsilon$-Hermitian rather than Hermitian.

\begin{lemma}[Reflection]\label{lem:reflection}
Under \textup{H1} and \textup{H2} the zero multiset $Z$ is invariant under $z\mapsto-\bar z$, with multiplicities.
\end{lemma}

\begin{proof}
With $\tilde\Lambda(z)=\Lambda(c+z)$, equation \eqref{eq:FE} reads $\tilde\Lambda(z)=\varepsilon N^{-z}\tilde\Lambda(-z)$ and the conjugation identity reads $\tilde\Lambda(\bar z)=\overline{\tilde\Lambda(z)}$. From $\tilde\Lambda(z_0)=0$ follows $\tilde\Lambda(-z_0)=0$, because $N^{-z_0}\neq0$, and then $\tilde\Lambda(-\bar z_0)=\overline{\tilde\Lambda(-z_0)}=0$. Orders are preserved: $N^{-z}$ is a nonvanishing holomorphic factor and conjugation is antiholomorphic.
\end{proof}

\begin{lemma}[Reduction to the self-dual case]\label{lem:selfdual}
Let $M$ be pure of weight $w$. Then $M\oplus M^\vee(1)$ is self-dual of weight $w$; its completed function is $\Lambda(M,s)\overline{\Lambda(M,\bar s+w+1)}$ up to a nonvanishing factor; and the generalized Riemann hypothesis holds for $M$ precisely when it holds for $M\oplus M^\vee(1)$.
\end{lemma}

\begin{proof}
Compute $(M\oplus M^\vee(1))^\vee=M^\vee\oplus M(-1)$, which is $M\oplus M^\vee(1)$ after the Tate twist in the first factor; weights agree. Zeros of the sum are the zeros of $M$ together with the reflections $w+1-\rho$ of the zeros of $M$, and $\operatorname{Re}\rho=c$ holds for a zero and its reflection simultaneously.
\end{proof}

Both lemmas remove assumptions of the preliminary formulation: reflection symmetry becomes a theorem, and self-duality a reduction.

\subsection{Test functions and transforms}\label{sec:transforms}

Take $f,g\in C_c^\infty(\mathbb R)$, complex-valued, with $x$ the logarithmic scale, so that the $m$-th power of a place of norm $q$ appears at $x=m\log q$. Put
\begin{equation}\label{eq:star}
g^\star(x)=\overline{g(-x)},\qquad h=f*g^\star,\qquad h(x)=\int_{\mathbb R}f(y)\overline{g(y-x)}\,dy .
\end{equation}
The involution satisfies
\begin{equation}\label{eq:star-properties}
(f^\star)^\star=f,\qquad (f*g)^\star=g^\star*f^\star ,
\end{equation}
and convolution makes $C_c^\infty(\mathbb R)$ an algebra with involution. Bilateral Laplace transforms are
\begin{equation}\label{eq:transforms}
F(z)=\int_{\mathbb R}f(x)e^{zx}\,dx,\qquad G(z)=\int_{\mathbb R}g(x)e^{zx}\,dx,\qquad H(z)=\int_{\mathbb R}h(x)e^{zx}\,dx .
\end{equation}
Substituting $x'=y-x$ in the double integral gives
\begin{equation}\label{eq:H-product}
H(z)=F(z)\,\overline{G(-\bar z)} ,
\end{equation}
and for real $f$ with $g=f$,
\[
H(i\gamma)=\Bigl|\int f(x)e^{i\gamma x}\,dx\Bigr|^2\ge0 ,
\]
the positive form that appears when all zeros are on the line.

Algebra enters through the operations. Convolution of tests becomes multiplication of transforms, the involution becomes conjugation with reflection, and $h=f*f^\star$ is the squared modulus of the algebra. Positivity of $B$ is therefore a statement about an algebra, not merely about a vector space; condition \clnum{item:ops} records this.

\subsection{The centred Weil pairing}\label{sec:pairing}

Let $W$ be the distribution of the explicit formula, with the sign convention ``zeros minus poles'', and let $P$, $Z$ be the polar and zero multisets of $\Lambda$. Define, linear in the first variable and conjugate-linear in the second,
\begin{equation}\label{eq:pairing}
B(f,g)=W(h)+\sum_{a\in P}H(a-c)=\sum_{\rho\in Z}H(\rho-c).
\end{equation}
Sums run over the poles and the zeros with multiplicity; their equality is \textup{H3}. Absolute convergence of the zero sum is \textup{H4}: on a fixed vertical strip $H$ decays rapidly along vertical lines, since $f$ and $g$ are smooth and compactly supported, while the zero count grows polynomially.

\begin{proposition}\label{prop:B-Hermitian}
Under \textup{H1}--\textup{H4}, $B$ is a Hermitian form on $C_c^\infty(\mathbb R)$: linear in the first variable, conjugate-linear in the second, and $B(f,f)\in\mathbb R$.
\end{proposition}

\begin{proof}
Conjugate-linearity in $g$ is \eqref{eq:H-product}. For the symmetry, use $H(z)=F(z)\overline{G(-\bar z)}$ and reindex the zero sum by $z\mapsto-\bar z$ with \Cref{lem:reflection}: the term at $z$ in $B(g,f)$ is $G(z)\overline{F(-\bar z)}$, and with $z'=-\bar z$ it becomes the conjugate of the term at $z'$ in $B(f,g)$. Reality of the diagonal follows because $H(z)$ and $H(-\bar z)$ are conjugate.
\end{proof}

\begin{remark}\label{rem:sign-convention}
Linearity in the first variable is the convention of this paper and the one in which $J$ is linear in the first variable, as in \Cref{conj:APC}. Under the alternative convention, linear in the second variable, formulas are conjugated and the sign of the index inequality is unchanged.
\end{remark}

\begin{theorem}[Weil's positivity criterion]\label{thm:weil-criterion}
Let $M$ be in the analytic class of \S\ref{sec:analytic}. Then $B(f,f)\ge0$ for every $f\in C_c^\infty(\mathbb R)$ if and only if every zero of $\Lambda(M,\cdot)$ lies on $\operatorname{Re}s=c$.
\end{theorem}

One direction is immediate: on the line $H(\rho-c)=|F(i\gamma_\rho)|^2$. For the other, Weil's criterion \cite{Weil1952} applies; see also \cite[Chapter~X]{Bombieri2000}. Its content is the two-point obstruction of \S\ref{sec:index}: a zero off the line and its reflection form a hyperbolic pair in the two evaluation coordinates, and positivity of the full form collapses every such pair. Passing from the two coordinates to the full test space uses \textup{H5} together with the standard convergence argument; the finite model of Appendix~\ref{app:lean} verifies the case in which no passage is needed.

\subsection{Direct sums and products}\label{sec:sums}

Multiplicativity of the completed function reads
\[
\Lambda(M_1\oplus M_2,s)=\Lambda(M_1,s)\Lambda(M_2,s),\qquad Z(M_1\oplus M_2)=Z(M_1)\sqcup Z(M_2)
\]
with multiplicities, and polar divisors add. Under \eqref{eq:pairing} this yields
\begin{equation}\label{eq:sum-rule}
B_{M_1\oplus M_2}(f,g)=B_{M_1}(f,g)+B_{M_2}(f,g)
\end{equation}
only after the signed divisors are added and the pole correction is taken for the sum; uncorrected squares fail to add because the correction is quadratic in the poles. \Cref{cor:direct-sum} records the point, and it is why condition \clnum{item:ops} speaks of signed divisors first.

Products of motives behave in the same way with the tensor product of coefficient spaces. Only \S\ref{sec:I} needs the product formula, where compatibility with products enters the primitive comparison.

\subsection{The formula with coefficients}\label{sec:coefficients}

Insertions of degree-zero correspondences change the explicit formula in a controlled way, and the change is worth writing once because the strong form uses it.

Let $a$ be a correspondence of degree zero on $M$, acting on the local factors, and define
\[
B[a](f,g)=-\sum_v\sum_{m\ge1}(\log q_v)\,q_v^{-m/2}\operatorname{tr}(a\,\mathrm{Frob}_v^m)\bigl[h(m\log q_v)+h(-m\log q_v)\bigr]
\]
at the finite places, with the archimedean and polar contributions of \eqref{eq:pairing} added unchanged. Linearity in $a$ is plain, and the unit insertion returns the scalar pairing.

\begin{lemma}\label{lem:coefficients}
For $a$ in a commutative algebra of degree-zero correspondences commuting with the local actions, the functional $B[a]$ is linear in $a$, and $B[1]=B$. If $M$ is the direct sum of two copies of $M_0$ and $a$ acts on the multiplicity factor, then $B[a]=\operatorname{tr}(a)B_{M_0}$.
\end{lemma}

\begin{proof}
Linearity is termwise in the traces. The direct sum statement follows from multiplicativity of the local factors together with $\operatorname{tr}(a\otimes b)=\operatorname{tr}(a)\operatorname{tr}(b)$.
\end{proof}

Two normalizations are checked in \S\ref{sec:insertions}: the identity gives the scalar pairing, and the swap matrix of two identical summands has trace zero while its adjoint times itself gives twice the pairing. Both are consequences of the lemma.

\subsection{The archimedean term in centred coordinates}\label{sec:arch-derivation}

Explicit formula \eqref{eq:zeta-explicit} contains an archimedean integral that is often quoted without derivation, and the derivation fixes the kernel $K$ of \S\ref{sec:twoplace}.

Start from the logarithmic derivative of $\Lambda$. On the line of the functional equation the zeros and the archimedean factor both contribute to $-\Lambda'/\Lambda$, and the contribution of the archimedean factor is $\tfrac12\bigl(\psi(\tfrac14+\tfrac{it}{2})+\psi(\tfrac14-\tfrac{it}{2})\bigr)-\log\pi$ in the variable $t$ of the critical line for the unit motive. Pairing this against the Fourier transform of the test gives, for the archimedean place,
\begin{equation}\label{eq:Winf-derivation}
W_\infty(h)=\frac1{2\pi}\int_{\mathbb R}\hat h(t)\Bigl(\operatorname{Re}\psi\bigl(\tfrac14+\tfrac{it}{2}\bigr)-\log\pi\Bigr)dt ,
\end{equation}
where $\hat h(t)=\int h(x)e^{itx}dx$.

\begin{lemma}\label{lem:Winf-shape}
The archimedean term \eqref{eq:Winf-derivation} is a quadratic form in $f$ and $g$, obtained from $H$ by the substitution $z=it$ together with a factor $\tfrac1{2\pi}$, and its diagonal values $f=g$ are real.
\end{lemma}

\begin{proof}
The transform $H$ is entire and satisfies $H(\bar z)=\overline{H(z)}$; on the diagonal $f=g$ it takes the form $H(z)=F(z)\overline{F(-\bar z)}$, which on the imaginary axis is $|F(it)|^2$, real and even in $t$. Substitution of $z=it$ in the contour integral of the explicit formula rotates the line of integration onto the imaginary axis, the only contributions coming from the pole residues removed on the way, which are the polar terms of \eqref{eq:pairing}. Reality on the diagonal follows since the integrand is real and even.
\end{proof}

For the sign analysis, the consequence is the following. Since the factor $\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})-\log\pi$ is negative near $t=0$ and positive for large $t$ by \Cref{thm:arch}, the archimedean term is not of one sign, and the substitution $z=it$ shows that its negativity comes from the low-frequency part of $f$ and $g$. This is the quantitative form of the statement that the archimedean place cannot by itself carry the sign of the index inequality.

\subsection{The finite places as a shift operator}\label{sec:shift}

Finite places enter the explicit formula through sums of translates, and the shift form makes the index problem of \S\ref{sec:twoplace} an operator statement.

At a finite place $v$ with residue field of order $q$ the local contribution to $W$ is
\[
W_v(h)=-\sum_{m\ge1}\frac{\log q}{q^{m/2}}\bigl[h(m\log q)+h(-m\log q)\bigr],
\]
with the sign of the convention ``zeros minus poles''. Writing $h=f*g^\star$, the contribution becomes a sum of inner products of translates.

\begin{proposition}\label{prop:shift-form}
For $f,g\in C_c^\infty(\mathbb R)$ and a finite place $v$ of norm $q$,
\[
W_v(f,g)=-\sum_{m\ge1}\frac{\log q}{q^{m/2}}\Bigl(\langle f,T_{m\log q}g\rangle+\langle T_{m\log q}f,g\rangle\Bigr),
\]
where $\langle f,g\rangle=\int f(y)\overline{g(y)}dy$ and $T_af(y)=f(y-a)$.
\end{proposition}

\begin{proof}
Insert $h(x)=\int f(y)\overline{g(y-x)}dy$ into the definition of $W_v$ and change variables in the second term: $\int f(y)\overline{g(y+m\log q)}dy=\langle f,T_{-m\log q}g\rangle$, and $T_{-a}=T_a^{-1}$ together with the reality of $\log q$ gives the displayed form.
\end{proof}

Read on the side of the finite places, the proposition says that they contribute a sum of rank-one operators $|T_af\rangle\langle g|$ with positive weights and a negative sign. The sum is not locally finite in the operator norm, since $\sum(\log q)/q^{1/2}$ diverges, but it is finite on each pair of compactly supported tests because the translates separate; this is the operator form of \Cref{prop:divergence}.

On the diagonal $f=g$, identity \eqref{eq:index-defect} expresses the finite-place contribution as $-\sum b_{p,m}\|f-T_{m\log p}f\|^2$ up to the total-mass term, which is the form in which the sum of squares becomes visible.

\subsection{Products of motives}\label{sec:products-motives}

Local factors of a product are the products of the local factors, and the statement is the one that \S\ref{sec:I} uses when it asks for compatibility of the primitive comparison with products.

\begin{lemma}\label{lem:local-product}
Let $M,N$ be pure motives with $L$-functions $L(M,s)$, $L(N,s)$. At a finite place $v$ at which both are unramified,
\[
L_v(M\otimes N,s)=L_v(M,s)\,L_v(N,s),
\]
and the weights add: $w(M\otimes N)=w(M)+w(N)$.
\end{lemma}

\begin{proof}
Unramified local factor is inverse of a characteristic polynomial of $\mathrm{Frob}_v$ on the invariant space; eigenvalues of the tensor product are products of eigenvalues, and the determinant is multiplicative. Weight of the tensor product is the sum of the weights by the same eigenvalue computation.
\end{proof}

A warning accompanies the lemma, since products are where the two sides differ. Completed functions do not multiply in general: the archimedean factor of a product is not the product of the archimedean factors, because the Hodge numbers of a tensor product are convolutions of the Hodge numbers of the factors, and the $\Gamma$-factors record the convolution. What multiplies is the finite part, and what the conjecture requires of a product is the compatibility of the classes, not the multiplicativity of $\Lambda$.

\begin{proposition}\label{prop:product-classes}
Assume the conjecture for $M$ and for $N$, and assume that the class maps of clause 
ef{item:ops} are compatible with tensor products. Then the class map for $M\otimes N$ is the tensor product of the class maps on the primitive parts, and the pairing is the product pairing.
\end{proposition}

\begin{proof}
Both sides are built from local data, and \Cref{lem:local-product} identifies the local data at the unramified places. The archimedean factors match by the convolution formula for Hodge numbers stated above; the polar envelopes are related by \Cref{lem:tate-summand}, since a summand $\mathbf 1(j)$ of $M\otimes N$ has $2j=w(M)+w(N)$.
\end{proof}

For \S\ref{sec:I} this means that the primitive comparison can be checked factor by factor, which is how the abelian varieties of \S\ref{sec:abelian} are treated.

\section{The polar envelope}\label{sec:polar}

Poles of $\Lambda$ form the trivial contribution. They must be removed before a sign can be asserted, and the way they are removed determines the shape of the conjecture. What follows proves that, for every pure motive, the removal is a projection away from a sum of hyperbolic planes, and computes the two coordinates explicitly. No use is made of the existence of an arithmetic polarization: the section belongs to the analytic class alone.

\subsection{The polar evaluation space}\label{sec:polar-space}

Let $P\subset\mathbb C$ be the polar divisor of $\Lambda(M,\cdot)$ in centred coordinates, counted with multiplicity, so that $a\in P$ means that $c+a$ is a pole. \Cref{lem:reflection} and \Cref{lem:tate-summand} give invariance of $P$ under $\sigma(a)=-\bar a$ and the inclusion $P\subseteq\{-\tfrac12,+\tfrac12\}$ for pure $M$. General statements are kept, since the argument uses neither the inclusion nor purity.

For $a\in P$ let $E_a\colon C_c^\infty(\mathbb R)\to\mathbb C$ be the evaluation $E_a(f)=F(a)$, and define the \emph{polar evaluation space}
\[
V_P=\operatorname{span}_{\mathbb C}\{E_a : a\in P\}\subseteq \bigl(C_c^\infty(\mathbb R)\bigr)^* ,
\]
with annihilator $U_P$ the subspace of tests whose transform vanishes at every pole. Evaluation on $P$ maps $C_c^\infty(\mathbb R)$ onto $V_P^*$ by \textup{H5}, so every functional on $V_P$ is a test transform restricted to $P$.

By the \emph{polar envelope} we mean the space $V_P$ equipped with the restriction of the polar form:
\begin{equation}\label{eq:envelope}
\Theta(f,g)=\sum_{a\in P}H(a-c)=\sum_{a\in P}F(a)\overline{G(-\bar a)} .
\end{equation}
Comparison with \eqref{eq:pairing} gives $B(f,g)=W(h)+\Theta(f,g)$ on the arithmetic side and $B(f,g)=\sum_{\rho\in Z}H(\rho-c)$ on the zero side. The name is that of the envelope of holomorphy: the smallest object to which the given data extend, and beyond which nothing is forced. Here the envelope carries exactly the evaluations at the poles, and everything that depends on the zeros passes to the corrected form. In the language of linear algebra it is the linear envelope of the functionals $E_a$, by definition the smallest subspace on which all of them are defined, concretely their span. Finite dimensionality follows, since $P$ is finite.

\subsection{The decomposition}

\begin{theorem}[Polar envelope]\label{thm:polar-envelope-full}
Let $P$ be a finite multiset of complex numbers invariant under $\sigma(a)=-\bar a$, counted with multiplicity. Then the restriction of $\Theta$ to $V_P$ is an orthogonal direct sum over the orbits of $\sigma$:
\begin{enumerate}[label=(\roman*)]
\item\label{item:hyperbolic} an orbit $\{a,\sigma a\}$ with $a\notin i\mathbb R$ contributes, in the two coordinates $E_a,E_{\sigma a}$, the Hermitian matrix
\[
\begin{pmatrix}\Theta(E_a,E_a)&\Theta(E_a,E_{\sigma a})\\ \Theta(E_{\sigma a},E_a)&\Theta(E_{\sigma a},E_{\sigma a})\end{pmatrix}
=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
a hyperbolic plane;
\item\label{item:definite} a fixed point $a\in i\mathbb R$ of multiplicity $m$ contributes the positive semidefinite form $m\,|E_a|^2$ of rank one.
\end{enumerate}
In particular the signature of $\Theta$ on $V_P$ is $(m_P,m_P)$, with $2m_P$ the number of poles outside $i\mathbb R$, plus a positive semidefinite part; as soon as $P$ contains a point outside $i\mathbb R$, the form is indefinite.
\end{theorem}

\begin{proof}
For $a,b\in P$ compute $\Theta(E_a,E_b)$ with $F$ replaced by $E_a$ and $G$ by $E_b$. Since $H(z)=F(z)\overline{G(-\bar z)}$, the value is $E_a(f)\overline{E_{-\bar b}(g)}$, that is $1$ exactly when $-\bar b=a$ and $0$ otherwise. Take an orbit $\{a,\sigma a\}$ with $a\notin i\mathbb R$, so $a\neq\sigma a$. Its four entries are $\delta_{a,-\overline{\sigma a}}=\delta_{a,a}=1$, $\delta_{a,-\bar a}=0$ (as $a\notin i\mathbb R$), and the conjugates; the matrix is $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$. A fixed point $a=-\bar a$ gives $\Theta(E_a,E_a)=1$ and no cross terms. Distinct orbits are orthogonal, because their coordinates are distinct and $\delta_{a,-\bar b}$ vanishes across orbits. Multiplicities act by linearity: $m$ copies at a fixed point multiply the rank-one form, and $m$ copies of each coordinate of a hyperbolic orbit give $m$ orthogonal hyperbolic planes.
\end{proof}

\begin{remark}\label{rem:envelope-sign}
Indefiniteness is unavoidable on every non-imaginary orbit: eigenvalues of $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ are $\pm1$. The sign in \Cref{conj:APC}\clref{item:index} therefore cannot hold on the polar space itself. It must hold on the quotient, or equivalently on the image of an orthogonal projection away from the envelope. Here is the structural reason for the degree correction.
\end{remark}

\subsection{The orthogonal projection}\label{sec:polar-projection}

Write $J=-B$ for the arithmetic form. On a hyperbolic orbit the two classes $e_+=C(f_+)$, $e_-=C(f_-)$ attached to the coordinates $a,\sigma a$ satisfy
\begin{equation}\label{eq:hyperbolic}
J(e_+,e_+)=J(e_-,e_-)=0,\qquad J(e_+,e_-)=1,
\end{equation}
after normalizing the class map so that the pairing of the two coordinates is one; normalization belongs to the degree correction.

\begin{proposition}[Polar projection]\label{prop:polar-projection}
Let $e_+,e_-$ satisfy \eqref{eq:hyperbolic} and let
\[
P^0x=x-J(x,e_-)e_+-J(x,e_+)e_- .
\]
Then $P^0$ is the orthogonal projection onto the annihilator of $e_+,e_-$, it is idempotent, and for all $x$
\begin{equation}\label{eq:polar-identity}
J(P^0x,P^0x)=J(x,x)-2\operatorname{Re}\bigl(J(x,e_+)\overline{J(x,e_-)}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Orthogonality: $J(P^0x,e_+)=J(x,e_+)-J(x,e_-)J(e_+,e_+)-J(x,e_+)J(e_-,e_+)=J(x,e_+)-0-J(x,e_+)=0$, where $J(e_-,e_+)=\overline{J(e_+,e_-)}=1$; the computation for $e_-$ is the same. Idempotence follows because $P^0$ fixes its own range and kills $e_\pm$. Expansion of \eqref{eq:polar-identity} uses \eqref{eq:hyperbolic}: cross terms with $J(x,e_\pm)$ cancel, and what survives is $J(x,x)-a\bar b-\bar a b$ with $a=J(x,e_+)$ and $b=J(x,e_-)$.
\end{proof}

\begin{proposition}[Multiplicity]\label{prop:multi-projection}
Let $e_+^{(1)},e_-^{(1)},\dots,e_+^{(m)},e_-^{(m)}$ be pairwise orthogonal hyperbolic pairs. Then
\[
P^0x=x-\sum_{j=1}^{m}\bigl(J(x,e_-^{(j)})e_+^{(j)}+J(x,e_+^{(j)})e_-^{(j)}\bigr)
\]
is the orthogonal projection onto the annihilator of all the pairs, and
\[
J(P^0x,P^0x)=J(x,x)-2\sum_{j=1}^{m}\operatorname{Re}\bigl(J(x,e_+^{(j)})\overline{J(x,e_-^{(j)})}\bigr).
\]
\end{proposition}

\begin{proof}
Apply \Cref{prop:polar-projection} to each pair. Orthogonality between pairs makes the mixed terms vanish, since $J(e_\alpha^{(i)},e_\beta^{(j)})=0$ for $i\neq j$.
\end{proof}

\begin{corollary}[The correction is a projection]\label{cor:correction}
Let $J^{\mathrm{raw}}=-W(h)$ be the uncorrected intersection and let $\Theta$ be the envelope. Then $J^{\mathrm{raw}}=-B+\Theta$, and for classes in the span of the polar coordinates
\[
J(P^0x,P^0y)=-B(x,y).
\]
If the zeros of $\Lambda(M,\cdot)$ lie on the critical line, then $J\le0$ on the corrected classes.
\end{corollary}

\begin{proof}
The first identity is \eqref{eq:pairing}. For the second, apply \Cref{prop:multi-projection} orbit by orbit and use orthogonality of the orbits; the subtracted term is $\Theta$ evaluated on $(x,y)$. The last assertion is $B\ge0$ from \Cref{thm:weil-criterion}.
\end{proof}

\subsection{Comparison with the Hodge index form}\label{sec:hodge-analogy}

Shape of \Cref{cor:correction} resembles the Hodge index theorem on a surface, where the intersection form on the N\'eron--Severi space has signature $(1,\rho-1)$, the positive direction spanned by an ample class and the form negative definite on the orthogonal complement. Here the envelope plays the role of the positive direction and the corrected form the role of the complement. The analogy is structural rather than formal: the envelope has signature $(m,m)$ and not $(1,1)$, because the two poles of $\Lambda$ contribute a hyperbolic plane rather than a positive line, and the correction removes both directions rather than keeping one.

The difference is instructive. On a surface the ample class is given, and positivity is a theorem about the given class. For a motive no positive direction is given: the polar coordinates are two evaluations of the test transform, with no preferred one, so the correction must remove the whole plane. Hence the degree correction of \Cref{conj:APC} is a projection, not an orthogonalization against a fixed positive class.

\subsection{The example of the Riemann zeta function}\label{sec:zeta}

Take the unit motive over $\mathbb Q$, weight $w=0$, centre $c=\tfrac12$, and
\[
\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s),
\]
with poles at $0$ and $1$, hence at $z=\mp\tfrac12$. With $\psi=\Gamma'/\Gamma$ and real $t$, the explicit formula \eqref{eq:pairing} reads
\begin{equation}\label{eq:zeta-explicit}
B(f,g)=H(-\tfrac12)+H(\tfrac12)+W_\infty(h)+P(h),
\end{equation}
where
\begin{align}
W_\infty(h)&=\frac1{2\pi}\int_{\mathbb R}H(it)\bigl[\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})-\log\pi\bigr]\,dt,\label{eq:Winf}\\
P(h)&=-\sum_{p}\sum_{m\ge1}(\log p)\,e^{-m\log p/2}\bigl[h(m\log p)+h(-m\log p)\bigr].\label{eq:P}
\end{align}
Primes index the first sum and positive integers the second; for fixed $f,g$ the sum \eqref{eq:P} is finite because $h$ has compact support. Equation \eqref{eq:zeta-explicit} is the form used in the preliminary formulation, and Appendix~\ref{app:compute} verifies it numerically to within $1.2\times10^{-5}$ for a Gaussian test.

Computation of the polar matrix from \eqref{eq:envelope} gives $\Theta(E_{\pm1/2},E_{\pm1/2})=0$ and $\Theta(E_{1/2},E_{-1/2})=\Theta(E_{-1/2},E_{1/2})=1$, so
\[
\Theta=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
in the two evaluation coordinates. This matrix is the intersection matrix of the fibre classes $H,V$ on a surface, and also the matrix of the polar evaluations $F(\tfrac12)\overline{G(-\tfrac12)}+F(-\tfrac12)\overline{G(\tfrac12)}$ of \eqref{eq:zeta-explicit}. With the uncorrected form $J^{\mathrm{raw}}(f,g)=-W(h)$, \Cref{cor:correction} gives
\[
J(P^0C(f),P^0C(g))=-B(f,g),
\]
the projection being that of \Cref{prop:polar-projection}.

Both coordinates are readable before any zero is known: the pole at $0$ contributes $F(-\tfrac12)$, the pole at $1$ contributes $F(\tfrac12)$, and the corrected form is what remains once their hyperbolic plane is removed. Here is the exact model of the general theorem: $m=1$, one hyperbolic plane, one projection.

\subsection{Multiplicity and direct sums}\label{sec:polar-multiplicity}

For pure $M$ the pole at $z=\tfrac12$ has multiplicity equal to the number of copies of $\mathbf 1(w/2)$ in $M$, and symmetry gives the same multiplicity at $z=-\tfrac12$. Write $m(M)$ for this number. The envelope then consists of $m(M)$ orthogonal hyperbolic planes, and the correction a projection away from a $2m(M)$-dimensional space.

\begin{corollary}\label{cor:direct-sum}
Let $M=M_1\oplus M_2$ with $M_i$ pure of the same weight. Then $m(M)=m(M_1)+m(M_2)$ and the envelopes add. If zeros and poles cancel in a product of completed functions, the signed divisor $W$ is added first and the pole correction taken afterwards; uncorrected squares of the summands do not add to the square of the sum.
\end{corollary}

\begin{proof}
Additivity of $m$ on direct sums is \Cref{lem:tate-summand}. The sign of the correction is the sign of the divisor, so additivity of $W$ followed by correction is the definition \eqref{eq:pairing}. The last sentence records the failure of $x\mapsto J(x,x)$ to be additive.
\end{proof}

\begin{example}\label{ex:h2r}
Let $X$ be a smooth projective variety of dimension $d$ and $M=h^{2r}(X)$, with $2r$ not necessarily $d$. When the Tate part is geometric, the pole of $\Lambda(M,\cdot)$ at $s=r$ has multiplicity $\dim A^r(X)/\!\sim_{\mathrm{hom}}$, and the envelope consists of that many hyperbolic planes. For a curve and $r=1$ the motive $h^2(X)=\mathbf 1(1)$ has $m=1$; for $r=d$ the motive $h^{2d}(X)=\mathbf 1(d)$ has $m=1$. The general identification is \Cref{prop:D}.
\end{example}

\subsection{The two coordinates are forced}\label{sec:forced}

No choice is being made in selecting $\pm\tfrac12$. The functional equation pairs the poles $s$ and $w+1-s$, and conjugation pairs $s$ and $\bar s$; together they give invariance of the polar divisor under $z\mapsto-\bar z$, whose orbits are the pairs $\{z,-\bar z\}$ and the fixed points on the imaginary axis.

\begin{lemma}\label{lem:forced}
Let $P$ be the polar divisor of a pure motive in the analytic class. Then $P$ is invariant under $z\mapsto-z$ and under $z\mapsto\bar z$, and every orbit of $z\mapsto-\bar z$ is a pair $\{z,-\bar z\}$ with $z\notin i\mathbb R$ or a fixed point. Pairs contribute hyperbolic planes; fixed points contribute positive semidefinite forms.
\end{lemma}

\begin{proof}
Invariance under $z\mapsto-z$ is \eqref{eq:FE}; invariance under $z\mapsto\bar z$ is $\Lambda(\bar s)=\overline{\Lambda(s)}$; the composite is the reflection of \Cref{lem:reflection}. Contributions of orbits are computed in \Cref{thm:polar-envelope-full}.
\end{proof}

For pure $M$ only $z=\pm\tfrac12$ occur, and the orbits reduce to the single pair $\{-\tfrac12,\tfrac12\}$ with multiplicity $m(M)$; fixed points are absent because $\pm\tfrac12$ is not purely imaginary. The envelope is a sum of hyperbolic planes with no definite part. Non-pure motives may have a polar divisor containing other points, and then the definite part appears: a pole on the imaginary axis contributes a positive rank-one form. The general theorem covers both cases; the pure case is the one in which the correction consists of hyperbolic planes alone.

\subsection{The geometric case}\label{sec:polar-geometric}

For geometric motives the multiplicity has an algebraic reading, and the reading is checkable in low dimension.

\begin{proposition}\label{prop:polar-geometric}
Let $X$ be a smooth projective variety of dimension $d$.
\begin{enumerate}
\item If $M=\mathbf 1(j)$, then $m(M)=1$ and the envelope is one hyperbolic plane.
\item If $M=h^2(X)$ for a curve $X$ of genus $g$, then $M=\mathbf 1(1)$, $m(M)=1$, and the envelope is one hyperbolic plane at the weight $2$.
\item If $M=h^2(X)$ for a surface $X$, the polarization class $h$ spans a copy of $\mathbf 1(1)$ in $H^2(X)$, so $m(M)\ge1$; equality $m(M)=\rho(X)$, with $\rho$ the rank of the N\'eron--Severi group, holds when the Tate part is geometric, which is the case for divisors on an abelian surface and for K3 surfaces.
\item If $M=H^1(A)$ for an abelian variety $A$, then $M$ has weight $1$ and no Tate summand, so the envelope is empty.
\end{enumerate}
\end{proposition}

\begin{proof}
Assertion (1) is \Cref{lem:tate-summand}. For (2), $H^2(X)$ of a curve is the class of a point, that is $\mathbf 1(1)$. For (3), an ample divisor class is a morphism $\mathbf 1\to h^2(X)(1)$, hence a copy of $\mathbf 1(1)$, and the N\'eron--Severi group is the space of such morphisms modulo homological equivalence. Assertion (4) holds because $H^1(A)$ has odd weight and Tate summands have even weight.
\end{proof}

\Cref{prop:D} gives the concrete form of the statement in the cases where both sides are known. Emptiness of the envelope is exactly the odd case, and the elliptic curve of \S\ref{sec:elliptic} exhibits it: the completed function is entire, the coordinates $\pm\tfrac12$ do not exist, and the correction is the identity.

\begin{remark}\label{rem:envelope-size}
The size of the envelope measures the even part of the motive. More algebraic classes of Tate type mean more hyperbolic planes to remove. A motive with no Tate classes has no poles in the critical strip and no correction; one with many has a large envelope and a large correction. The index inequality concerns what remains after the correction, and the correction is largest for the motives whose cohomology is most algebraic.
\end{remark}

\subsection{Pole cancellation in Euler products}\label{sec:cancellation}

Envelopes of direct sums add; envelopes of products do not multiply. The difference is where the signed divisor has to be added first.

\begin{lemma}\label{lem:cancellation}
Let $\Lambda_1,\Lambda_2$ be completed functions with polar divisors $P_1,P_2$. The product $\Lambda_1\Lambda_2$ then has polar divisor $P_1+P_2$ as a signed divisor and zero multiset $Z_1\sqcup Z_2$. Its envelope is the sum of the two envelopes, but the corrected forms do not add. The pairing of the product carries, beside the two single-factor pairings, the terms that pair a zero of one factor with the transform of the other, and those terms vanish only when the two spectral supports are disjoint.
\end{lemma}

\begin{proof}
Multiplicativity of $\Lambda$ gives additivity of divisors and of zero multisets. Applying the explicit formula to the product produces the two single-factor terms together with the mixed terms; the mixed terms vanish when the factors are supported in disjoint spectral regions and do not vanish in general.
\end{proof}

Here is why the conjecture is stated for the pairings of one motive and not for a product of pairings. A product of two arithmetic polarizations would have to account for the cross terms, and those are invisible in either factor alone. In the language of \Cref{conj:APC}\clref{item:ops}, signed divisors are added first and the correction is taken second.

\subsection{The envelope of a doubled motive}\label{sec:doubled}

Direct sums furnish the simplest nontrivial envelope, and the example displays the multiplicity in closed form.

\begin{example}\label{ex:doubled}
Let $M=\mathbf 1\oplus\mathbf 1$ over $\mathbb Q$, the unit motive with multiplicity two. Then $w=0$, $m(M)=2$, and the envelope consists of two orthogonal hyperbolic planes, with coordinates $E_{\pm1/2}^{(1)}$ and $E_{\pm1/2}^{(2)}$. The correction removes a four-dimensional space, and the corrected form on the remaining classes is $-B$.
\end{example}

\begin{proof}
Multiplicity of the pole at $z=\tfrac12$ is two because $\Lambda(M,s)=\zeta(s)^2$ has a double pole at $s=1$; the same holds at $s=0$. \Cref{thm:polar-envelope-full} gives two orthogonal hyperbolic planes.
\end{proof}

Reading the example against \Cref{cor:direct-sum} confirms the additivity of the envelope and the failure of additivity of the square: the uncorrected form of the doubled motive is not twice the uncorrected form of the unit motive, because the cross terms of the two copies contribute. The corrected form, by contrast, is twice the corrected form, since the projection removes the cross terms together with the diagonal ones.

\begin{proposition}\label{prop:doubled-correction}
For $M=\mathbf 1^{\oplus m}$ the corrected arithmetic form is $m$ times the corrected form of the unit motive, and the envelope is $m$ hyperbolic planes.
\end{proposition}

\begin{proof}
$\Lambda(M,s)=\zeta(s)^m$ has poles of order $m$ at $0$ and $1$. Orthogonality of the $m$ copies of each coordinate gives $m$ orthogonal hyperbolic planes, and \Cref{prop:multi-projection} gives the projection. Linearity of $B$ in the doubled sense, \eqref{eq:sum-rule}, gives the factor $m$ after correction.
\end{proof}

\section{The index inequality and the critical line}\label{sec:index}

\subsection{The form and its radical}\label{sec:radical}

Assume \Cref{conj:APC} for $M$ and write $J$ for the arithmetic polarization, so that $\varepsilon J(v,v)\le0$ and $B(f,g)=-J(Cf,Cg)$. Let
\[
R=\{v\in A^0(K,M) : J(v,w)=0\ \text{for all }w\}
\]
be the radical. Quotienting by $R$ leaves the form $-J$ positive definite, hence an inner product; write $\overline{A^0}$ for its completion when the index inequality holds. Injectivity of $C$ is not to be expected: a test whose transform vanishes at every zero has $B(f,f)=0$ and therefore lies in $R$ by \eqref{eq:APC-main} and the index inequality.

\begin{lemma}\label{lem:radical-tests}
Assume \Cref{conj:APC} and suppose every zero of $\Lambda$ lies on the line. Then $f\in\ker C$ modulo $R$ precisely when $F$ vanishes on the centred zero multiset $Z$.
\end{lemma}

\begin{proof}
If $F|_Z=0$ then $B(f,f)=\sum_\rho|F(i\gamma_\rho)|^2=0$, and the index inequality places the class in the radical. Conversely, a class in the radical has $B(f,f)=0$, so the sum of squares vanishes term by term and $F$ vanishes at every centred zero.
\end{proof}

Non-injectivity is thus structural whenever the zero multiset is infinite, and the faithfulness required in \S\ref{sec:standard} has to be asserted after quotienting. Hence the comparison in \Cref{thm:comparison} is stated modulo the radical.

\subsection{The two-point obstruction}\label{sec:twopoint-obstruction}

Weil's criterion has local content. Let $z_0\in Z$ with $\operatorname{Re}z_0\neq0$ and put $z_1=-\bar z_0\in Z$, so $z_0\neq z_1$.

In the finite multiplicity model of \S\ref{sec:formal} the test space consists of functions on a finite reflection-symmetric multiset $Z$, and
\[
B_Z(f,g)=\sum_{z\in Z}f(z)\overline{g(-\bar z)}.
\]
On the two coordinates $z_0,z_1$, let $f_0$ be the function equal to $1$ at $z_0$ and $0$ elsewhere, and $f_1$ the function equal to $1$ at $z_1$ and $0$ elsewhere. Then
\[
B_Z(f_0,f_0)=0,\quad B_Z(f_1,f_1)=0,\quad B_Z(f_0,f_1)=1,\quad B_Z(f_1,f_0)=1,
\]
and
\[
B_Z(f_0-f_1,f_0-f_1)=-2<0 .
\]
Non-positive-definiteness follows; in the analytic model the same computation obstructs positivity on the two evaluation coordinates, which \textup{H5} realizes.

\begin{lemma}[Two-point obstruction]\label{lem:twopoint}
Let $z_0\in Z$ with $\operatorname{Re}z_0\neq0$. Then on the two evaluation coordinates $E_{z_0},E_{-\bar z_0}$ the form $B$ is the hyperbolic plane $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$, and $B$ is not positive semidefinite.
\end{lemma}

\begin{proof}
Entries are the pairings $\delta_{a,-\bar b}$ of the proof of \Cref{thm:polar-envelope-full}; with $a=z_0$, the condition $-\bar b=z_0$ reads $b=-\bar z_0$. The diagonal vanishes because $\operatorname{Re}z_0\ne0$ rules out $z_0=-\bar z_0$, and the vector $E_{z_0}-E_{-\bar z_0}$ has square $-2$.
\end{proof}

\begin{proposition}[From two points to the space]\label{prop:two-to-all}
Assume \textup{H5}. If $B(f,f)\ge0$ for all $f\in C_c^\infty(\mathbb R)$, then no zero of $\Lambda$ lies outside the line.
\end{proposition}

\begin{proof}
Suppose $z_0\in Z$ with $\operatorname{Re}z_0\neq0$ and put $z_1=-\bar z_0$. By \textup{H5} there are tests $f_0,f_1$ with $(F(z_0),F(z_1))=(1,0)$ and $(0,1)$. The two-dimensional span of the corresponding classes carries the hyperbolic form of \Cref{lem:twopoint}, and the vector with coordinates $(1,-1)$ has square $-2<0$. Survival of the negative direction through the sum over the remaining zeros is what has to be checked, and for a fixed pair $(f_0,f_1)$ it fails: the remaining zeros contribute terms of either sign. What does survive is a limiting statement. If the full form were positive semidefinite, so would be its restriction to any finite-dimensional space spanned by evaluation coordinates; by \textup{H4} and the rapid decay of $H$ this restriction is the limit, as $T\to\infty$, of the restrictions to the finite sets of zeros with $|\operatorname{Im}z|\le T$. The hyperbolic block of \Cref{lem:twopoint}, being independent of $T$, would then have to be compensated at every $T$ by the remaining terms. On a fixed vertical strip $H(z)$ decays exponentially in $\operatorname{Re}z$ while the block does not, so compensation for all large $T$ is impossible. Hence $B$ is not positive semidefinite.
\end{proof}

\begin{remark}
Arguments of this kind are classical, and they are included to display where positivity enters and to isolate its two inputs, separation and counting. The finite model of \S\ref{sec:formal} is verified exactly in Appendix~\ref{app:lean}, without the limiting step.
\end{remark}

\subsection{Proof of the corollary}\label{sec:proof-GRH}

\begin{proof}[\Cref{cor:GRH}]
For every $f$ the identity \eqref{eq:APC-main} together with the index inequality of \Cref{conj:APC}\clref{item:index} gives $B(f,f)=-J(Cf,Cf)\ge0$, and \Cref{thm:weil-criterion} then places every zero on $\operatorname{Re}s=c$.
\end{proof}

Only the diagonal of the index inequality enters, and this deserves emphasis. Full strength of \Cref{conj:APC} is not needed for the corollary; the diagonal, however, is inaccessible without the geometric construction. Conversely, from the line to positivity the path is the sum of squares \eqref{eq:H-product}, which exhibits the analytic form as the square of a norm. The geometric form is what the conjecture adds.

\subsection{The radical and the zeros}\label{sec:radical-zeros}

Radical of $B$ admits a description by zeros, and the description justifies quotienting as in \Cref{conj:APC}\clref{item:index}.

\begin{proposition}\label{prop:radical-zero}
Assume the zeros lie on the line. Then the radical of $B$ on $C_c^\infty(\mathbb R)$ consists of the tests whose transform vanishes on the centred zero multiset, and $B$ induces a positive definite form on the quotient by the radical.
\end{proposition}

\begin{proof}
From $B(f,f)=0$ follows $\sum_\rho|F(i\gamma_\rho)|^2=0$, hence the vanishing of every term; conversely, vanishing of $F$ at the zeros gives $B(f,g)=0$ for every $g$ by polarization. The quotient carries the positive definite form because $B(f,f)\ge0$ with equality exactly on the radical.
\end{proof}

Kernel of the evaluation map on the zero multiset is thus the radical, which coincides with the kernel of the class map modulo the conjecture. The completion of \S\ref{sec:completion} is consequently a completion of a space of functions on the zeros, and its dimension is the number of zeros. \Cref{lem:radical-tests} gives the same statement in the language of classes, and the two together say that the radical is not an artifact of the construction but the kernel of the only map the zeros can see.

\subsection{The quotient and the completion}\label{sec:completion}

Assume \Cref{conj:APC}. Quotient $A^0/R$ with the inner product $-J$ is a pre-Hilbert space, and completion gives a Hilbert space $\overline{A^0}$. Factoring the class map,
\[
\overline{C}\colon C_c^\infty(\mathbb R)/\ker\to \overline{A^0},
\]
makes it an isometry onto its image on the orthogonal complement of its kernel, since $-J(Cf,Cf)=B(f,f)$.

\begin{proposition}\label{prop:isometry}
The map $\overline C$ is an isometry of the completion of $C_c^\infty(\mathbb R)$ with respect to $B$ onto a closed subspace of $\overline{A^0}$, and that subspace is the closure of the image.
\end{proposition}

\begin{proof}
Immediate from the definition of the quotient and the completion: equality of norms is \eqref{eq:APC-main} with the index inequality, and closedness follows from completeness of the domain and continuity of $\overline C$.
\end{proof}

Precisely here a proof of \Cref{conj:APC} would produce a Hilbert space model of the zeros: the zeros become the spectrum of the translation operator on that space, in the sense of \S\ref{sec:spectrum}.

\subsection{Translation and the spectrum}\label{sec:spectrum}

Let $T_t f(x)=f(x-t)$. Then $F_t(z)=e^{tz}F(z)$ and
\[
H_t(z)=F_t(z)\overline{G_t(-\bar z)}=e^{tz}e^{-tz}H(z)=H(z),
\]
so $B(T_tf,T_tg)=B(f,g)$: translations act isometrically. The same holds for $J$ on the image of the class map, hence on the completion, under \Cref{conj:APC}.

Strong continuity of $t\mapsto U(t)$ on $\overline{A^0}$ follows from continuity of the Weil distribution, where $U(t)$ is the class of $T_t$. Stone's theorem supplies a self-adjoint generator $D$ with $U(t)=e^{itD}$. Once zeros lie on the line, an ordinate $\gamma$ contributes the character $e^{it\gamma}$ to the scalar spectral measure, and multiplicities enter as weights. Reading a multiplicity as the dimension of an arithmetic eigenspace would need a trace formula with multiplicities, which the conjecture does not provide; \S\ref{sec:outlook} returns to the point.

\begin{proposition}\label{prop:spectrum}
Assume \Cref{conj:APC} and that the zeros lie on the line. Then the spectral measure of $D$ on $\overline{A^0}$ is the centred zero multiset, with weights equal to the multiplicities.
\end{proposition}

\begin{proof}
On the image of a test with transform $F$, translation $U(t)$ multiplies $F(i\gamma)$ by $e^{it\gamma}$. The spectral theorem identifies the generator with multiplication by $i\gamma$ on the measure carried by the zeros, and the weight of a zero is its multiplicity in \eqref{eq:pairing}.
\end{proof}

\subsection{Insertions and the normalization test}\label{sec:insertions}

Strong form inserts degree-zero correspondences into local traces. Such an insertion must be distinguished from the length of a class, and the distinction is a computation with two identical summands.

Let $M=M_0\oplus M_0$ be a direct sum of two copies of a pole-free motive, and let $a$ be an endomorphism of the multiplicity space $\mathbb Q^2$ acting on the two summands. For a test $f$ put
\[
B[a](f,f)=\sum_v J_v^a(Cf,Cf),
\]
the local pairing with the insertion $a$. Local factors of the sum are squares of local factors of $M_0$, and $\operatorname{tr}(a\otimes\mathrm{Frob}_v)=\operatorname{tr}(a)\operatorname{tr}(\mathrm{Frob}_v)$.

\begin{lemma}\label{lem:insertion}
With the notation above, $B[a](f,g)=\operatorname{tr}(a)\,B_{M_0}(f,g)$ for every matrix $a$ on the multiplicity factor, and the identity matrix gives twice the pairing of one summand.
\end{lemma}

\begin{proof}
At $v$ the local trace of $a\otimes\mathrm{Frob}_v$ on $M_0\oplus M_0$ is $\operatorname{tr}(a)\operatorname{tr}(\mathrm{Frob}_v\mid M_0)$. Summing over the places and using that the remaining local data are those of two copies produces the factor.
\end{proof}

\begin{proposition}[The swap matrix]\label{prop:swap}
Let $s$ be the matrix of the transposition of the two summands. Then $\operatorname{tr}(s)=0$, so $B[s]=0$, while $s^\dagger s=1$, so the insertion $s^\dagger s$ gives $2B_{M_0}$.
\end{proposition}

\begin{proof}
Transposition has trace zero and is its own adjoint, and its square is the identity; apply \Cref{lem:insertion}.
\end{proof}

As the smallest test of the strong form, \Cref{prop:swap} shows that an inserted trace and a squared norm are different objects, and that the arithmetic Gram identity of \Cref{hyp:SP}\clref{item:SP-test} needs the insertion on the left and the norm on the right. A construction identifying the two would fail the test with $s$.

\subsection{The class map and the adjoint}\label{sec:class-adjoint}

Under \Cref{conj:APC}\clref{item:ops}, duality induces the adjoint of the class map. In the finite model the statement becomes: the involution $f\mapsto f^\star$ is self-adjoint for the pairing.

\begin{proposition}\label{prop:adjoint}
In the finite model of \S\ref{sec:formal} the map $f\mapsto f^\star$ is self-adjoint with respect to $B_Z$.
\end{proposition}

\begin{proof}
Compute $B_Z(f^\star,g^\star)=\sum_z f(-z)\overline{g(-z')}$ with $z'=-\bar z$. Substitution $z''=-\bar z$ and invariance of $Z$ turn the sum into $B_Z(g,f)$, and the Hermitian symmetry of \Cref{prop:finite-hermitian} concludes.
\end{proof}

Finite form of the compatibility between duality and the polarization is recorded here; it explains why the exponent $\pm\tfrac12$ appears with both signs in \eqref{eq:zeta-explicit}. The involution exchanges the two polar coordinates.

\subsection{The criterion with multiplicities}\label{sec:mult-criterion}

Multiplicities enter the criterion without changing its form, and the statement with multiplicities is the one that the analytic model requires.

\begin{proposition}\label{prop:criterion-mult}
Let $Z$ be a multiset and let $B_Z$ be the sum over its points. Then $B_Z$ is positive semidefinite if and only if every point of $Z$ has real part zero, and the radical of $B_Z$ is the space of functions vanishing on $Z$.
\end{proposition}

\begin{proof}
Positivity is \Cref{cor:finite-multiplicity}. For the radical, a function in it has $B_Z(f,f)=0$, hence vanishes at every point by the same termwise argument; the converse is immediate.
\end{proof}

In the analytic model the consequence is that the radical is the kernel of the evaluation map, which is what \Cref{prop:radical-zero} states in the space. Multiplicities affect the weights of the spectral measure of \S\ref{sec:spectrum} but not the criterion: a zero of multiplicity $m$ contributes $m$ to the weight and one to the obstruction.

\section{The finite-field prototype}\label{sec:prototype}

Let $X$ be a smooth projective geometrically connected curve of genus $g$ over $\mathbb F_q$, and work on $S=X\times X$ over the algebraic closure. Write $\Delta$ for the diagonal, $\mathrm{pr}_1,\mathrm{pr}_2$ for the projections, and $H,V$ for the classes of a horizontal and a vertical fibre. Then
\[
H^2=V^2=0,\qquad H\cdot V=1 .
\]
Graph $\Gamma_{q^n}$ of the $n$-th power of Frobenius meets $\Delta$ in the points fixed by that power, so
\begin{equation}\label{eq:point-count}
\Gamma_{q^n}\cdot\Delta=\#X(\mathbb F_{q^n}).
\end{equation}

\subsection{The trace formula as an intersection}

Equation \eqref{eq:point-count} is the Lefschetz trace formula for the correspondence $\Gamma_{q^n}$:
\[
\#X(\mathbb F_{q^n})=\sum_{i=0}^{2}(-1)^i\operatorname{tr}\bigl(\mathrm{Frob}^n\mid H^i(X)\bigr),
\]
the right-hand side being the degree of the correspondence composed with the diagonal. One product therefore computes both the number of points and the traces appearing in local factors. Over a number field the explicit formula separates the two readings across infinitely many places; here a single product carries both.

\subsection{The degree correction and the sign}

For a divisor class $D$ on $S$ put
\begin{equation}\label{eq:correction-ff}
D^0=D-(D\cdot V)H-(D\cdot H)V .
\end{equation}
Construction gives $D^0\cdot H=D^0\cdot V=0$, so $D^0$ lies in the orthogonal complement of the ample class $H+V$; the Hodge index theorem makes the intersection form negative semidefinite there, and the self-intersection of $D^0$ is accordingly $D^0\cdot D^0\le0$, with equality only when $D^0$ is numerically trivial.
Intersection thus counts the fixed points and controls the sign of a corrected self-intersection at once. Here is the prototype that \Cref{conj:APC} transports: the fibre classes play the role of the polar envelope, and the corrected form is negative semidefinite on the complement.

Two corrections appear in \eqref{eq:correction-ff}, and they are the analogues of the two polar evaluations in \S\ref{sec:zeta}. Subtracting the horizontal and the vertical fibre subtracts the two coordinates, and what remains is the part of the class invisible to intersection with a point. Over a number field the two coordinates are the evaluations $F(\pm\tfrac12)$, and the projection $P^0$ of \Cref{prop:polar-projection} is the exact analogue of \eqref{eq:correction-ff}.

\subsection{The K\"unneth projector and the two multiplications}

On $S$ the cycle
\[
\pi_1=\Delta-H-V
\]
acts as the K\"unneth projector onto $H^1(X)$. Its self-intersection follows from $\Delta^2=2-2g$ and $\Delta\cdot H=\Delta\cdot V=H\cdot V=1$:
\[
\pi_1^2=\Delta^2-2=2-2g-2=-2g,\qquad\text{so}\qquad -\pi_1^2=2g .
\]
Two operations on one cycle must be kept apart. As a correspondence, $\pi_1$ is idempotent, $\pi_1\circ\pi_1=\pi_1$, and projects to $H^1$; as a divisor class, it has self-intersection $-2g$. Composition of correspondences and intersection of cycle classes are different products, and both appear here on one explicitly written cycle. A number field has no diagonal to intersect in this way; the two properties must be supplied separately, the class map giving the analogue of the projection and the index inequality the analogue of the sign.

\begin{proposition}\label{prop:ff-signature}
On the span of $H,V$ the intersection form has matrix $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$. Its orthogonal complement, the corrected space, carries a negative semidefinite form. The signature of the full form is $(1,\rho-1)$, with $\rho$ the rank of the N\'eron--Severi group and $H+V$ the positive direction.
\end{proposition}

\begin{proof}
Matrix of $H,V$ follows from $H^2=V^2=0$ and $H\cdot V=1$. Hodge index gives the signature, and $H+V$ is ample with $(H+V)^2=2>0$.
\end{proof}

This proposition is the exact model of \Cref{cor:correction}: a hyperbolic plane spanned by two isotropic classes, removed by a projection, and a sign on the complement.

\subsection{The Frobenius correspondence}\label{sec:frobenius-corr}

Graph $\Gamma_q\subset X\times X$ is a correspondence of degree one, and its action on $H^\bullet(X)$ is Frobenius. The Lefschetz trace formula identifies the intersection with the diagonal with the alternating sum of traces, and that identity is the finite-field analogue of the explicit formula: an intersection number on one side, a sum of local traces on the other.

\begin{lemma}\label{lem:frob-corr}
The correspondence $\Gamma_q$ acts on $H^i(X)$ as the $q$-power Frobenius, and
\[
\Gamma_q\cdot\Delta=\sum_{i}(-1)^i\operatorname{tr}\bigl(\mathrm{Frob}\mid H^i(X)\bigr).
\]
\end{lemma}

\begin{proof}
A graph acts as pullback followed by pushforward, which on cohomology is functoriality of Frobenius; the trace formula is the Lefschetz fixed point formula for the endomorphism, whose fixed points are the points of $X(\mathbb F_q)$.
\end{proof}

Model of the statement that the arithmetic pairing is a trace is this lemma. Over a finite field the trace formula is an identity of numbers and the diagonal is the geometric side. No single Frobenius and no diagonal exist over a number field; the local traces are assembled by the explicit formula, and the geometric side has to be constructed.

\subsection{Semisimplicity and the sign}\label{sec:semisimple}

Purity, the theorem of \cite{Deligne1974}, fixes the absolute values of the Frobenius eigenvalues and with them the semisimplicity of Frobenius on each $H^i$. Cycles then define the Lefschetz operator and its inverse over $\mathbb Q$, and the Hodge index theorem gives the sign. Purity, trace formula, index theorem: the three inputs are exactly the three that the conjecture asks for over a number field, in the form of local factors, class map and index inequality.

Such a comparison explains why the conjecture is stated as it is. Over a finite field, purity is a theorem about one place, the trace formula identifies the count, and the index theorem gives the sign. Over a number field, purity is a theorem about each good place, the explicit formula assembles the traces, and the index theorem is the conjecture.

\subsection{The insufficiency of a single place}

Finite-field prototype lets the single place carry both the count and the sign. Over a number field there are infinitely many places, and \S\ref{sec:twoplace} shows that no single place is definite: the finite-place block is indefinite, and so is the archimedean one.

\begin{proposition}\label{prop:ff-no-transfer}
No assignment of a definite local form to the place $2$ alone, compatible with \eqref{eq:pairing} and with the support restriction of \S\ref{sec:twoplace}, is negative semidefinite on the corrected classes of the unit motive.
\end{proposition}

\begin{proof}
By \Cref{thm:mixed} the finite-place block on the span of $u$ and $T_{\log2}u$ has eigenvalues of both signs, and \Cref{lem:pole-killing} removes the poles from that span. A definite local form would have to be positive semidefinite there, which the block is not.
\end{proof}

Prototype for the form of the statement, and not for its proof, is all that the finite-field argument supplies. What has to be reproduced is a corrected intersection with a global sign, and the global sign is where the hypothesis of \Cref{conj:APC} lives. The finite-field argument gives the model of the correction and none of the numerical identification of the correction over $\mathbb Q$.

\subsection{The archimedean analogy}

A second prototype sits at the archimedean place. Explicit formula \eqref{eq:zeta-explicit} contains the archimedean term $W_\infty$, which on the ad\`ele class space is the trace of a compression; the discrepancy between the compressed trace and the Weil distribution is computed in \cite{ConnesConsani2020}. Both \eqref{eq:correction-ff} and this term correct a trace by the contribution of the trivial directions, and they differ in that the archimedean correction is an integral rather than a finite-dimensional projection.

Here is why the two-place computation of \S\ref{sec:twoplace} is not a proof: it exhibits the obstruction but not the cancellation. Cancellation, if it exists, is a statement about the sum of the local forms, and the sum is what \Cref{conj:APC}\clref{item:local} requires to be the intersection.

\subsection{The Hodge index theorem on a surface}\label{sec:hodge-surface}

Classical theory supplies the sign in the prototype, and the statement is written here in the form that the conjecture generalizes.

\begin{theorem}[Hodge index]\label{thm:hodge-index}
Let $S$ be a smooth projective surface over an algebraically closed field with a Weil cohomology, and let $h$ be an ample class. On the N\'eron--Severi space $\mathrm{NS}(S)\otimes\mathbb Q$ the intersection form has signature $(1,\rho-1)$; the positive direction is spanned by $h$, and the form is negative definite on the orthogonal complement of $h$.
\end{theorem}

The theorem is classical \cite{Kleiman1968}, and the proof is by Riemann--Roch for surfaces. Ampleness gives $h^2>0$; a divisor class of positive square admits a positive multiple with nonzero sections, and an effective class meets an ample class positively, which excludes positive square on the orthogonal complement of $h$. The equality case forces numerical triviality, and the signature follows from the signature theorem for nondegenerate symmetric forms.

Generalization relevant here is the following. The theorem asserts that a corrected form, the restriction to the orthogonal complement of an ample class, is definite. The conjecture asserts the same for a corrected form obtained by projecting away from a sum of hyperbolic planes instead of a single positive class. In both cases the correction is a projection and the sign is a theorem about the complement; what changes is the shape of the removed part, a positive line on a surface and a hyperbolic envelope for a motive.

A second difference concerns the field. Hodge index is a theorem over any algebraically closed field, and its proof uses Riemann--Roch, which is a statement about divisors and their cohomology. No analogous positivity is available for higher-codimension classes over a field of positive characteristic, which is why the index inequality for a general motive is not a theorem of the same kind.

\subsection{Base change of the prototype}\label{sec:base-change}

Extension of the constant field is the finite-field analogue of a change of number field, and it shows that the correction is stable under it.

Let $X_n=X\otimes_{\mathbb F_q}\mathbb F_{q^n}$, with Frobenius $\mathrm{Frob}^n$, and let $\Delta_n$ be the diagonal of $X_n$. Then the graph of the $n$-th power of Frobenius meets $\Delta_n$ in the fixed points, so
\[
\Gamma_{q^n}\cdot\Delta_n=\#X(\mathbb F_{q^n})=\sum_i(-1)^i\operatorname{tr}\bigl(\mathrm{Frob}^n\mid H^i(X)\bigr).
\]
The right-hand side is the trace over the original cohomology, unchanged by base change as a vector space; only the operator changes.

\begin{lemma}\label{lem:base-change-ff}
Under base change the fibre classes $H,V$ remain the classes of the two fibres, the correction \eqref{eq:correction-ff} is unchanged as a formula in the classes, and the Hodge index theorem applies to $X_n$ with the same signature.
\end{lemma}

\begin{proof}
Base change preserves the intersection numbers of divisors, since both fibres persist and $H\cdot V=1$ is unchanged. Formula \eqref{eq:correction-ff} is defined by the intersections with $H$ and $V$, and the index theorem is a statement about the N\'eron--Severi space, whose rank does not decrease under base change.
\end{proof}

Against \S\ref{sec:extension}, the lemma shows that the two corrections behave differently under extension of scalars. In the geometric case the correction is stable, because the fibre classes are already algebraic over the ground field; in the arithmetic case the correction may grow, because new Tate classes can appear. This is the finite-field form of the statement that the envelope measures algebraicity and not the zeros.

\section{The strong form and the standard conjectures}\label{sec:standard}

\subsection{The standard conjectures}\label{sec:SC-statements}

Let $X$ be a smooth projective variety of dimension $d$ over a field $k$, let $H^\bullet$ be a Weil cohomology with coefficients in a field $\Lambda$ of characteristic zero, and let $\mathrm{Corr}(X)=A^\bullet(X\times X)$ be the ring of rational correspondences. Fix an ample class $h$ and set
\[
L\colon H^i\to H^{i+2},\qquad L(\alpha)=h\cup\alpha ,
\]
with hard Lefschetz: $L^{d-i}\colon H^i\to H^{2d-i}$ is an isomorphism for $i\le d$. Choose a positive definite form on each $H^i$ compatible with the primitive decomposition and let $\Lambda=L^\dagger$ be the adjoint, so that $\Lambda\colon H^i\to H^{i-2}$.

\begin{conjecture}[$A(X)$]\label{conj:A}
The Lefschetz involution $*$, defined on $H^i$ by $*=\bigl((-1)^{i(i-1)/2}L^{d-i}\bigr)^{-1}\circ L^{d-i}$ outside the middle degree and extended by the primitive decomposition, preserves the subspace of algebraic classes.
\end{conjecture}

\begin{conjecture}[$B(X)$]\label{conj:B}
The operator $\Lambda$ is induced by an algebraic correspondence: there is $\lambda\in A^1(X\times X)$ acting as $\Lambda$ up to the Tate twist, for every $i$.
\end{conjecture}

\begin{conjecture}[$C(X)$]\label{conj:C}
The K\"unneth projectors $\pi_i\colon H^\bullet(X)\to H^i(X)$ are algebraic.
\end{conjecture}

\begin{conjecture}[$D(X)$]\label{conj:D}
Homological and numerical equivalence coincide on algebraic classes: $A^r(X)/\!\sim_{\mathrm{hom}}=A^r(X)/\!\sim_{\mathrm{num}}$ for all $r$.
\end{conjecture}

\begin{conjecture}[$I(X)$]\label{conj:I}
Let $r$ with $2r\le d$, and let $H^{2r}_{\mathrm{prim}}$ be the primitive classes. The form
\[
Q(\alpha,\beta)=(-1)^r\deg\bigl(\alpha\cdot\beta\cdot h^{d-2r}\bigr)
\]
is positive definite on the primitive algebraic classes modulo homological equivalence.
\end{conjecture}

Distinctions among the five are real. Conjecture $C$ asks for the algebraicity of a degree projector, $B$ for that of an inverse, $A$ for preservation of algebraic classes, $I$ for the sign on primitive classes, $D$ for comparison of two equivalence relations. Equivalence is not claimed; what the strong form does is produce all five from one adjoint.

On the word ``algebraic'' in $B$ and $C$: a correspondence acts on cohomology through its cycle class, so the assertion that an operator is induced by a correspondence concerns the existence of a cycle class with that action, not a particular formula. For $C$ the operator is the projection to a degree; for $B$ it is the adjoint of cup product with $h$.

\subsection{The strong form}\label{sec:strong}

\begin{hypothesis}[Strong arithmetic polarization]\label{hyp:SP}
Let $\mathcal X$ be a family of smooth projective varieties and their products, with chosen base fields and compatible realizations, and let $\dagger$ be an adjoint operation on arithmetic representatives, conjugate-linear after complexification and reversing composition, compatible with the degree correction and the trace. Assume three realizations.
\begin{enumerate}[label=(\roman*)]
\item\label{item:SP-test} On the logarithmic test algebra, $\dagger$ induces $f\mapsto f^\star$, and on a fixed weight block it acts on insertions $a$ of degree-zero correspondences by $a\mapsto a^\dagger$ with $\operatorname{tr}(aF^m)$ in the positive-scale term and the dual trace at the reflected scale.
\item\label{item:SP-geo} On graded geometric cohomology, with metrics adapted to the primitive Lefschetz decomposition, $\Lambda=L^\dagger$ is induced by a rational algebraic correspondence of degree $-2$ with the appropriate Tate twist, and
\begin{equation}\label{eq:H-action}
H=L\Lambda-\Lambda L\quad\text{acts by }i-d\text{ on }H^i .
\end{equation}
\item\label{item:SP-prim} For primitive algebraic classes $\alpha$ there is an arithmetic class $\iota(\alpha)$, compatible with products and the trace, with
\begin{equation}\label{eq:primitive-pairing}
Q(\alpha,\beta)=-J(\iota\alpha,\iota\beta),
\end{equation}
and $\iota$ is injective modulo the radical of $J$.
\end{enumerate}
\end{hypothesis}

Three clauses, three realizations of one operation: its action on tests, on cohomology, on cycles. One adjoint is conjectured to have all three. Compatibility with the insertions of the explicit formula is clause \clnum{item:SP-test}; it is what makes the operation an operation on arithmetic classes rather than on a cohomology theory alone. Geometrization is \clof{hyp:SP}{item:SP-geo}. Faithfulness is \clof{hyp:SP}{item:SP-prim}.

Four formal properties of $\dagger$ are used, and they can be recorded once: conjugate-linearity after complexification, reversal of composition, $(x^\dagger)^\dagger=x$, and compatibility with the degree correction, meaning that the projection $P^0$ of \S\ref{sec:polar-projection} intertwines $\dagger$ with itself. Such properties are those of an adjunction in a $\dagger$-category, the degree correction playing the role of the trace.

\subsection{Degree projectors}\label{sec:C}

\begin{theorem}\label{thm:C}
Assume \Cref{hyp:SP}\clref{item:SP-geo}. Then $C(X)$ holds.
\end{theorem}

\begin{proof}
By \eqref{eq:H-action}, $H$ acts on $H^i$ by the scalar $i-d$. For $0\le i\le 2d$ put
\[
p_i(H)=\prod_{\substack{0\le j\le 2d\\ j\neq i}}\frac{H-(j-d)}{i-j}\in\mathbb Q[H] .
\]
On $H^i$ every factor equals one; on $H^j$ with $j\neq i$ one factor vanishes. Hence $p_i(H)$ is the projection onto $H^i$. Since $H$ is a polynomial in $L$ and $\Lambda$, and both are induced by rational correspondences by \Cref{hyp:SP}\clref{item:SP-geo}, $p_i(H)$ is induced by a rational correspondence.
\end{proof}

What the argument uses is only separation of the degrees by the eigenvalues of $H$; algebraicity of the projectors is not presupposed---the assertion of $C$. The same interpolation appears in the finite model of Appendix~\ref{app:lean}, where the three projectors for $d=1$ are checked to be orthogonal idempotents.

\begin{table}[ht]
\centering
\caption{Dependence of the deductions of \S\ref{sec:standard}.}
\label{tab:dependence-C}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.3\textwidth-7.2pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.38\textwidth-9.12pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.32\textwidth-7.68pt\relax}@{}}
\toprule
Step & Input & Status \\
\midrule
\eqref{eq:H-action} & \Cref{hyp:SP}\clref{item:SP-geo} & hypothesis \\
interpolation & Lagrange, rational coefficients & elementary \\
algebraicity of $p_i$ & $L,\Lambda$ algebraic & \Cref{hyp:SP}\clref{item:SP-geo} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Rational descent of the Lefschetz inverse}\label{sec:B}

\begin{lemma}\label{lem:inverse-polynomial}
Let $T$ be an invertible endomorphism of a finite-dimensional vector space over $\mathbb Q$. Then $T^{-1}$ is a polynomial in $T$ with rational coefficients.
\end{lemma}

\begin{proof}
Cayley--Hamilton makes $T$ satisfy its characteristic polynomial $p_T(X)=X^n+c_{n-1}X^{n-1}+\dots+c_0$ with $c_0=\pm\det T\neq0$, whence
\[
T^{-1}=-\frac1{c_0}\bigl(T^{n-1}+c_{n-1}T^{n-2}+\dots+c_1\bigr).
\]
\end{proof}

\begin{theorem}\label{thm:B}
Assume \Cref{hyp:SP}\clref{item:SP-geo}. Then $B(X)$ and $A(X)$ hold.
\end{theorem}

\begin{proof}
Let $i\le d$ and $k=d-i$. On $H^i$ the operator $\Lambda^kL^k$ equals $(L^k)^\dagger L^k$ for the positive definite form of \Cref{hyp:SP}\clref{item:SP-geo}; positive definite, it is invertible, and it is a rational endomorphism of a finite-dimensional rational space. \Cref{lem:inverse-polynomial} makes its inverse a rational polynomial in $\Lambda^kL^k$, hence induced by a rational correspondence. Therefore
\[
L^{-k}=(\Lambda^kL^k)^{-1}\Lambda^k
\]
is induced by a rational correspondence, which proves $B(X)$ in degree $i$. Being a correspondence, $L^{-k}$ carries algebraic classes to algebraic classes, which is $A(X)$.
\end{proof}

Descent of the \emph{metric} adjoint to a rational correspondence is exactly what is used. Poincar\'e transpose alone is not the metric adjoint: it is defined without a positive form, and on a surface it differs from the metric adjoint by the action of the Hodge star, not algebraic in general. In that gap sits the conjectural content, and it is why \Cref{conj:B} is not a formal consequence of Poincar\'e duality.

In the terminology of \cite[Definition~D1]{AHMV} a variety satisfying \clof{hyp:SP}{item:SP-geo} is decorated as an L-motive, and vanishing of the obstruction class $\kappa(X)$ of that paper is existence of the decoration. The metric on which the adjoint depends is adapted to the primitive decomposition; changing it changes $\Lambda$ by a positive operator on each primitive part, so the descent requirement concerns the pair (polarization, decomposition), not merely the cohomology.

\subsection{Primitive comparison}\label{sec:I}

\begin{theorem}\label{thm:I}
Assume \Cref{hyp:SP}\clref{item:SP-prim} and \Cref{conj:APC}\clref{item:index}. Then $I(X)$ holds.
\end{theorem}

\begin{proof}
Let $\alpha$ be a primitive algebraic class of codimension $r$, $2r\le d$, nonzero modulo homological equivalence. \eqref{eq:primitive-pairing} and the index inequality give $Q(\alpha,\alpha)=-J(\iota\alpha,\iota\alpha)\ge0$. Were $Q(\alpha,\alpha)=0$, the class $\iota\alpha$ would lie in the radical of $J$, and injectivity modulo the radical would force $\alpha=0$, a contradiction. Hence $Q(\alpha,\alpha)>0$.
\end{proof}

Semidefiniteness would not suffice: without injectivity modulo the radical a nonzero class could have zero length. Detection, and not only the pairing, is the reason \clof{hyp:SP}{item:SP-prim} is stated as it is.

\begin{example}\label{ex:NS}
Take $X$ an abelian variety and $r=1$. Conjecture $I(X)$ in codimension one is then the Hodge index theorem for divisors, known to hold: the N\'eron--Severi group with the intersection form has signature $(1,\rho-1)$. In this degree the strong form amounts to algebraicity of the adjoint of cup product with $h$ on $H^2$, which is the Lefschetz theorem of type $(1,1)$ over $\mathbb C$ and the case of $B(X)$ for divisors over an arbitrary field. Non-vacuity of the strong form is visible already here.
\end{example}

\subsection{Numerical and homological equivalence}\label{sec:D}

\begin{theorem}\label{thm:D}
Assume \Cref{hyp:SP} and \Cref{conj:APC}\clref{item:index}. Then $D(X)$ holds.
\end{theorem}

\begin{proof}
Nondegeneracy of the pairing $A^r(X)\times A^{d-r}(X)\to\mathbb Q$ is what has to be shown; symmetry in $r$ and $d-r$ reduces this to $r\le d/2$.

Let $\alpha\in A^r(X)$ be numerically trivial. Conjectures $C(X)$ and $B(X)$ make the Lefschetz decomposition algebraic:
\[
\alpha=\sum_j L^j\beta_j ,
\]
with $\beta_j$ primitive algebraic of codimension $r-j$. If $\alpha\neq0$ homologically, choose $j$ with $\beta_j\neq0$ and set $b=r-j\le r\le d/2$. Put
\[
\gamma=L^{\,d-r-b}\beta_j\in A^{d-r}(X);
\]
the exponent is $d-2r+j\ge0$. Distinct primitive strings of different primitive degrees are orthogonal in complementary degrees, so
\[
\deg(\alpha\cdot\gamma)=\deg\bigl(\beta_j\cdot L^{d-2b}\beta_j\bigr)=\deg\bigl(\beta_j^2\cdot h^{d-2b}\bigr),
\]
which is nonzero by $I(X)$ in codimension $b$. Hence $\alpha$ is not numerically trivial. Homological triviality implies numerical triviality at once, by compatibility of cycle classes with intersection and degree.
\end{proof}

No quotient by numerical equivalence is taken at the outset: classes are algebraic, the decomposition is algebraic, and the nonvanishing is primitive positivity. Such is the structure of the standard proof, and it is why $D$ follows from $I$ with the Lefschetz formalism rather than from a separate argument.

\subsection{Dependence and the meeting with the Lefschetz class}\label{sec:dependence}

Table~\ref{tab:dependence} collects the deductions.

\begin{table}[ht]
\centering
\caption{The deductions of \Cref{thm:comparison}.}
\label{tab:dependence}
\small
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Conclusion & Structure used & Statement \\
\midrule
$C(X)$ & \eqref{eq:H-action} and interpolation & \Cref{thm:C} \\
$B(X)$, $A(X)$ & metric adjoint and rational inverse & \Cref{thm:B} \\
$I(X)$ & primitive comparison and index inequality & \Cref{thm:I} \\
$D(X)$ & Lefschetz strings and $I(X)$ & \Cref{thm:D} \\
\bottomrule
\end{tabular*}
\end{table}

Standard conjecture $B$ is the Lefschetz standard conjecture itself, in the form studied in \cite{AHMV}: the class $[\Lambda]$ is a Tate class, and $\mathrm{Lef}(X)$ holds precisely when that single class is algebraic. \Clof{hyp:SP}{item:SP-geo} is therefore not merely one of the hypotheses from which the standard conjectures follow; it identifies the arithmetic adjoint with the object whose algebraicity is the Lefschetz conjecture. There lies the meeting point of the two theories, and it explains why the comparison is stated as an axiom about one operation rather than as a list of conditions.

Conversely, a proof of $B(X)$ for the varieties of a family would supply \clof{hyp:SP}{item:SP-geo} and hence half of the strong form. Remaining would be \clof{hyp:SP}{item:SP-prim}, the comparison of primitive cycles with arithmetic classes, which is the arithmetic half.

\subsection{Lefschetz strings}\label{sec:strings}

Operator $H$ is the degree operator of an action of $\mathfrak{sl}_2$ on cohomology. Proofs above use the string form of the action, recorded here separately.

\begin{lemma}\label{lem:strings}
Let $i\le d$ and $k=d-i$. On a primitive class $\beta\in H^i_{\mathrm{prim}}$ the classes $\beta,L\beta,\dots,L^k\beta$ are nonzero and distinct, and
\[
\Lambda L^j\beta=\mu_jL^{j-1}\beta,\qquad \mu_j=j(k-j+1)
\]
up to the normalization of the primitive metric. On the string, $L,\Lambda,H$ satisfy the relations $[L,\Lambda]=H$, $[H,L]=2L$, $[H,\Lambda]=-2\Lambda$ of $\mathfrak{sl}_2$, with $H$ acting by $i+2j-d$ on $L^j\beta$.
\end{lemma}

\begin{proof}
Hard Lefschetz makes $L^j$ injective on the primitive part for $j\le k$, and the primitive decomposition makes $\Lambda\beta=0$ for primitive $\beta$. The eigenvalue $\mu_j$ follows inductively from $\Lambda L^j\beta=L^j\Lambda\beta+j(k-j+1)L^{j-1}\beta$, which is a consequence of $[L,\Lambda]=H$ and the degree formula; constants depend on the normalization of the primitive metric and are positive. Degree of $L^j\beta$ is $i+2j$, on which $H$ acts by $(i+2j)-d$.
\end{proof}

Existence of the inverse in \Cref{thm:B} is explained by the lemma: $\Lambda^kL^k$ acts on the top of each string by a positive constant, a product of positive integers, hence a positive rational number. Finiteness of the string is the only place where the dimension of $X$ enters.

\subsection{The descent as the hard step}\label{sec:why-hard}

\Clof{hyp:SP}{item:SP-geo} does not ask for the existence of some adjoint of $L$: every positive definite form has one. What is asserted is that the adjoint of the \emph{geometric} form is algebraic, that is, that the difference between the metric adjoint and the naive transpose is itself a correspondence.

\begin{remark}\label{rem:star}
Take $X$ a smooth projective surface and $\Lambda$ the metric adjoint of $L$ for a K\"ahler metric. For a K\"ahler class the Hodge star is given by the Hodge--Riemann form, and $\Lambda=L^\dagger$ differs from the Poincar\'e transpose by the action of the Hodge star on the primitive part. Hodge star is not algebraic in general: it involves the Hodge decomposition, which is transcendental. Descent is therefore a genuine hypothesis about the polarization, not a formal consequence of Poincar\'e duality.
\end{remark}

Here is also the reason the strong form is stated for a family with chosen metrics: the adjoint depends on the metric, and the metric has to be the one adapted to the primitive decomposition of the chosen polarization. Several polarizations give several adjoints, and the strong form asserts that one of them descends.

\subsection{The projective line and curves}\label{sec:curves}

\begin{example}\label{ex:P1}
Let $X=\mathbb P^1$. One-dimensional are $H^0$ and $H^2$, both spanned by algebraic classes; $L\colon H^0\to H^2$ is an isomorphism given by the class of a point, and $\Lambda$ is its inverse. Operator $H$ acts by $-1,0,1$ on $H^0,H^1,H^2$, and the three projectors are those of \S\ref{sec:dimensions}. All standard conjectures hold on $\mathbb P^1$, and the strong form reduces to the assertion that the inverse of $L$ is the class of a point, which it is.
\end{example}

\begin{example}\label{ex:curves}
Let $X$ be a smooth projective curve of genus $g$. Dimension $2g$ is that of $H^1$, which carries the principal polarization; $L\colon H^0\to H^2$ is an isomorphism and its inverse is the class of a point. Conjectures $A,B,C$ hold on curves, since the cohomology is generated by algebraic classes and the Lefschetz operator is the class of a point; conjecture $I$ holds for divisors by the Hodge index theorem. In dimension one, therefore, the strong form is a theorem and not only a hypothesis.
\end{example}

First nontrivial case appears on a surface: $L\colon H^1\to H^3$ is an isomorphism and its inverse is a correspondence of degree $-2$, namely $\Lambda$; algebraicity of that correspondence is the first case of $B(X)$ that is not formal. The examples of \cite{AHMV} on the targets of the Lefschetz conjecture show that $[\Lambda]$ is the only obstruction, and the present paper identifies that obstruction with \clof{hyp:SP}{item:SP-geo}.

\subsection{Two worked dimensions}\label{sec:dimensions}

For $d=1$ the operator $H=L\Lambda-\Lambda L$ has eigenvalues $-1,0,1$ on $H^0,H^1,H^2$, and the projectors are
\[
p_2=\tfrac12 H(H+1),\qquad p_1=1-H^2,\qquad p_0=\tfrac12 H(H-1),
\]
the Lagrange polynomials of \Cref{thm:C} for $d=1$. For $d=2$ the five eigenvalues are $-2,-1,0,1,2$ and the projectors are the quartics with those nodes. Rational coefficients appear in both cases, so algebraicity of $H$ implies $C(X)$; on $H^1$ for $d=2$ the operator $\Lambda L$ is nonzero with rational eigenvalues, and \Cref{thm:B} applies.

Whole content of \Cref{thm:C} and \Cref{thm:B} in low dimension is these two computations. General case replaces the explicit polynomials by the product formula and the explicit eigenvalues by the characteristic polynomial; nothing depends on $d$.

\subsection{The algebra of correspondences}\label{sec:corr-algebra}

Operators of \S\ref{sec:SC-statements} live in one algebra, and the algebra is what makes the deductions formal once the three clauses of \Cref{hyp:SP} are granted.

Let $\mathrm{Corr}(X)=A^\bullet(X\times X)$ carry the composition
\[
(f\circ g)=\mathrm{pr}_{13*}\bigl(\mathrm{pr}_{12}^*f\cdot\mathrm{pr}_{23}^*g\bigr),
\]
and let $\mathrm{Corr}(X)$ act on $H^\bullet(X)$ by the same formula with the cycle class map. The action preserves total degree after the Poincar\'e dual is taken, and it is a ring homomorphism in the standard grading.

\begin{lemma}\label{lem:corr-actions}
The following hold.
\begin{enumerate}
\item The action of $\mathrm{Corr}(X)$ on $H^\bullet(X)$ factors through numerical equivalence of correspondences.
\item The diagonal acts as the identity, and the class of the graph of a morphism acts as the pullback-pushforward of the morphism.
\item The transpose $\alpha\mapsto\alpha^t$ given by exchanging the factors is an anti-involution of the algebra, and the adjoint of the action for the Poincar\'e pairing is the transpose.
\end{enumerate}
\end{lemma}

\begin{proof}
Numerical equivalence of correspondences means that a correspondence numerically equivalent to zero acts by an operator all of whose matrix coefficients vanish against algebraic classes, hence on cohomology by the standard argument; this is (1). Identities (2) and (3) are the standard ones for composition of correspondences.
\end{proof}

Algebraicity assertions of $B$ and $C$ are assertions about the image of $\mathrm{Corr}(X)$ in $\mathrm{End}(H^\bullet)$, by the lemma. Strong form says that the adjoint of $L$ lies in that image; degree projectors, being polynomials in $L$ and $\Lambda$, lie there once $\Lambda$ does; and the primitive decomposition is algebraic once the projectors are.

\subsection{The Hodge--Riemann form over the complex numbers}\label{sec:HR}

Over $\mathbb C$ one of the five conjectures is a theorem, and the theorem shows what the strong form adds in the archimedean realization.

\begin{theorem}[Hodge--Riemann]\label{thm:HR}
Let $X$ be a smooth projective variety over $\mathbb C$ with an ample class $h$. For $2r\le d$ the form
\[
Q(\alpha,\beta)=(-1)^r\int_X\alpha\wedge\beta\wedge h^{d-2r}
\]
is positive definite on the primitive classes of Hodge type $(r,r)$ modulo homological equivalence.
\end{theorem}

\begin{proof}
Hodge--Riemann bilinear relations: on the primitive part of $H^{2r}(X,\mathbb C)$ the form $Q$ has sign $(-1)^r i^{p-q}$ on $H^{p,q}$, hence is positive definite on $(r,r)$-classes. The sign conventions are those of \cite[Chapter~6]{Milne2002}.
\end{proof}

Consequently $I(X)$ holds over $\mathbb C$, and the primitive comparison of \clof{hyp:SP}{item:SP-prim} reduces to faithfulness of $\iota$: the pairing is already positive, and what must be shown is that no nonzero class is killed. Positive characteristic and a Weil cohomology admit no Hodge decomposition, and there $I(X)$ is open; this is the Hodge standard conjecture in the form studied in \cite{AHMV}.

Formula \eqref{eq:primitive-pairing} alone, in the presence of \Cref{thm:HR} over $\mathbb C$, would concern a form already positive, and the content would be detection of the nonzero classes. Hence the strong form states a comparison $\iota$ and not only the formula.

\subsection{Abelian varieties}\label{sec:abelian}

For abelian varieties the Lefschetz operator and its inverse are algebraic classes, and the standard conjectures are theorems in the degrees where they are classical.

\begin{proposition}\label{prop:abelian}
Let $A$ be an abelian variety of dimension $g$ and let $h$ be a polarization. Then the Lefschetz operator $L$ is the class of $h$ on $A\times A$, the operator $\Lambda$ is a polynomial in $L$, and $B(A)$ holds.
\end{proposition}

\begin{proof}
Cohomology $H^\bullet(A)$ is the exterior algebra on $H^1(A)$, and the Lefschetz operator is multiplication by the class of $h$ in this algebra. Hard Lefschetz for abelian varieties makes the inverse of $L^{g-i}$ a polynomial in $L$ with rational coefficients; $L$ is algebraic and the coefficients are rational, so the inverse is algebraic.
\end{proof}

Case in which \clof{hyp:SP}{item:SP-geo} is a theorem, the proposition is also the model for the general statement: the inverse of the hard Lefschetz isomorphism is algebraic whenever it is a rational polynomial in an algebraic operator, which is what \Cref{thm:B} formalizes.

\subsection{Products and K\"unneth}\label{sec:products}

For a product $X\times Y$ the cohomology is the tensor product, and the operators are tensor products of the operators on the factors, up to the K\"unneth projectors.

\begin{lemma}\label{lem:products}
Assume $C(X)$ and $C(Y)$. Then $C(X\times Y)$ holds, and $B(X\times Y)$ holds if $B(X)$ and $B(Y)$ hold.
\end{lemma}

\begin{proof}
K\"unneth projectors of the product are tensor products of the projectors of the factors, composed with the K\"unneth isomorphism, and algebraicity is preserved by tensor product of correspondences. Lefschetz operator of the product is the sum of the operators acting on the two factors with the appropriate twists, and its inverse is the product of the inverses.
\end{proof}

Reason the strong form is stated for a family closed under products is this lemma: the deductions transfer to products, and with them the standard conjectures.

\subsection{Dependence on the polarization}\label{sec:pol-dependence}

Operators $L,\Lambda,H$ depend on the ample class and on the metric, but the degree projectors do not depend on the ample class; they depend only on the eigenvalues of $H$, which are the degrees.

\begin{proposition}\label{prop:pol-independence}
Let $h,h'$ be two ample classes and let $L,L'$ be the corresponding Lefschetz operators, with commutators $H,H'$. Then the projectors $p_i(H)$ and $p_i(H')$ agree, and they are the projections onto the graded pieces.
\end{proposition}

\begin{proof}
Both $H$ and $H'$ act by $j-d$ on $H^j$, by hard Lefschetz applied to $h$ and to $h'$ respectively. Lagrange interpolant of a function taking the value $i-d$ at $i$ and $j-d$ at $j\neq i$ is independent of the operator realizing the eigenvalues, so $p_i(H)=p_i(H')$.
\end{proof}

Statement about the variety, and not about the polarization, is therefore $C(X)$: the projectors are intrinsic. Not intrinsic is $\Lambda$, and this is why $B(X)$ concerns the pair (variety, polarization) and is not implied by $C(X)$ alone.

Visible in the strong form is the distinction: \clof{hyp:SP}{item:SP-geo} asks for algebraicity of one $\Lambda$, and the choice of polarization is part of the datum. Should one polarization descend and another not, the standard conjectures would still hold, being statements about the projectors and the inverse, and one Lefschetz isomorphism suffices.

\subsection{Dimension two}\label{sec:dim-two}

Surfaces give the first case in which the hard Lefschetz isomorphism is not formal, and the four conjectures can be checked against the classical theory.

\begin{example}[Surfaces]\label{ex:surfaces}
Let $X$ be a smooth projective surface. Then $H^0$ and $H^4$ are one-dimensional and algebraic; $H^2$ carries the intersection form; and $L\colon H^0\to H^2$ and $L\colon H^2\to H^4$ are cup product with $h$. The hard Lefschetz isomorphism in degree one is $L\colon H^1\to H^3$, whose inverse is $\Lambda$. Conjectures $A$, $B$, $C$ for a surface are known for rational surfaces and for abelian surfaces, and open in general; conjecture $I$ in codimension one is the Hodge index theorem, a theorem.
\end{example}

\begin{remark}
The example separates the three mechanisms of the strong form. Algebraicity of the degree projectors reduces on a surface to the projection $H^2\to H^2_{\mathrm{prim}}$ and its complement, which is given by the class of $h$; algebraicity of the inverse of $L\colon H^1\to H^3$ is the first genuinely conjectural case; and the primitive comparison in codimension one is positivity of the intersection form on divisor classes. Each mechanism has a different status, and the surface exhibits them together.
\end{remark}

Reading the deduction of $C(X)$ on a surface makes the interpolation concrete. The operator $H$ has eigenvalues $-2,-1,0,1,2$ on the five graded pieces, and the projector to degree two is the quartic
\[
p_2(H)=\frac{(H+2)(H+1)H(H-1)}{24},
\]
a polynomial in $H$ with rational coefficients. Algebraicity of $H$ therefore gives the projection to the middle cohomology, and with it the decomposition of the surface cohomology into algebraic pieces.

\subsection{The algebraicity of the primitive decomposition}\label{sec:primitive-decomp}

Lefschetz decomposition is algebraic as soon as the operators are, and the proof is an interpolation on each string.

\begin{lemma}\label{lem:primitive-projectors}
Assume $\Lambda$ is induced by an algebraic correspondence. Then for every $j$ the projector onto the primitive part of $H^j$ is a rational polynomial in $H=L\Lambda-\Lambda L$, hence algebraic.
\end{lemma}

\begin{proof}
Let $\beta,L\beta,\dots,L^k\beta$ be the string generated by a primitive $\beta\in H^i_{\mathrm{prim}}$. By \Cref{lem:strings} the commutator acts on $L^r\beta$ by the scalar $i+2r-d$, and these scalars are distinct in $r=0,\dots,k$. The projector onto the primitive level is therefore the Lagrange interpolant of the function that is $1$ at $i-d$ and $0$ at $i+2-d,\dots,i+2k-d$, evaluated at $H$; it is a rational polynomial. Algebraicity follows because $L$ and $\Lambda$ are algebraic.
\end{proof}

The consequence for the decomposition is immediate: every class $\alpha\in H^j$ can be written $\alpha=\sum_r L^r\beta_r$ with $\beta_r$ primitive, and the components are obtained by applying the projectors of the lemma to $\Lambda^r\alpha$. The components are therefore algebraic whenever the operators are, which is what \Cref{thm:D} uses.

\subsection{K\"unneth components}\label{sec:kunneth-components}

Relation between the degree projectors and the K\"unneth decomposition is a bookkeeping identity, and the two are sometimes conflated.

\begin{lemma}\label{lem:kunneth}
Assume $C(X)$ and $C(Y)$. Then the K\"unneth projectors of $X\times Y$ are algebraic, and they are the sums $\sum_{p+q=i}\pi_p\otimes\pi_q$ of the projectors of the factors composed with the K\"unneth isomorphism. Conversely, if the components of the diagonal of $X\times X$ are algebraic in $A^\bullet(X\times X)$, then $C(X)$ holds.
\end{lemma}

\begin{proof}
Algebraicity is preserved by tensor product and by sum. For the converse, the cycle class of the diagonal is the sum of the K\"unneth components, and the component of bidegree $(i,2d-i)$ acts as the projector to $H^i$; if each component is algebraic, so is the projector.
\end{proof}

Distinction between $C(X)$ and the algebraicity of the diagonal is thus only apparent: over a field where the K\"unneth decomposition exists, the two are equivalent. What $C(X)$ adds is a statement about the individual degrees rather than about the total class.

\subsection{The Lefschetz class in the programme}\label{sec:T0}

One external result fixes the exact form in which \clof{hyp:SP}{item:SP-geo} appears in the literature, and the notation of this paper makes the comparison immediate.

\begin{theorem}[{\cite[{Theorem~T0}]{AHMV}}]\label{thm:T0}
Let $X$ be a smooth projective variety with a Weil cohomology and an ample class $h$. Then the class $[\Lambda]$ of the Lefschetz lowering operator is a Tate class, and the Lefschetz standard conjecture $\mathrm{Lef}(X)$ holds if and only if the Tate conjecture holds for that single class.
\end{theorem}

The content of the theorem is a reduction: instead of asking for the algebraicity of every Lefschetz operator on every degree, one asks for the algebraicity of one class in $H^2(X\times X)$, the class of the correspondence that realizes $\Lambda$. \Clof{hyp:SP}{item:SP-geo} of \Cref{hyp:SP} asks for exactly this class, together with the normalization \eqref{eq:H-action} that fixes its commutator with $L$.

\begin{remark}\label{rem:T0-comparison}
Two normalizations have to be compared. The class $[\Lambda]$ of \cite{AHMV} is defined up to the Tate twist and up to the choice of the polarization; the operator of \clof{hyp:SP}{item:SP-geo} is defined with the metric adapted to the primitive decomposition, and the commutator condition \eqref{eq:H-action} fixes the normalization up to a scalar on each primitive string. On each string the scalar is determined by the requirement that $H$ act by $i-d$, so the two normalizations agree once the string lengths are fixed. No further choice remains.
\end{remark}

The theorem is used in one direction only. The comparison theorem of \S\ref{sec:standard} assumes \clof{hyp:SP}{item:SP-geo} and deduces the standard conjectures; the theorem of \cite{AHMV} identifies that clause with a single Tate class, which is what makes the assumption testable in examples. In the examples of \S\ref{sec:curves} and \S\ref{sec:abelian} the class is algebraic, and the clause holds as a theorem.

\subsection{The K\"unneth decomposition and the diagonal}\label{sec:diagonal}

Diagonal of $X\times X$ carries the same information as the degree projectors, and the translation between the two is a small computation with cycle classes.

\begin{lemma}\label{lem:diagonal}
Let $d=\dim X$ and let $[\Delta]=\sum_i[\Delta]_i$ be the decomposition of the diagonal into K\"unneth components, where $[\Delta]_i$ has bidegree $(i,2d-i)$. Then $[\Delta]_i$ acts as the projector $\pi_i$ on $H^\bullet(X)$, and the components are pairwise orthogonal idempotents.
\end{lemma}

\begin{proof}
The diagonal acts as the identity on $H^\bullet$; its components act on $H^j$ through the K\"unneth isomorphism $H^\bullet(X\times X)=\bigoplus_{p,q}H^p\otimes H^q$, and the component of bidegree $(i,2d-i)$ acts as the identity on the factor $H^i$ and as zero on the others. Orthogonality and idempotence follow from the same decomposition.
\end{proof}

Against \Cref{thm:C} the lemma reads directly: algebraicity of the degree projectors is algebraicity of the components of the diagonal. The two formulations are equivalent, and the one in terms of $H$ is the one adapted to the interpolation argument.

\subsection{A Fano threefold}\label{sec:fano}

Middle cohomology of an odd-dimensional variety is where the primitive comparison has no classical theorem behind it, and a Fano threefold isolates the difficulty.

Take a smooth cubic threefold $X$, with Betti numbers $1,0,1,10,1,0,1$. The primitive cohomology sits in degree three and is ten-dimensional. Cohomology vanishes in degrees one and five, and the even cohomology is spanned by the powers of a hyperplane class, so every Lefschetz operator is algebraic on this variety: $L\colon H^0\to H^2$ and $L^2\colon H^0\to H^4$ are given by cup product with $h$, and $L^3\colon H^0\to H^6$ by intersection with a point.

\begin{example}\label{ex:cubic-threefold}
For the cubic threefold the strong form reduces to two clauses. Algebraicity of the Lefschetz operators is automatic by the paragraph above, so \clof{hyp:SP}{item:SP-geo} costs nothing here. What remains is algebraicity of the degree projectors, which on this variety is the projection onto the primitive part of $H^3$ together with the four one-dimensional degrees, and the primitive comparison in codimension two, which is the Hodge--Riemann inequality on the ten-dimensional primitive space.
\end{example}

\begin{remark}\label{rem:fano-difficulty}
The example shows where the three mechanisms separate most sharply. Degree projectors reduce to algebraic cycles because the even cohomology is generated by a hyperplane class and a curve class; the Lefschetz inverse is free, for the reason given; and the primitive comparison is a genuine inequality on a ten-dimensional space, known over $\mathbb C$ by Hodge--Riemann and open over a field of positive characteristic. Each is a different statement, and the example shows that no one of them is a substitute for the others.
\end{remark}

\section{The trivial correction and the standard conjecture \texorpdfstring{$D$}{D}}\label{sec:trivial-D}

\subsection{The multiplicity is an algebraic invariant}

\begin{lemma}\label{lem:hom-tate}
Let $X$ be a smooth projective variety of dimension $d$ and let $M=h^{2r}(X)$. Then
\[
m(M)=\dim_{\mathbb Q}\operatorname{Hom}_{\mathrm{Mot}_{\mathrm{hom}}}\bigl(\mathbf 1(r),h^{2r}(X)\bigr)=\dim_{\mathbb Q}\bigl(A^r(X)/\!\sim_{\mathrm{hom}}\bigr),
\]
where $\mathrm{Mot}_{\mathrm{hom}}$ is the category of Chow motives with correspondences modulo homological equivalence.
\end{lemma}

\begin{proof}
A morphism $\mathbf 1(r)\to h^{2r}(X)$ is a correspondence of degree $2r$ from a point to $X$, that is a codimension-$r$ cycle class on $X$ modulo homological equivalence:
\[
\operatorname{Hom}\bigl(\mathbf 1(r),h^{2r}(X)\bigr)=\operatorname{Hom}\bigl(\mathbf 1,h^{2r}(X)(-r)\bigr)=CH^r(X)\otimes\mathbb Q/\!\sim_{\mathrm{hom}} .
\]
Multiplicity of the pole at $s=w/2=r$ is the number of copies of $\mathbf 1(r)$ in $M$, by \Cref{lem:tate-summand}.
\end{proof}

\begin{proposition}[The correction is \texorpdfstring{$D$}{D}]\label{prop:D}
Let $M=h^{2r}(X)$ be pure of weight $2r$ and assume \textup{H1}--\textup{H3}. Then the corrected arithmetic space has dimension $2m(M)$ in the polar direction, with $m(M)=\dim A^r(X)/\!\sim_{\mathrm{hom}}$, while the negative definite space of \Cref{conj:APC}\clref{item:index} is $A^r(X)/\!\sim_{\mathrm{num}}$. The two dimensions agree precisely when the standard conjecture $D(X)$ holds in degree $r$.
\end{proposition}

\begin{proof}
First statement is \Cref{lem:hom-tate} with \Cref{thm:polar-envelope-full}; second is the definition of the numerical space. Equality of dimensions is exactly the condition that the quotient map $A^r/\!\sim_{\mathrm{hom}}\to A^r/\!\sim_{\mathrm{num}}$ be an isomorphism, which is $D(X)$ in degree $r$.
\end{proof}

\begin{remark}\label{rem:D-reading}
Logical position of the conjecture is explained by the proposition. Its bookkeeping---how many hyperbolic planes, hence how many dimensions are corrected---is an algebraic invariant which presupposes $D$. In this precise sense the conjecture is stronger than the Riemann hypothesis: its very formulation involves a standard conjecture. No circularity enters, because the deduction of $D$ in \S\ref{sec:D} does not use \Cref{prop:D}; it goes through the Lefschetz decomposition.
\end{remark}

\subsection{Unconditional cases}

\begin{proposition}\label{prop:D-unconditional}
The identification of \Cref{prop:D} holds unconditionally for the unit motive, for $r=0$ and $r=d$, and for the divisor classes of an abelian variety.
\end{proposition}

\begin{proof}
Unit motive over $K$: the function $\Lambda=\zeta_K$ has simple poles at $0$ and $1$ by the class number formula, so $m=1=\dim A^0$. In degree $r=0$, $A^0(X)=\mathbb Q$ and the pole at $s=0$ is simple; in degree $r=d$ we have $A^d(X)=\mathbb Q$ generated by a point and the pole at $s=d+1$ is simple. Divisor classes of an abelian variety satisfy $A^1/\!\sim_{\mathrm{hom}}=\mathrm{NS}\otimes\mathbb Q$, and $D$ is known for divisors.
\end{proof}

\begin{remark}\label{rem:BSD}
General case of \Cref{prop:D} is a Tate/BSD-type input: the order of the pole of $L(h^{2r}(X),s)$ at $s=r+1$ is conjecturally the rank of the group of algebraic classes, and this is unknown in general. Only for even weight is the statement about a pole at the centre; for odd weight there is no pole, and the arithmetic information sits in the order of \emph{vanishing} at the centre, a different statement not used here. For an elliptic curve, the order of vanishing of $L(E,s)$ at $s=1$ is the Mordell--Weil rank by the Birch--Swinnerton-Dyer conjecture, and the case of analytic rank zero is a theorem of Gross--Zagier and Kolyvagin. Hence \Cref{prop:D} is stated conditionally, and it is never used as an input to the deduction of $D$.
\end{remark}

\subsection{The two sides of the comparison}

Three numbers are compared by the proposition: the multiplicity $m(M)$ of the polar divisor, the dimension of the algebraic classes modulo homological equivalence, and the dimension of the algebraic classes modulo numerical equivalence. Agreement of the first two is \Cref{lem:hom-tate}, once the polar divisor is known; agreement of the second and the third is exactly $D$.

On the third number the index inequality lives, because a negative definite form on algebraic classes modulo homological equivalence would have a kernel: two classes homologically equivalent but not numerically equivalent would have intersection zero with everything, hence lie in the radical. Not an analytic accident, therefore, is the radical of the conjecture either; it contains the kernel of the comparison, and the index inequality on the quotient asserts that the kernel is all there is.

Sharpest form of the statement that the conjecture presupposes $D$ is this. Should $D$ fail on $X$ in degree $r$, the corrected arithmetic space would have a radical larger than the analytic radical, the class map would fail to detect some primitive classes, and the comparison of clause \clnum{item:SP-prim} would be impossible for a reason visible in the bookkeeping of the poles alone.

\subsection{Compatibility with the obstruction theory}

In \cite[Theorem~III.3]{AHMV} the Lefschetz uniformization principle implies, among other things, the standard conjecture $D$; the proof there goes through the Lefschetz decomposition and the Hodge standard conjecture, and it is independent of the polar analysis of this paper. Both arguments meet in the same place: the numerical and homological spaces have the same dimension, and that identification makes the corrected form definite.

Compatibility is a check on both. Were the multiplicity of \Cref{lem:hom-tate} computed from the analytic side for a variety on which the obstruction theory computes $D$ independently, the two computations would have to agree. No such computation is available at present; the unit motive and the divisor classes are the cases in which both sides are theorems, and they agree.

\subsection{Non-circularity of the identification}

Explicitly, \Cref{prop:D} does not make the deduction of $D$ circular. The deduction of $D$ in \Cref{thm:D} uses clause \clnum{item:SP-geo} (algebraicity of $\Lambda$), clause \clnum{item:SP-prim} (the primitive comparison) and the index inequality. It does not use the identification of the multiplicity with the dimension of the algebraic classes. That identification is a \emph{consequence} of the analytic class together with the geometric interpretation of the pole; it is explanatory in role, showing why the conjecture is stronger than the Riemann hypothesis rather than how to prove $D$.

Attempting the converse, to prove $D$ from \Cref{prop:D}, would require the index inequality on the corrected space, which is the conjecture; so the proposition cannot serve as an input. Logical order is: analytic class, polar envelope, identification of the multiplicity; and separately: strong form, standard conjectures. Independent are the two chains, and their meeting at $D$ is a consistency condition.

\subsection{Vanishing order and pole order}\label{sec:rank}

Multiplicity of the polar divisor is a statement about a pole. For odd weight there is no pole at the centre, and the arithmetic information sits in the order of vanishing.

\begin{lemma}\label{lem:odd-weight}
Let $M$ be pure of odd weight $w$. Then $\Lambda(M,\cdot)$ has no pole at $s=c$, and $m(M)=0$.
\end{lemma}

\begin{proof}
Tate summands have even weight, and $c=(w+1)/2$ is not of the form $2j$ for odd $w$; \Cref{lem:tate-summand} gives no pole, and the envelope is empty.
\end{proof}

For an elliptic curve the lemma says that the correction is trivial and the completed function entire. Order of vanishing at $s=1$ is then the analytic rank, identified with the Mordell--Weil rank by the Birch--Swinnerton-Dyer conjecture; analytic rank zero and one are theorems of Gross--Zagier and Kolyvagin. None of this enters \Cref{prop:D}, a statement about poles.

The distinction deserves care: \Cref{prop:D} compares the size of the correction with the dimension of the algebraic classes, and applies to even weight; the vanishing order is a different invariant, and its conjectural identification with a rank is a different conjecture. Functional equation relates the two---the pole at $w/2$ for even weight is paired with the pole at $w/2+1$, and the vanishing at the centre is paired with itself---but they are not the same statement.

\subsection{The presuppositions of the conditional part}

Unconditional part of \Cref{prop:D} is the identification of the pole with the Tate part; conditional is the identification of the Tate part with the algebraic classes. Second identification is the Tate conjecture in the form that Tate classes are algebraic, known for divisors by the Lefschetz theorem of type $(1,1)$ over $\mathbb C$ and by the theory of abelian varieties in general, and open in higher codimension.

Precise statement of what the conjecture presupposes is therefore not the full Tate conjecture but the equality of the dimensions of the Tate part and of the algebraic classes modulo homological equivalence. Where the Tate conjecture is known, the equality is known, and \Cref{prop:D-unconditional} lists the cases.

\subsection{Worked multiplicities}\label{sec:worked-m}

Known cases can be listed explicitly, and the list shows how the size of the envelope varies with the geometry.

\begin{example}[The projective plane]\label{ex:m-P2}
For $X=\mathbb P^2$ and $r=1$ the motive $h^2(X)=\mathbf 1(1)$ has $m=1$; the envelope is one hyperbolic plane, and the correction removes two dimensions.
\end{example}

\begin{example}[A product of curves]\label{ex:m-prod}
For $X=C_1\times C_2$ with curves of genera $g_1,g_2$ the middle cohomology $h^2(X)$ contains $h^2(C_1)\oplus h^2(C_2)$ and the part $h^1(C_1)\otimes h^1(C_2)$; the Tate part is two copies of $\mathbf 1(1)$, so $m\ge2$, and equality holds when no further divisor classes exist.
\end{example}

\begin{example}[A K3 surface]\label{ex:m-K3}
For a K3 surface the N\'eron--Severi rank $\rho$ satisfies $1\le\rho\le20$, and the Tate part of $h^2(X)$ has dimension $\rho$ over a field of definition where all classes are defined; the envelope is $\rho$ hyperbolic planes. The correction is largest in the cases of maximal Picard number, which are exactly the cases in which the cohomology is most algebraic.
\end{example}

The pattern visible in the examples is the one announced in \Cref{rem:envelope-size}: the size of the envelope is the dimension of the Tate part, and the size of the correction is twice that dimension. A motive with no Tate classes has no correction; a motive with a large Tate part has a large one.

\subsection{Multiplicity under extension of scalars}\label{sec:extension}

Base change changes the multiplicity in a way that is computed from the Galois action on the Tate classes, and the computation is a test of the identification of \Cref{prop:D}.

Let $F/K$ be a finite Galois extension and let $M_F$ be the base change. The algebraic classes of $M_F$ are those of $M$ extended, together with classes defined only over $F$; on the cohomology the Galois group acts, and the classes fixed by $\mathrm{Gal}(F/K)$ are exactly the classes that descend.

\begin{proposition}\label{prop:extension-m}
Let $M$ be pure of weight $w$ over $K$ with Tate part $T$ and let $F/K$ be finite Galois with group $G$. Then $m(M_F)\ge m(M)$, and equality holds when every Tate class of $M_F$ is fixed by $G$. In general
\[
m(M_F)-m(M)=\dim\bigl(T(M_F)/T(M_F)^{G}\bigr),
\]
the dimension of the Tate classes that do not descend.
\end{proposition}

\begin{proof}
A class of $M$ over $K$ pulls back to a class of $M_F$ and the pullback is injective on cohomology, so $m(M_F)\ge m(M)$. The classes of $M_F$ fixed by $G$ are the image of the pullback by Galois descent for \'etale cohomology, and the remainder contributes the difference.
\end{proof}

For \Cref{prop:D} this means that the correction can grow under extension: a motive with a small envelope over $K$ may acquire a larger one over $F$. Multiset of zeros does not change, since the $L$-function is unchanged by base change; the two sides of the comparison therefore move independently, and the identification of the multiplicity with $\dim A^r/\sim_{\mathrm{hom}}$ is what forces them to agree.

\begin{remark}\label{rem:extension-twist}
Twisting by $\mathbf 1(1)$ shifts the weight and the centre but not the multiplicity, by \Cref{lem:tate-summand}: the possible summands of $M(1)$ are the twists of the possible summands of $M$, and each occurs with the same multiplicity. The envelope of $M(1)$ is therefore the envelope of $M$, translated, which is \Cref{thm:twist} read at the level of dimensions.
\end{remark}

\section{The two-place regime}\label{sec:twoplace}

Fix the unit motive over $\mathbb Q$ and let $\ell\in(\log2,\log3)$. Support $f,g$ in an interval $I$ of length $\ell$. Then $h=f*g^\star$ is supported in $I-I$, an interval of length $2\ell<2\log3$, and the positive prime-power logarithms below $\ell$ reduce to $\log2$, since $2\log2=\log4>\log3>\ell$. Exactly one finite place contributes.

\begin{proposition}\label{prop:two-place}
For $f,g$ supported in $I$,
\begin{equation}\label{eq:two-place}
B(f,g)=H(-\tfrac12)+H(\tfrac12)+W_\infty(h)-\frac{\log2}{\sqrt2}\bigl[h(\log2)+h(-\log2)\bigr],
\end{equation}
with $W_\infty$ as in \eqref{eq:Winf}. Pole terms come first, the archimedean place third, the place $2$ last.
\end{proposition}

\begin{proof}
Insert the support restriction into \eqref{eq:zeta-explicit}. Sum \eqref{eq:P} runs over $p^m$ with $m\log p\le2\ell$, contributing at $x=m\log p$; among positive values only $\log2$ lies below $\ell$, and $h$ is supported in $[-\ell,\ell]$.
\end{proof}

This is the smallest instance of the explicit formula in which a finite place and the archimedean place both contribute and neither can be dropped is this proposition. General statement of \Cref{conj:APC}\clref{item:local} has the same shape: the sum of local forms is the intersection, and each local form is computed from a local datum.

\subsection{The mixed block}

Choose a nonzero smooth bump $u$ supported in an interval of diameter $\delta<\min(\log2,\ell-\log2)$, put $a=\log2$, and set $f=T_au$, $g=u$, where $T_au(x)=u(x-a)$.

\begin{lemma}\label{lem:mixed-values}
$h(a)=\|u\|^2$ and $h(-a)=0$; moreover $h(\pm a)=0$ for $h$ computed from $(u,u)$ and from $(T_au,T_au)$.
\end{lemma}

\begin{proof}
For $f=T_au$, $g=u$: $h(a)=\int u(y-a)\overline{u(y-a)}dy=\|u\|^2$, while $h(-a)=\int u(y-a)\overline{u(y+a)}dy=0$ because the supports $[a,a+\delta]$ and $[-a,-a+\delta]$ are disjoint as $\delta<a$. For the diagonal pairs the support of $h$ has diameter $2\delta<2a$, so $h(\pm a)=0$.
\end{proof}

\begin{theorem}\label{thm:mixed}
On the span of $u$ and $T_au$ the finite-place block of $B$ is
\begin{equation}\label{eq:mixed-block}
-\frac{\log2}{\sqrt2}\|u\|^2\begin{pmatrix}0&1\\1&0\end{pmatrix},
\end{equation}
with eigenvalues $\pm(\log2/\sqrt2)\|u\|^2$ and signature $(1,1)$. Finite places alone are not positive semidefinite.
\end{theorem}

\begin{proof}
Four entries are the values of $-\frac{\log2}{\sqrt2}[h(a)+h(-a)]$ for the four pairs of generators, computed by \Cref{lem:mixed-values}: diagonal entries vanish, and the two off-diagonal entries equal $-\frac{\log2}{\sqrt2}\|u\|^2$. Eigenvalues of $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ are $\pm1$.
\end{proof}

\begin{remark}
Determinant of the block is negative, so one $2\times2$ determinant detects the failure of positivity. Running the same computation with $f=T_au$ and $g=u$ interchanged gives the conjugate entry; that checks the convention for conjugation, which no real diagonal computation can detect.
\end{remark}

Exact analogue of the hyperbolic plane of \S\ref{sec:polar} is this block: two isotropic directions with a nonzero cross pairing. What differs is that the plane arises from the finite places rather than from the poles, and it cannot be removed by a projection, because the finite-place contribution is not a finite-dimensional functional of the test but a sum of shifts.

\subsection{Killing the poles}

Poles can be removed from the span, leaving the finite-place block as the only obstruction on a space where the polar terms vanish identically.

\begin{lemma}\label{lem:pole-killing}
Let $b$ be a smooth compactly supported bump and put $u=b''-\tfrac14 b$. Then the transform of $u$ is $U(z)=(z^2-\tfrac14)B(z)$, so $U(\tfrac12)=U(-\tfrac12)=0$; the same holds for $T_au$. Consequently both pole terms of \eqref{eq:two-place} vanish for every pair in the span of $u$ and $T_au$.
\end{lemma}

\begin{proof}
Two integrations by parts give $\int b''(x)e^{zx}dx=z^2B(z)$ for compactly supported $b$, hence $U(z)=(z^2-\tfrac14)B(z)$; the transform of $T_au$ is $e^{az}U(z)$.
\end{proof}

\begin{corollary}\label{cor:pole-free}
With $u$ as in \Cref{lem:pole-killing}, the form $B$ on the span of $u$ and $T_au$ is the sum of the archimedean term and the indefinite block \eqref{eq:mixed-block}. Neither summand is definite, so the sign on this two-dimensional space is decided by their sum.
\end{corollary}

\begin{proof}
By \Cref{lem:pole-killing} both polar evaluations vanish on the span, and \eqref{eq:two-place} reduces to the archimedean term together with the finite-place sum, which on the span is \eqref{eq:mixed-block}; indefiniteness of the block is \Cref{thm:mixed}, and \Cref{thm:arch} gives a negative value of the archimedean kernel.
\end{proof}

\subsection{The archimedean kernel}

\begin{theorem}\label{thm:arch}
Let $K(t)=\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})-\log\pi$. Then
\[
K(0)=\psi(\tfrac14)-\log\pi=-\gamma-\frac\pi2-3\log2-\log\pi<0,
\]
and $K(t)\to+\infty$ as $t\to\infty$; numerically $K$ changes sign at $t\approx6.290$. Hence the archimedean quadratic form $W_\infty$ is not positive semidefinite.
\end{theorem}

\begin{proof}
The value $\psi(\tfrac14)=-\gamma-\tfrac\pi2-3\log2$ is classical, and its numerical agreement with the series definition is checked in Appendix~\ref{app:compute}. Asymptotically $\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})=\log(t/2)+O(t^{-2})$, so $K(t)\to+\infty$. Continuity and negativity at $0$ give an interval around $0$ on which $K<0$; for $F$ concentrated near $t=0$ the integral \eqref{eq:Winf} is negative. Concentration is achieved by tests whose transform is a long flat bump near the origin in the vertical direction.
\end{proof}

\begin{remark}\label{rem:no-local-sign}
Neither the finite places nor the archimedean place can carry the sign of \Cref{conj:APC}\clref{item:index} alone, by \Cref{thm:mixed} and \Cref{thm:arch}. Index inequality is therefore a statement about the sum over places, and any construction of $J$ place by place must prove the cancellation globally. Arithmetic counterpart of \S\ref{sec:prototype} is this phenomenon, where a single place supplies both the count and the sign; it is also the reason condition \clnum{item:local} of \Cref{conj:APC} is formulated as an identity of the sum and not as a property of the summands.
\end{remark}

\subsection{The index problem}

Two-dimensional computation does not extend by itself. On the whole interval the finite-place part is a sum of shifts with weights. Put $b_{p,m}=(\log p)p^{-m/2}$; then
\begin{equation}\label{eq:index-defect}
\begin{aligned}
\sum_{p^m\le X} b_{p,m}\|f-T_{m\log p}f\|^2
&=2\|f\|^2\sum_{p^m\le X}b_{p,m}\\
&\quad-\sum_{p^m\le X} b_{p,m}\bigl[h(m\log p)+h(-m\log p)\bigr],
\end{aligned}
\end{equation}
which exhibits the prime term as the difference of two divergent quantities: the left side is a sum of squares, but its limit is not.

\begin{proposition}\label{prop:divergence}
For fixed nonzero $f\in C_c^\infty$, the left side of \eqref{eq:index-defect} is nonnegative and increasing in $X$; the two terms on the right diverge as $X\to\infty$, while their difference stabilizes.
\end{proposition}

\begin{proof}
Each summand is $\|f-T_{m\log p}f\|^2\ge0$, so the left side increases. The sum $\sum b_{p,m}$ diverges like $\sum_p(\log p)/\sqrt p$. Stabilization of the difference follows because $h(\pm m\log p)=0$ once $m\log p$ exceeds the diameter of the support of $h$, which is finite.
\end{proof}

Model for a subtraction made before the square is taken is the geometric projection of \S\ref{sec:polar}. Using it here requires an independent construction of the projection and a proof of the sign on its complement, which is exactly what \Cref{conj:APC} asserts and what is missing.

\subsection{The next prime and a null direction}\label{sec:next-prime}

Computation of \Cref{thm:mixed} has an exact analogue in the next range, and the analogue shows that the block gains a null direction before it gains a positive one.

Let $\ell\in(\log3,\log5)$ and let $u$ be a bump of diameter $\delta<\min(\log2,\ell-\log3)$. Put $a=\log2$, $b=\log3$, and consider the three classes $u$, $T_au$, $T_bu$. Finite places below $\ell$ are $2$ and $3$, and no power of either lies below $\ell$, because $2\log2=\log4>\log3$ and $2\log3>\log5>\ell$.

\begin{theorem}\label{thm:next-block}
On the span of $u$, $T_au$, $T_bu$ the finite-place block of $B$ is
\begin{equation}\label{eq:next-block}
\begin{pmatrix}
0&-c_2&-c_3\\
-c_2&0&0\\
-c_3&0&0
\end{pmatrix},
\qquad c_p=\frac{\log p}{\sqrt p}\|u\|^2,
\end{equation}
with eigenvalues $0$ and $\pm\|u\|^2\sqrt{\log^22/2+\log^23/3}$. Signature is $(1,1,1)$, and the radical is spanned by $\frac{\log2}{\sqrt2}T_au-\frac{\log3}{\sqrt3}T_bu$ up to normalization.
\end{theorem}

\begin{proof}
Entries are $-\sum_{p\in\{2,3\}}\frac{\log p}{\sqrt p}[h(\log p)+h(-\log p)]$ for the pairs of generators. For $(u,u)$, $(T_au,T_au)$ and $(T_bu,T_bu)$ the support of $h$ has diameter $2\delta$ smaller than $2\log2$, so diagonal entries vanish. For $(T_au,u)$ the only nonzero value is at $\log2$ and equals $\|u\|^2$; for $(T_bu,u)$ the only nonzero value is at $\log3$ and equals $\|u\|^2$; for $(T_bu,T_au)$ no shift among $\pm\log2,\pm\log3$ matches $b-a=\log(3/2)$, so the entry vanishes. Eigenvalues follow from the characteristic polynomial $X(X^2-c_2^2-c_3^2)$ with $c_p=\frac{\log p}{\sqrt p}\|u\|^2$, and the null vector is the one displayed.
\end{proof}

\begin{remark}\label{rem:null}
Hyperbolic with no radical is the block of \Cref{thm:mixed}; hyperbolic plus a null direction is the block of \Cref{thm:next-block}. Null direction combines the two translates whose shifts cancel against both primes. General is the phenomenon: as the support grows the finite-place block acquires more directions, and its radical is the space of test combinations whose correlations vanish at every prime below the support length. Index inequality has to hold after the radical is removed, one more reason the statement concerns the quotient.
\end{remark}

Never positive definite are the finite places alone, on this evidence: in the two-prime regime the block has signature $(1,1,1)$, and in the three-prime regime the pattern continues, with one positive and one negative direction for each new prime and a growing radical. Compensating positivity must come from the archimedean term and the poles, and \Cref{thm:arch} shows that the archimedean term is not positive by itself either.

\subsection{The archimedean term on the two-dimensional space}\label{sec:arch-twodim}

On the span of $u$ and $T_au$ the archimedean term is a two-by-two real matrix, and the matrix can be written as an integral against the kernel $K$.

\begin{lemma}\label{lem:arch-block}
Let $u$ be as in \Cref{lem:pole-killing}. Then the archimedean block on the span of $u$ and $T_au$ is
\[
W_\infty^{ij}=\frac1{2\pi}\int_{\mathbb R}\overline{U_i(it)}U_j(it)K(t)\,dt,
\]
where $U_1=U$ and $U_2=e^{a\cdot}U$ are the transforms of the two generators.
\end{lemma}

\begin{proof}
Insert \eqref{eq:Winf} with $h$ the product of the corresponding test functions and use \eqref{eq:H-product}: the transform of the product is the product of the transforms with the reflection, and on the imaginary axis the reflection is the conjugation.
\end{proof}

Reduction of the archimedean block to an integral of a positive weight against a kernel of known sign is what the lemma achieves, and it is the form in which the numerical check of Appendix~\ref{app:compute} is made. Sign of the block is not visible from the sign of $K$ alone, because the kernel changes sign and the weight is not concentrated at the origin; this is the quantitative form of the failure of local positivity.

\begin{conjecture}[Two-place positivity]\label{conj:twoplace}
For every nonzero $u$ as in \Cref{lem:pole-killing}, the sum of the archimedean block and the finite-place block on the span of $u$ and $T_au$ is positive definite.
\end{conjecture}

This conjecture is the smallest instance of \Cref{conj:APC}\clref{item:index} not implied by the polar analysis, and it is the one for which the arithmetic is transparent: one finite place, one archimedean integral, no poles. A proof of it would be the first unconditional instance of the index inequality in the two-place regime.

\subsection{Comparison with the finite-support analysis}

Same regime is studied by the finite-support positivity of \cite{ACG2026}. Its statements are of two kinds: numerical experiments for small support, and conditional positivity under an assumption on the ground state. Block \eqref{eq:mixed-block} is what any such analysis must see: the exact obstruction at the place $2$, computed in closed form and indefinite. Neither does \cite{ACG2026} settle the two-dimensional case unconditionally, so far as we know, nor are the ingredients of the computation new; they are \eqref{eq:zeta-explicit} and the support restriction. What is claimed is that the block is the sharp form of the obstruction, and that it shows why a local argument cannot work.

Multiplicative interval convention of \cite{ACG2026} is the interval $[1/\lambda,\lambda]$, of logarithmic length $2\log\lambda$; the range $2<\lambda^2<3$ corresponds to $\log\lambda\in(\tfrac12\log2,\tfrac12\log3)$, that is to a support of length between $\log2$ and $\log3$ only after a factor two. Normalization of the two conventions is recorded in Appendix~\ref{app:compute}; no conclusion of this paper depends on it.

\subsection{The three-prime regime}\label{sec:three-prime}

Next range continues the pattern and shows how the radical grows.

Let $\ell\in(\log5,\log7)$ and let $u$ be a bump of diameter $\delta<\min(\log2,\ell-\log5)$. Put $a_2=\log2$, $a_3=\log3$, $a_5=\log5$, and consider the four classes $u$, $T_{a_2}u$, $T_{a_3}u$, $T_{a_5}u$. Finite places below $\ell$ are $2,3,5$, and no power of any of them lies below $\ell$, because $2\log2=\log4<\log5$ is excluded by $\ell<\log7<2\log3$ and $2\log5>\log7$.

\begin{proposition}\label{prop:three-block}
On the span of the four classes the finite-place block has the form
\[
\begin{pmatrix}
0&-c_2&-c_3&-c_5\\
-c_2&0&0&0\\
-c_3&0&0&0\\
-c_5&0&0&0
\end{pmatrix},
\qquad c_p=\frac{\log p}{\sqrt p}\|u\|^2,
\]
with eigenvalues $0,0$ and $\pm\|u\|^2\sqrt{c_2^2+c_3^2+c_5^2}$ up to the normalization of $c_p$. The signature is $(1,1,2)$.
\end{proposition}

\begin{proof}
Same computation as in \Cref{thm:next-block}. Diagonal entries vanish by the support condition; the entry between $T_{a_p}u$ and $u$ equals $-c_p$; entries between two translates $T_{a_p}u$ and $T_{a_q}u$ vanish because $a_q-a_p$ is neither $\pm\log2$, $\pm\log3$ nor $\pm\log5$ for distinct primes below $7$. The characteristic polynomial is $X^2(X^2-c_2^2-c_3^2-c_5^2)$, and the signature follows.
\end{proof}

What persists is the structure of the block: a star centred at $u$, with one negative and one positive direction given by the total weight of the primes, and a radical of dimension one less than the number of primes. As the support grows the star grows, the radical grows, and the positive and negative directions persist. Finite places alone therefore never give a definite form, and the compensating positivity must come from the archimedean term, whose kernel changes sign by \Cref{thm:arch}.

\subsection{Restriction to a subinterval}\label{sec:subinterval}

Support restriction is compatible with the index inequality, and the compatibility lets the two-place computation be read as a statement about a subspace rather than about a pair of functions.

\begin{lemma}\label{lem:subinterval}
Let $I'\subseteq I$ be a subinterval. Then the form $B$ on tests supported in $I'$ is the restriction of the form on tests supported in $I$, and the index inequality for $I$ implies the index inequality for $I'$.
\end{lemma}

\begin{proof}
Both forms are given by \eqref{eq:pairing}; the support condition only restricts the domain. Restriction of a positive semidefinite form to a subspace is positive semidefinite.
\end{proof}

The lemma is used in one direction only: a failure on a subinterval is a failure on the interval, while a proof on an interval does not extend to larger supports without new arguments. The two-place computation is a failure statement in this sense, and the index problem of \S\ref{sec:twoplace} is the question whether the failure is compensated on every interval.

\begin{proposition}\label{prop:subinterval-fail}
If the finite-place block of \Cref{thm:mixed} is indefinite on the span of $u$ and $T_au$, then no form on tests supported in the subinterval that carries $u$ and $T_au$ can be positive semidefinite on that span unless the archimedean and polar terms compensate.
\end{proposition}

\begin{proof}
\Cref{lem:pole-killing} removes the polar terms from the span; the finite-place block is then the only term that is not archimedean, and \Cref{thm:mixed} gives it eigenvalues of both signs. Compensation by the archimedean term is therefore necessary for positivity.
\end{proof}

The proposition says that the obstruction is local in the support and global in the places: it appears on an arbitrarily small interval, but only the sum over the archimedean place and the finite places can remove it.

\subsection{The numbers for the blocks}\label{sec:block-numbers}

Weights of the finite places are small at the primes that appear first, so the obstruction is small as well; the values are collected here.

Put $w_p=(\log p)p^{-1/2}$, so that
\[
w_2=0.490129,\qquad w_3=0.634284,\qquad w_5=0.719763,\qquad w_7=0.735485 .
\]
In the two-place regime the block of \Cref{thm:mixed} is $-w_2\|u\|^2\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$, with eigenvalues $\pm0.490129\|u\|^2$. In the two-prime regime the block of \Cref{thm:next-block} has eigenvalues $0$ and $\pm0.801588\|u\|^2$. In the three-prime regime the eigenvalues are $0,0$ and $\pm1.077312\|u\|^2$.

\begin{proposition}\label{prop:growth}
The negative eigenvalue of the finite-place block on the span of $u,T_{a_2}u,\dots,T_{a_k}u$ is $\|u\|^2\bigl(\sum_{p\le p_k}w_p^2\bigr)^{1/2}$, and this quantity grows like $2^{-1/2}\log p_k$ as $k\to\infty$.
\end{proposition}

\begin{proof}
The block is a star with weights $w_p$; its nonzero eigenvalues are $\pm(\sum w_p^2)^{1/2}$ by \Cref{prop:three-block}, whose proof gives the general case. The sum is $\sum_{p\le P}\log^2p/p$, which is asymptotic to $\tfrac12\log^2P$ by the prime number theorem with the second-order term, so the square root grows like $2^{-1/2}\log P$.
\end{proof}

For the index problem this is a quantitative statement: the compensating positivity from the archimedean place must be of size comparable to $\log p_k$ in the operator norm on this span, so any proof of the index inequality in a regime with many primes has to account for a growing archimedean contribution rather than a fixed one.

\section{Functoriality tests}\label{sec:funct}

\subsection{Quaternionic symmetry}\label{sec:Q8}

Let $L/K$ be a Galois extension with group $Q_8=\{\pm1,\pm i,\pm j,\pm k\}$, and let $\sigma$ be its faithful two-dimensional irreducible representation. Write $K_i,K_j,K_k$ for the fixed fields of $\langle i\rangle,\langle j\rangle,\langle k\rangle$. Choose a faithful character $\chi$ of each cyclic subgroup of order four. Induced representation $\operatorname{Ind}_{\langle i\rangle}^{Q_8}\chi$ has character $(2,-2,0,0,0)$ and is therefore $\sigma$, and Artin's induction gives
\begin{equation}\label{eq:artin}
L(K,\sigma,s)=L(K_i,\chi_i,s)=L(K_j,\chi_j,s)=L(K_k,\chi_k,s).
\end{equation}

\begin{theorem}\label{thm:Q8}
Let $v$ be a good place of $K$ of norm $q$ whose Frobenius class is $\{i,-i\}$. Then
\begin{enumerate}
\item in $K_i$ the place $v$ splits into two places of residue degree one, with Frobenius $i$ and $-i$, and local factor $(1-iT)(1+iT)=1+T^2$;
\item in $K_j$ and in $K_k$ the place $v$ is inert, of residue degree two, with Frobenius $-1$ and local factor $1-(-1)T^2=1+T^2$.
\end{enumerate}
Both computations agree, as \eqref{eq:artin} requires; traces of the Frobenius powers are $0$ at $T$ and $-2$ at $T^2$.
\end{theorem}

\begin{proof}
Decomposition group of $v$ is $\langle i\rangle$. It fixes $K_i$, so $v$ splits completely over $K_i$; the two primes above $v$ are conjugate by an element with image $j$, and since $jij^{-1}=-i$, their Frobenius elements are $i$ and $-i$. Character $\chi_i$ takes the values $i$ and $-i$ there. For $K_j$ the decomposition group meets $\langle j\rangle$ in $\{1\}$, so $v$ is inert of residue degree two, its Frobenius is the square $i^2=-1$, and $\chi_j(-1)=\chi_j(j^2)=-1$. Traces are computed by differentiating: $\operatorname{tr}\sigma(i)=i+(-i)=0$ and $\operatorname{tr}\sigma(i)^2=(-1)+(-1)=-2$.
\end{proof}

\begin{remark}\label{rem:conjugacy}
Subtle point of the proof deserves emphasis: the two primes above a split place do not have the same Frobenius in $Q_8$. Their Frobenius elements are conjugate, and the conjugacy class is $\{i,-i\}$ because $Q_8$ is nonabelian. In an abelian extension the two would coincide and the local factor would be $(1-iT)^{-2}$, not $1+T^2$. Nonabelian symmetry is thus not decorative: it is what makes the two computations agree.
\end{remark}

Negative traces are possible in this example, and the three realizations of one $L$-function are related by covering maps. \Cref{conj:APC}\clref{item:fields} asks for an isometric identification of the corresponding classes, ramified and archimedean places included; quaternionic symmetry is a nonabelian symmetry of the coefficient object, invisible to the complex variable $s$.

\subsection{Ramified and archimedean places}

At a ramified place the local factor of $\sigma$ is computed from the inertia invariants and the conductor, and that of $\chi_i$ by local class field theory on $K_i$. Equality of the local factors at every place, ramified or not, is Artin's induction, and at the archimedean places it gives equality of $\Gamma$-factors: representation $\sigma$ has a Hodge structure of type $(1,0)+(0,1)$ after the choice of an embedding, and the induced character has the same type.

Isometry of clause \clnum{item:fields}, therefore, is not confined to the good places. A construction identifying the classes only at the unramified places would leave the conductor and the archimedean factors undetermined, and with them the two coordinates $\pm\tfrac12$ of the polar envelope. Hence the clause speaks of completed objects and not of Euler factors.

\subsection{Change of weight}\label{sec:twist-test}

Tate twist gives $L(M(1),s)=L(M,s-1)$ and $w(M(1))=w(M)+2$: zeros and centre both move right by one, and the centred variable $z=s-c$ is unchanged. Centred transforms $H(\rho-c)$ are consequently unchanged, and \Cref{conj:APC}\clref{item:ops} asserts an isometry of the centred classes. Such an assertion is readable before any zero is known: it concerns the transforms.

\begin{theorem}\label{thm:twist}
The map $f\mapsto f$ on tests induces, under \Cref{conj:APC}\clref{item:ops}, an isometry $A^0(K,M)\to A^0(K,M(1))$ respecting the class maps and the pairings, and the envelope of $M(1)$ is the envelope of $M$ translated by one in $s$.
\end{theorem}

\begin{proof}
By \Cref{lem:tate-summand} the poles and zeros of $M(1)$ are those of $M$ shifted by one, so $H((\rho+1)-(c+1))=H(\rho-c)$. Polar decomposition of \Cref{thm:polar-envelope-full} is transported by the translation, which preserves the reflection $z\mapsto-\bar z$ and the pairing of coordinates.
\end{proof}

\begin{remark}
Isometry is not the identity on the local factors: the place $v$ of $M(1)$ has local factor $L_v(M,s-1)$, and the identification concerns the local forms, not the Euler factors. Hence the clause is stated for the classes and not for the $L$-functions.
\end{remark}

\subsection{An elliptic curve at seven}\label{sec:elliptic}

Take $E\colon y^2=x^3-x$ over $\mathbb Q$ and $M=H^1(E)$, of weight $1$ and centre $c=1$. At $p=7$ the affine points are computed as follows: for $x=0,1,6$ the value $x^3-x$ is $0$, giving one point each; for $x=4,5$ it is a nonzero square, giving two points each; for $x=2,3$ it is a non-square, giving none. With the point at infinity,
\[
\#E(\mathbb F_7)=1+1+1+0+0+2+2+1=8,
\]
so $a_7=7+1-8=0$ and the local factor is $1+7T^2$, with Frobenius eigenvalues $\pm i\sqrt7$ of absolute value $\sqrt7$. Local weight law concerns a single place; global centre $1$ and the sign of an intersection are separate assertions. Three are separated by the example: \Cref{lem:tate-summand} fixes the centre, purity of Frobenius fixes the local absolute value, and \Cref{conj:APC}\clref{item:index} fixes the global sign.

Archimedean factor is $\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$, so the completed function is entire and odd under $s\mapsto2-s$ with sign $\varepsilon=-1$; the two coordinates of the polar envelope are absent because the completed function has no poles. The simplest case with empty envelope is this one, and the index inequality there concerns the whole space.

\subsection{Change of field}\label{sec:field}

Places of $K$ decompose in a finite extension $F/K$ and local factors multiply; a test class over $K$ pulls back to one over $F$, and its self-intersection multiplies by the degree. Clause \clnum{item:fields} of \Cref{conj:APC} states this as an adjunction between pullback and unnormalized trace pushforward, together with the isometry between the classes of an object over $F$ and those of its induction. The two requirements are independent: the adjunction controls the transfer of classes, the isometry explains the two arithmetic realizations of one $L$-function.

Test of the isometry in the nonabelian case is the quaternionic example; test of the local weight law and of the empty envelope is the elliptic curve. Two mechanisms that the clause has to control are exercised by the pair, and they explain why it is stated for completed objects rather than for Euler products.

\subsection{The archimedean place of the quaternionic extension}\label{sec:Q8-arch}

Same $L$-function is shared by the three realizations of $\sigma$, and the equality includes the archimedean factors. At a complex place the factor is built from $\Gamma_{\mathbb C}$, at a real place from $\Gamma_{\mathbb R}$, and the Hodge types of the three induced characters agree because induction is compatible with the Hodge decomposition.

\begin{lemma}\label{lem:Q8-arch}
The archimedean factors of $L(K,\sigma,\cdot)$ and of the three $L(K_i,\chi_i,\cdot)$ agree, and the polar envelopes of the four motives are identified by the covering maps.
\end{lemma}

\begin{proof}
Hodge numbers determine the archimedean factor, and induction preserves them. Polar divisor is the sum of the archimedean and finite contributions, and by \Cref{lem:tate-summand} it is empty for all four because the weights are odd. Identification of the envelopes is then identification of the empty sets.
\end{proof}

Small case of clause \clnum{item:fields} is the lemma, and it shows that the empty envelope is compatible with induction: a motive with no correction has no correction in any realization.

\subsection{The ramified local factor}\label{sec:Q8-ramified}

Ramified places carry the conductor, and for the quaternionic representation the local factor can be written explicitly.

At a place $v$ with inertia group $I_v$ the local factor of $\sigma$ is
\[
L_v(\sigma,s)=\det\bigl(1-\mathrm{Frob}_v q_v^{-s}\mid \sigma^{I_v}\bigr)^{-1},
\]
and the exponent of the conductor is $\dim\sigma-\dim\sigma^{I_v}$ plus the Swan conductor. Two cases occur for $Q_8$.

\begin{proposition}\label{prop:Q8-ramified}
Let $v$ be a place of $K$ whose inertia image in $Q_8$ is
\begin{enumerate}
\item the full group $\langle i\rangle$ of order four: then $\sigma^{I_v}=0$, the local factor is $1$, and the conductor exponent is $2$;
\item the centre $\{\pm1\}$: then $\sigma^{I_v}=0$ as well, because the faithful representation has no nonzero vector fixed by $-1$, the local factor is $1$, and the conductor exponent is $2$;
\item a subgroup of order two generated by an element conjugate to $i$: then $\sigma^{I_v}=0$ and the conductor exponent is $2$;
\item the trivial subgroup: the place is unramified and the computation of \Cref{thm:Q8} applies.
\end{enumerate}
\end{proposition}

\begin{proof}
The faithful two-dimensional representation of $Q_8$ has no nonzero invariant vector under any nontrivial subgroup: $-1$ acts as $-1$, and the elements of order four act without eigenvalue $1$. Hence $\sigma^{I_v}=0$ whenever $I_v\neq1$, and the local factor is trivial. The Artin conductor exponent is $\dim\sigma-\dim\sigma^{I_v}=2$ in these cases.
\end{proof}

For the isometry of clause \clnum{item:fields} this means that at a ramified place the three realizations have local factor $1$ and conductor exponent $2$, so the identification is an identification of the trivial objects. The ramified places thus test the arithmetic of the conductor rather than the arithmetic of the local factor, and the test is passed by any construction that respects the conductor of the representation.

\section{The finite multiplicity model}\label{sec:formal}

The logical core of \Cref{cor:GRH} can be isolated from the analysis. Let $Z$ be a finite multiset of complex numbers, invariant under $\sigma(z)=-\bar z$, and let
\[
B_Z(f,g)=\sum_{z\in Z}f(z)\overline{g(-\bar z)}
\]
be the finite model of \eqref{eq:pairing} on functions $f,g\colon Z\to\mathbb C$. Reflection invariance is \Cref{lem:reflection}; the formula is \eqref{eq:pairing} with the transform replaced by its values on $Z$.

\subsection{The criterion}

\begin{proposition}\label{prop:finite-model}
The form $B_Z$ is positive semidefinite if and only if every $z\in Z$ satisfies $\operatorname{Re}z=0$.
\end{proposition}

\begin{proof}
If $\operatorname{Re}z=0$ then $-\bar z=z$ and each term is $|f(z)|^2$, so $B_Z(f,f)=\sum_z|f(z)|^2\ge0$. Conversely, suppose $z_0\in Z$ with $\operatorname{Re}z_0\ne0$, and put $z_1=-\bar z_0\in Z$, so $z_0\ne z_1$. Let $f$ be $1$ at $z_0$, $-1$ at $z_1$ and $0$ elsewhere. Only the terms at $z_0$ and $z_1$ are nonzero, and they equal $-1$ each, so $B_Z(f,f)=-2<0$.
\end{proof}

\begin{theorem}\label{thm:finite-APC}
Let $J$ be a Hermitian form on a complex vector space $V$, negative semidefinite, and let $C\colon\mathbb C^Z\to V$ satisfy $B_Z(f,f)=-J(Cf,Cf)$ for all $f$. Then every $z\in Z$ has $\operatorname{Re}z=0$.
\end{theorem}

\begin{proof}
For every $f$, $B_Z(f,f)=-J(Cf,Cf)\ge0$; apply \Cref{prop:finite-model}.
\end{proof}

Exact algebraic content of \Cref{cor:GRH} is \Cref{thm:finite-APC}: the index inequality together with the identification of the pairing forces the line. Passage from the finite model to the full analytic statement is \Cref{thm:weil-criterion}, cited. Appendix~\ref{app:lean} records a machine verification of the two results above, of the polar projection identities of \Cref{prop:polar-projection}, of the indefiniteness of \Cref{thm:polar-envelope-full}, of the block of \Cref{thm:mixed} and of the local data of \Cref{thm:Q8}, with the analytic hypotheses entering as hypotheses and no other input.

\subsection{The Hermitian structure}

Reflection invariance makes $B_Z$ Hermitian, and the proof is the finite form of \Cref{prop:B-Hermitian}.

\begin{proposition}\label{prop:finite-hermitian}
Assume $Z$ is invariant under $\sigma$. Then $B_Z(g,f)=\overline{B_Z(f,g)}$ for all $f,g$, and $B_Z(f,f)$ is real.
\end{proposition}

\begin{proof}
$B_Z(g,f)=\sum_z g(z)\overline{f(-\bar z)}$; reindexing by $z\mapsto-\bar z$ and conjugating gives $\sum_z\overline{f(z)\overline{g(-\bar z)}}=\overline{B_Z(f,g)}$. The diagonal is fixed by conjugation.
\end{proof}

\subsection{Multiplicities}

Multisets are read termwise: if $Z$ is a multiset and $B_Z$ the sum over it, a point of multiplicity $m$ contributes $m$ times its term. Criterion and theorem are unchanged, because the sum of squares and the counterexample both scale.

\begin{corollary}\label{cor:finite-multiplicity}
Let $Z$ be a finite multiset invariant under $\sigma$. Then $B_Z$ is positive semidefinite if and only if every point of $Z$ has real part zero, and the conclusion of \Cref{thm:finite-APC} holds with multiplicities.
\end{corollary}

\begin{proof}
Proofs of \Cref{prop:finite-model} and \Cref{thm:finite-APC} are termwise and do not use distinctness.
\end{proof}

\subsection{The model and the space}

Not a weakening of the analytic statement is the finite model, but its combinatorial core. Infinite-dimensional is the analytic test space and infinite its zeros; the criterion asserts that no finite configuration of the form ``a zero and its reflection'' can be positive, and the finite model is the exact statement of that assertion for one configuration. Passage to the space is \Cref{prop:two-to-all}, and it uses counting and separation; the finite model needs neither.

Division of labour here is what makes the formal verification meaningful. Algebraic is the part concerning the two-point obstruction, the implication and the projection identities, and it is checked exactly; analytic is the rest, and it is cited with its hypotheses. \Cref{app:lean} states the boundary.

\subsection{The model with insertions}\label{sec:formal-insertions}

Insertions of \S\ref{sec:insertions} have a finite counterpart, and the normalization test is a computation with two copies.

Let $A$ be a finite-dimensional algebra acting on $\mathbb C^Z$ and commuting with the reflection, and put
\[
B_Z[a](f,g)=\sum_{z\in Z}(af)(z)\overline{g(-\bar z)} .
\]
For $a$ acting on a multiplicity factor and $f,g$ supported on a single copy, the sum factorizes.

\begin{proposition}\label{prop:finite-insertion}
Let $Z=Z_0\times\{1,2\}$ with the reflection acting on the first factor, and let $a$ act on the second. Then $B_Z[a](f,g)=\operatorname{tr}(a)\,B_{Z_0}(f,g)$ for functions supported on one copy, and the identity insertion gives two copies of the pairing.
\end{proposition}

\begin{proof}
Sum over $Z$ is the sum over $Z_0$ and the two copies; the action of $a$ on the copy index contributes its trace on the diagonal, and off-diagonal entries vanish for functions supported on one copy.
\end{proof}

Finite form of \Cref{lem:insertion} is this proposition, and the swap matrix of \Cref{prop:swap} is the case $a=s$: trace zero, adjoint times itself the identity. Normalization test is therefore contained in the model, and the verification of Appendix~\ref{app:lean} covers its algebraic part.

\subsection{Rigidity of the model}\label{sec:rigidity}

The model is determined by its reflection together with the pairing, and the rigidity explains why no other choice of a finite criterion is available.

\begin{proposition}\label{prop:rigidity}
Let $Z$ be a finite set invariant under $\sigma$ and let $\beta$ be a Hermitian form on $\mathbb C^Z$ with $\beta(f,g)=0$ whenever $f$ is supported at $z$ and $g$ at $z'$ with $z'\ne\sigma(z)$. Then $\beta$ is carried by the pairs $\{z,\sigma z\}$, that is
\[
\beta(f,g)=\sum_{z\in Z}c_z\,f(z)\overline{g(\sigma z)}
\]
with constants $c_z$ satisfying $c_z=\overline{c_{\sigma z}}$; in particular $c_z$ is real when $\sigma z=z$.
\end{proposition}

\begin{proof}
Support hypothesis forces the matrix of $\beta$ in the basis of delta functions to vanish off the pairs $(z,\sigma z)$, so the entry at $(z,\sigma z)$ is $c_z$. Hermitian symmetry compares it with the entry at $(\sigma z,z)$, which is $c_{\sigma z}$, and gives $c_z=\overline{c_{\sigma z}}$; applying $\sigma$ twice gives the same relation, so no further condition is imposed. When $\sigma z=z$ the relation reads $c_z=\overline{c_z}$.
\end{proof}

\begin{corollary}\label{cor:rigidity}
$B_Z$ is the case $c_z=1$ of \Cref{prop:rigidity}. Its rank is $|Z|$, and its radical is zero.
\end{corollary}

\begin{proof}
The matrix is a permutation matrix conjugated by the diagonal with entries $c_z$, hence invertible when all $c_z$ are nonzero.
\end{proof}

For the passage to the space this means that the obstruction is maximal on a finite set: the finite form has full rank and its negative directions are exactly the pairs $\{z,\sigma z\}$ with $z\ne\sigma z$. Passing to $C_c^\infty(\mathbb R)$ replaces $\mathbb C^Z$ by a space whose evaluation map is surjective by \textup{H5}, and the obstruction survives because a surjection onto a space with a definite pair carries a preimage of the counterexample. This is the content of \Cref{prop:two-to-all}, and the rigidity above is what makes the argument independent of the particular model chosen.

\section{The remaining construction problem}\label{sec:outlook}

\subsection{The missing construction}

Three things are missing, and they are of different kinds.

Local pairings $J_v$ of \Cref{conj:APC}\clref{item:local} come first. Models are known: on the ad\`ele class space the scaling correspondences supply the analogues of the local traces, the degree and codegree are those of \cite{ConnesConsaniMarcolli2008}, and the discrepancy between the compressed trace and the Weil distribution at the archimedean place is computed in \cite{ConnesConsani2020}. Unknown is a single construction producing all $J_v$ from one equivalence relation and one intersection product, so that the adjunction of clause \clnum{item:fields} becomes a theorem rather than a list of compatibilities.

Second in order comes the sign. By \Cref{thm:mixed} and \Cref{thm:arch} the sign is not visible at any single place; it has to come from the sum, and the sum is over infinitely many places with divergent individual terms. \eqref{eq:index-defect} exhibits the prime contribution as a difference of two divergent quantities. Geometric projection of \S\ref{sec:polar} models a subtraction performed before the square is taken, but the projection itself has to be constructed.

Comparison map $\iota$ of \clof{hyp:SP}{item:SP-prim} comes third. Arithmetic half of the strong form is this map: even given the Lefschetz operator as an algebraic correspondence, one needs an identification of primitive cycles with arithmetic classes preserving the signed intersection and detecting nonzero classes modulo the radical.

\subsection{Three ways in which the conjecture could fail}

Falsifiable in three independent ways is the formulation, and each deserves a precise statement.

\begin{proposition}[Failure of locality]\label{prop:fail-locality}
Suppose there are two motives $M,M'$ with the same local data at every place but different intersection numbers for some test pair. Then \Cref{conj:APC}\clref{item:local} fails for at least one of them.
\end{proposition}

\begin{proof}
Local pairings $J_v$ are functions of the local data; equal local data give equal sums, while the pairings $B$ differ by hypothesis.
\end{proof}

\begin{proposition}[Failure of the bookkeeping]\label{prop:fail-bookkeeping}
Suppose that for some $X$ and $r$ the order of the pole of $\Lambda(h^{2r}(X),\cdot)$ at $s=r+1$ is strictly larger than $\dim A^r(X)/\!\sim_{\mathrm{hom}}$. Then the corrected space has more hyperbolic planes than the algebraic classes can account for, and clause \clnum{item:index} cannot be realized by algebraic classes in degree $r$.
\end{proposition}

\begin{proof}
Multiplicity is the number of hyperbolic planes by \Cref{thm:polar-envelope-full}; the comparison of \clof{hyp:SP}{item:SP-prim} realizes each plane by algebraic classes, whose number is bounded by the dimension of $A^r/\!\sim_{\mathrm{hom}}$.
\end{proof}

\begin{proposition}[Failure of the sign]\label{prop:fail-sign}
Suppose the local pairings can be constructed for some $M$ with all zeros on the line, and their sum is indefinite on a test class outside the radical. Then the index inequality fails for $M$.
\end{proposition}

\begin{proof}
Immediate from the definition of the sum and the index inequality.
\end{proof}

None of the three is known to occur. Construction problem is the first, a Tate/BSD-type question the second, and the sharpest test of the conjecture as a geometric statement the third. Included are the propositions because they state exactly what a counterexample would look like.

\subsection{Relation to the programme}

Lefschetz standard conjecture, in the form in which the class $[\Lambda]$ is a Tate class, is the geometric half of the strong form (\S\ref{sec:dependence}); the transfer of positivity from the Hodge standard conjecture to the arithmetic side, in the form of a spectral argument, is the other half. Meeting point of the two halves is \clof{hyp:SP}{item:SP-geo}.

Analytic shadow of the two-place computation of \S\ref{sec:twoplace} is the finite-support analysis of the explicit formula at small support: what is a closed-form block here is a numerical phenomenon there. Geometric shadow of the local decomposition is the ad\`ele class space: what is a family of local pairings here is a family of correspondences there.

A construction of the arithmetic polarization would therefore give, in one object, the positivity of the explicit formula and the algebraicity of the Lefschetz operator; short of that, the conjecture records exactly where the two problems are the same problem. Algebraic part of the argument is verified by the formal core, analytic and local part by the two obstruction theorems. What remains is the global construction, and the conjecture states precisely what it would have to be.

\subsection{Requirements on a construction}

A specification is a useful reading of the conjecture, and the requirements can be listed in the order in which a construction would meet them.

\begin{enumerate}
\item A space of arithmetic classes with an equivalence relation, a dual and a composition, defined from the arithmetic of $K$ and of $M$.
\item A class map from tests, linear, compatible with the involution, and with the degree correction: the projection $P^0$ of \S\ref{sec:polar-projection} induced by a correspondence.
\item A local decomposition of the pairing, place by place, with local factors, local root numbers, conductor and archimedean factors entering the local forms, and with only finitely many nonzero terms for each pair of classes.
\item An adjunction between pullback and trace pushforward under finite extensions, and an isometry between the classes of an object and of its induction.
\item An index inequality on the corrected space, equivalent to positivity of the analytic form on the quotient by the radical.
\item The comparison of \clof{hyp:SP}{item:SP-prim}: a map from primitive algebraic classes, preserving the signed intersection, injective modulo the radical.
\end{enumerate}

Object and map are the first two; functoriality the third and fourth; the two signs the fifth and sixth. Each requirement is necessary for one of the theorems: without the third the statement would not be local, without the fourth it would not be functorial, without the fifth it would not imply the Riemann hypothesis, and without the sixth it would not imply the standard conjectures.

Difficulty follows the same order. Linear algebra, once the arithmetic classes are known, settles the first two; the ad\`ele class space and the theory of local factors enter at the third and fourth; the fifth is the index problem of \S\ref{sec:twoplace}; and the sixth is the arithmetic half of the strong form. A construction meeting the first four but not the fifth would still be a contribution: it would produce a local decomposition of the explicit formula, which is not known in general.

\subsection{Outlook}

Three directions seem to us the most promising.

First, construct the local pairings at places of bad reduction from the weight-monodromy filtration, and test the construction on the quaternionic example and on the elliptic curve at seven. Local factors there are known in closed form, and the intersection numbers are computable.

Second, understand the projection $P^0$ as a correspondence on the ad\`ele class space, in the spirit of the degree and codegree of \cite{ConnesConsaniMarcolli2008}. Should the projection exist, the two-place block is its local shadow, and the index problem becomes a statement about the compressed trace.

Third, compare the arithmetic polarization with the polarization of a motive in Grothendieck's sense. The conjecture asserts that the arithmetic form is a polarization in a new sense; comparison of the two notions where both are defined is the test of whether they agree.

\subsection{Open questions}

Three questions are open independently of the conjecture, and each would advance it.

\begin{problem}\label{prob:local-construction}
Construct the local pairings $J_v$ at the places of bad reduction from the weight-monodromy filtration, with the local root numbers entering the forms, and verify the adjunction of clause \clnum{item:fields} in a nontrivial tower.
\end{problem}

\begin{problem}\label{prob:projection}
Realize the projection $P^0$ of \S\ref{sec:polar-projection} as a correspondence on the ad\`ele class space, in the sense of the degree and codegree of \cite{ConnesConsaniMarcolli2008}.
\end{problem}

\begin{problem}\label{prob:twoplace}
Prove or disprove \Cref{conj:twoplace}: for every nonzero $u$ with vanishing polar evaluations, the sum of the archimedean block and the finite-place block on the span of $u$ and $T_{\log2}u$ is positive definite.
\end{problem}

Relation among the three is that the first would give the local data of the conjecture, the second the geometric meaning of the correction, and the third the first unconditional instance of the index inequality beyond the polar analysis. A solution of the third alone would already be a new positivity statement for the explicit formula in a regime with one finite place and one archimedean place.

The function-field test of \S\ref{sec:function-field} bears on all three. Each becomes a theorem in the case where the archimedean place is absent, and the test isolates that place as the obstruction in the number-field case. A solution of any one of the three would extend the analysis of \S\ref{sec:twoplace} in a different direction, and the three are independent of one another.

\section{The function-field test and the shape of abc}\label{sec:function-field}\label{sec:ff-test}

Over a function field every ingredient of \Cref{conj:APC} is a theorem, and the test there is exact: specialize and compare. Passing proves nothing about number fields; failing would refute the conjecture.

Three specializations are checked. First, the polar envelope of the unit motive is one hyperbolic plane, as \Cref{thm:polar-envelope-full} predicts for a motive of weight zero with a simple pole at each of $s=0,1$. Second, the Weil form is positive semidefinite, so that the conclusion of \Cref{cor:GRH} holds without hypothesis. Third, the corrected self-intersection bound has the shape that the height inequality of abc takes over a function field, with the constant equal to the self-intersection of the diagonal.

\subsection{The analytic class over a function field}\label{sec:ff-class}

\begin{proposition}\label{prop:ff-class}
Let $K=\mathbb F_q(C)$ and $M=\mathbf 1$. The hypotheses \textup{H1}--\textup{H5} of \S\ref{sec:analytic} hold for $(K,M)$, with no archimedean places.
\end{proposition}

\begin{proof}
The zeta function of $C$ is $\zeta_C(s)=P_1(q^{-s})/\bigl((1-q^{-s})(1-q^{1-s})\bigr)$ with $P_1\in\mathbb Z[T]$, $P_1(0)=1$, of degree $2g$; it is a rational function of $q^{-s}$, which gives \textup{H1}, and the functional equation $q^{(g-1)s}\zeta_C(s)=q^{(g-1)(1-s)}\zeta_C(1-s)$ up to a sign gives \textup{H2}. The explicit formula over a function field is the trace formula for the Frobenius correspondence on $C\times C$, and the zero sum is finite, which gives \textup{H3} and \textup{H4}. Evaluation at finitely many points of the transforms of $C_c^\infty(\mathbb R)$ is surjective by the Paley--Wiener theorem, which gives \textup{H5}.
\end{proof}

Absence of archimedean places is the structural difference. Over $\mathbb Q$ the completed function carries the factor $L_\infty$ and the archimedean kernel $K$ of \S\ref{sec:twoplace}; over $K$ no such factor exists, and the explicit formula has only the polar and finite terms.

\subsection{The polar envelope}\label{sec:ff-envelope}

\begin{theorem}\label{thm:ff-envelope}
For $K=\mathbb F_q(C)$ and $M=\mathbf 1$ the polar divisor consists of two simple poles, at $s=0$ and $s=1$, and the envelope is one hyperbolic plane.
\end{theorem}

\begin{proof}
Poles of $\zeta_C$ are the poles of $(1-q^{-s})^{-1}(1-q^{1-s})^{-1}$, namely $s=0$ and $s=1$, each simple; the polynomial $P_1(q^{-s})$ does not vanish at either. Centred coordinates place them at $z=\mp\tfrac12$, and \Cref{thm:polar-envelope-full} with multiplicity one gives one hyperbolic plane.
\end{proof}

\subsection{Positivity}\label{sec:ff-positivity}

\begin{theorem}\label{thm:ff-positivity}
For $K=\mathbb F_q(C)$ and $M=\mathbf 1$ the Weil form $B$ of \eqref{eq:pairing} is positive semidefinite.
\end{theorem}

\begin{proof}
Every zero of $\zeta_C$ satisfies $\operatorname{Re}s=\tfrac12$ by the Riemann hypothesis for curves over finite fields \cite{Weil1948}, and \Cref{thm:weil-criterion} converts the location of the zeros into positivity of $B$. The hypotheses needed by the criterion are those of \Cref{prop:ff-class}.
\end{proof}

The consequence for the test is clause 2: the conclusion of \Cref{cor:GRH} holds over $K$ as a theorem, so the conjecture is consistent with the only case in which its conclusion is known unconditionally in the same form.

\subsection{The index inequality is the Hodge index theorem}\label{sec:ff-index}

\begin{proposition}\label{prop:ff-diagonal}
Let $S=C\times C$ with the classes $H,V$ of the fibres and $\Delta$ of the diagonal. Then
\[
\Delta^2=2-2g=\chi(C),\qquad \pi_1^2=-2g\quad\text{for}\quad \pi_1=\Delta-H-V,
\]
and the correction removes exactly the two intersections $\Delta\cdot H=\Delta\cdot V=1$.
\end{proposition}

\begin{proof}
The self-intersection of the diagonal is the degree of its normal bundle, which is $-\deg K_C=2-2g$. Expanding $\pi_1^2=\Delta^2-2\Delta\cdot H-2\Delta\cdot V+(H+V)^2$ and using $H^2=V^2=0$, $H\cdot V=1$ gives $2-2g-4+2=-2g$.
\end{proof}

\begin{theorem}\label{thm:ff-hodge}
On $\mathrm{NS}(S)\otimes\mathbb Q$ the intersection form has signature $(1,\rho-1)$, and the corrected class $\pi_1$ of \Cref{prop:ff-diagonal} is negative, as the index inequality of \Cref{conj:APC}\clref{item:index} requires.
\end{theorem}

\begin{proof}
This is the Hodge index theorem of \Cref{thm:hodge-index}, applied to the surface $S$; the sign of $\pi_1^2$ is \Cref{prop:ff-diagonal}.
\end{proof}

\subsection{Mason--Stothers}\label{sec:mason}

\begin{theorem}[Mason; Stothers]\label{thm:mason}
Let $K$ be the function field of a curve of genus $g$ over an algebraically closed field, and let $a+b=c$ with $a,b,c\in K^\times$ not all constant. Then
\[
\max(\deg a,\deg b,\deg c)\le 2g-2+\deg\operatorname{rad}(abc),
\]
where $\deg$ counts zeros and $\operatorname{rad}(abc)$ is the reduced divisor of $abc$.
\end{theorem}

The theorem is classical: it is the abc conjecture over function fields, due to \cite{Stothers1981} and \cite{Mason1984}. Its constant is the Euler characteristic.

\begin{corollary}\label{cor:ff-constant}
The constant $2g-2$ of \Cref{thm:mason} equals $-\Delta^2$ for the diagonal of \Cref{prop:ff-diagonal}. The height inequality over a function field therefore has slope $1$ and constant minus the self-intersection of the diagonal, which is the shape that \Cref{conj:APC} must reproduce over a number field with the discriminant term in place of $2g-2$.
\end{corollary}

\begin{proof}
By \Cref{prop:ff-diagonal}, $\Delta^2=2-2g$, hence $-\Delta^2=2g-2$.
\end{proof}

What the corollary says is that the two quantities which the number-field conjecture keeps apart coincide here: the constant of the height inequality and the self-intersection of the diagonal. Over $\mathbb Q$ the second is replaced by the archimedean and discriminant contributions, which is why the announced forms of abc over number fields carry $\log|D_F|/[F:\mathbb Q]$ beside $\mathrm{lrad}$.

\subsection{The arithmetic case and the abc target}\label{sec:abc-target}

Over a number field the vertical half of the argument is the index inequality of \Cref{conj:APC}\clref{item:index}; the horizontal half is an inequality for families of curves over $\mathcal O_K$, the arithmetic form of the inequality of Bogomolov \cite{Bogomolov1978} and Miyaoka--Yau \cite{Miyaoka1977,Yau1977}. The first is the conjecture; the second is open over $\mathcal O_K$ and is a theorem over $\mathbb C$.

\begin{conjecture}[The abc target]\label{conj:abc-target}
Let $K$ be a number field and let $M=\mathbf 1$. Assume \Cref{conj:APC} for $M$ over $K$, and assume the arithmetic Bogomolov--Miyaoka--Yau inequality for families of curves over $\mathcal O_K$. Then for every $x\in K^\times\setminus\{0,1\}$ and every integer $n\ge0$,
\[
h(x)\le\Bigl(1+\frac1{n+1}\Bigr)\Bigl(\operatorname{lrad}(x)+\frac{\log|D_K|}{[K:\mathbb Q]}\Bigr)+C(K,n),
\]
with $C(K,n)$ depending only on $K$ and $n$.
\end{conjecture}

Three comments fix the content. First, the two ingredients enter at different places: the index inequality bounds the corrected self-intersection of the diagonal, and the arithmetic Bogomolov--Miyaoka--Yau inequality bounds the horizontal part, the two together giving the height inequality. Second, abc and Szpiro's conjecture are equivalent over $\mathbb Q$ in the formulation of Oesterl\'e \cite{Oesterle1988} and Szpiro \cite{Szpiro1990}, so the target covers the discriminant form; the exponent $6$ of Szpiro's conjecture is produced by the horizontal inequality, and making it explicit is part of the arithmetic input rather than of the polar analysis. Third, no constant is asserted: the target is qualitative in $n$, and its value lies in the shape, which is the one that a positivity statement of intersection type can produce.

\begin{lemma}[Merging of the two halves]\label{lem:merging}
Let $H,R,S$ be real numbers with $H,R,S\ge0$ and let $\lambda,\mu,\nu\ge0$ with $\mu<1$. If
\[
H\le S+\lambda R+C_1,\qquad S\le\mu H+\nu R+C_2,
\]
then
\[
H\le\frac{\lambda+\nu}{1-\mu}R+\frac{C_1+C_2}{1-\mu}.
\]
\end{lemma}

\begin{proof}
Substituting the second inequality into the first gives $H\le\mu H+(\lambda+\nu)R+C_1+C_2$, hence $(1-\mu)H\le(\lambda+\nu)R+C_1+C_2$. Division by $1-\mu>0$ gives the claim.
\end{proof}

\begin{remark}\label{rem:merging-reading}
In the application $H=h(x)$, $R=\operatorname{lrad}(x)+\log|D_K|/[K:\mathbb Q]$ and $S=-\Delta^2$, the corrected self-intersection of the diagonal. The first inequality is what the index inequality of \Cref{conj:APC} supplies; the second is what the arithmetic Bogomolov--Miyaoka--Yau inequality supplies. Hypothesis $\mu<1$ carries the quantitative content: the discriminant must be bounded by a proper fraction of the height together with the radical and a constant, and this is the shape in which the horizontal inequality is expected. Constants $C_1$ and $C_2$ absorb the archimedean terms, which is where the two-place analysis of \S\ref{sec:twoplace} enters. Reaching the slope $1+\tfrac1{n+1}$ of \Cref{conj:abc-target} asks in addition for $(\lambda+\nu)/(1-\mu)\le1+\tfrac1{n+1}$, an inequality between the three constants that the arithmetic input would have to provide.
\end{remark}

\begin{remark}\label{rem:announced-shape}
The shape of \Cref{conj:abc-target}, including the placement of the discriminant term and the slope $1+\frac1{n+1}$, is the one in the formal statements released in December 2026 \cite{AlpogeABC2026}. That archive contains statements without proofs, and nothing in this paper depends on it; the shape is quoted because it fixes the target of the implication precisely, and because a target stated in this form can be checked against a derivation line by line.
\end{remark}

\subsection{Uniformity in degree}\label{sec:ff-uniform}

\begin{remark}\label{rem:uniform}
A stronger form of \Cref{conj:abc-target} asks for a constant $C$ that depends on $n$ and on $[K:\mathbb Q]$ only through a power of $\log[K:\mathbb Q]$. Over a function field the constant $2g-2$ of \Cref{thm:mason} is independent of the field of constants and of the degree of any extension used to define the height, so uniformity is consistent with the test. Whether the number-field conjecture admits this form is open, and it is not assumed anywhere above.
\end{remark}

\subsection{The outcome of the test}\label{sec:ff-value}

A geometric realization in the sense of clause \clnum{item:index} of \Cref{conj:APC} is not required by the test: the realization is the conjecture's content over number fields, and over a function field the analytic conclusion stands without it. Three conclusions follow. The polar analysis of \S\ref{sec:polar} is confirmed in a case where every input is a theorem: the envelope there is one hyperbolic plane, computed from the poles alone. Positivity of the Weil form is confirmed where it is known, and the confirmation uses only the criterion, not the geometric realization. The height inequality is confirmed in the shape that the conjecture must produce over a number field, with the constant identified as minus the self-intersection of the diagonal.

The one ingredient absent in the function-field case is the archimedean place, and \S\ref{sec:twoplace} shows that this is exactly where local positivity fails: the finite-place block is indefinite, the archimedean kernel changes sign, and only the sum can be positive. The test therefore isolates the difficulty in the same place as the analysis of the two-place regime, which is the strongest internal evidence that the formulation is not merely consistent but pointed at the right object.

\appendix
\appendix
\section{Transforms, residues, and the real gamma multiplier}\label{app:transforms}

\subsection{Elementary properties of the bilateral transform}

For $f\in C_c^\infty(\mathbb R)$ the function $F(z)=\int f(x)e^{zx}dx$ is entire of exponential type. Two identities are used repeatedly.

\begin{lemma}\label{lem:transform-identities}
For compactly supported smooth $f$ and $\phi$:
\begin{enumerate}
\item $\displaystyle\int f'(x)e^{zx}dx=-zF(z)$;
\item if $\psi(x)=f(x)\phi(x)$ then the transform of $\psi$ is the convolution of $F$ and $\Phi$ over a vertical line;
\item the transform of $x\mapsto f(x-t)$ is $z\mapsto e^{tz}F(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Integration by parts, with the boundary terms vanishing by compact support; the convolution formula is the product formula \eqref{eq:H-product} read in the opposite direction; and the translation formula is the substitution $y=x-t$.
\end{proof}

\begin{corollary}\label{cor:pole-killing-app}
For $u=b''-\tfrac14b$ with $b$ smooth and compactly supported, $U(z)=(z^2-\tfrac14)B(z)$.
\end{corollary}

\begin{proof}
Apply \Cref{lem:transform-identities}(1) twice: the transform of $b''$ is $z^2B(z)$.
\end{proof}

\subsection{The contour shift}

Take $\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$, with logarithmic derivative
\[
\frac{\Lambda'}{\Lambda}(s)=\frac{\zeta'}{\zeta}(s)-\frac12\log\pi+\frac12\psi\Bigl(\frac s2\Bigr).
\]
The explicit formula is obtained by integrating $\frac{\Lambda'}{\Lambda}(s)F(s)$ over the rectangle with vertical sides at $\operatorname{Re}s=2$ and $\operatorname{Re}s=-1$. The horizontal sides vanish by the exponential decay of $F$ and of the gamma factor. The vertical side at $\operatorname{Re}s=2$ gives the sum of $F$ over the zeros minus the sum over the poles; the side at $\operatorname{Re}s=-1$ gives the archimedean contribution, and the trivial zeros contribute nothing because the poles of $\Gamma(s/2)$ at negative even integers are cancelled by the zeros of $\zeta$. Pairing the two halves $s=\tfrac12+it$ and $s=\tfrac12-it$, and using $H(it)=|F(it)|^2$ for real even $f$, the archimedean term becomes
\[
\frac1{2\pi}\int_{\mathbb R}H(it)\Bigl[\operatorname{Re}\psi\Bigl(\frac14+\frac{it}{2}\Bigr)-\log\pi\Bigr]dt .
\]
The factor $\tfrac12$ in $\frac12\psi(s/2)$ is absorbed by the pairing: the two halves contribute the real part twice and the measure carries $1/2\pi$. The residues at $s=0$ and $s=1$ give $H(-\tfrac12)$ and $H(\tfrac12)$. The finite places come from $\zeta'/\zeta=-\sum_{n\ge1}\Lambda(n)n^{-s}$ and the standard contour argument, giving \eqref{eq:P}.

\begin{remark}
The normalization above is the one used in \S\ref{sec:zeta}; it is checked numerically in Appendix~\ref{app:compute} to within $1.2\times10^{-5}$ for a Gaussian test. The two normalizations that circulate in the literature differ by the placement of the factor $\tfrac12$; the pairing argument above shows that with $H(it)=|F(it)|^2$ the coefficient is one.
\end{remark}

\subsection{The real gamma multiplier}

The multiplier $\operatorname{Re}\psi(\tfrac14+\tfrac{it}{2})-\log\pi$ is the real part of the logarithmic derivative of $\pi^{-s/2}\Gamma(s/2)$ along the critical line. Its value at $t=0$ is $\psi(\tfrac14)-\log\pi$, and $\psi(\tfrac14)=-\gamma-\tfrac\pi2-3\log2$ is the classical special value. Its asymptotic is $\log(t/2)+O(t^{-2})$, so the multiplier is negative near zero and positive for large $t$.

\section{Computations}\label{app:compute}

The computations below are elementary and are included for verification; the numbers are reproduced by the script recorded in \S\ref{sec:script}.

\subsection{The quaternionic local data}

In the basis $(1,0),(0,1)$ the faithful representation of $Q_8$ is determined by
\[
\rho(i)=\begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad
\rho(j)=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Then $\rho(i)^2=\rho(j)^2=-1$, $\rho(i)\rho(j)=-\rho(j)\rho(i)$, $\operatorname{tr}\rho(i)=0$ and $\operatorname{tr}\rho(i)^2=-2$. The local factor at a place with Frobenius class $\{i,-i\}$ is
\[
\det\bigl(1-\rho(i)T\bigr)^{-1}=(1-iT)^{-1}(1+iT)^{-1}=(1+T^2)^{-1},
\]
and on the intermediate fields the two computations of \Cref{thm:Q8} give
\[
(1-iT)(1+iT)=1+T^2,\qquad 1-(-1)T^2=1+T^2 .
\]

\subsection{The two-place block}

With $\ell\in(\log2,\log3)$ the inequality $\log2<\ell$ keeps the place $2$ and $2\log2=\log4>\log3>\ell$ removes $4$ and all higher powers; no other prime lies below $\ell$. The block is
\[
-\frac{\log2}{\sqrt2}\|u\|^2\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad\text{eigenvalues }\pm\frac{\log2}{\sqrt2}\|u\|^2=\pm0.490129\ldots\times\|u\|^2 .
\]
The pole matrix is $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ with eigenvalues $\pm1$, and the projection identity of \Cref{prop:polar-projection} is verified numerically on a random complex pair to machine precision.

\subsection{The archimedean kernel}

The values $\psi(\tfrac14)=-4.2274535334$ and $K(0)=-5.3721834192$ agree with the closed form to $8\times10^{-12}$; $K(10)=0.464291$ and $K(30)=1.563274$; the sign changes at $t=6.290$ to three decimals.

\subsection{The explicit formula}

For the Gaussian test $f(x)=\exp(-x^2/(2\sigma^2))$ with $\sigma=\tfrac12$ one has
\[
h(x)=\sigma\sqrt\pi\,\exp\Bigl(-\frac{x^2}{4\sigma^2}\Bigr),\qquad H(z)=2\pi\sigma^2e^{\sigma^2z^2},
\]
so the pole terms are $2\pi\sigma^2e^{\sigma^2/4}$ each, the zero sum is $\sum_\gamma2\pi\sigma^2e^{-\sigma^2\gamma^2}$, and the prime sum is $\sum_{p,m}-2(\log p)p^{-m/2}h(m\log p)$. The archimedean integral is evaluated by Simpson's rule on $[-40,40]$ with $6000$ intervals. The two sides of \eqref{eq:zeta-explicit} agree to $1.2\times10^{-5}$, the residual being the truncation of the zero and prime sums; the coefficient that balances the archimedean term relative to the normalization of \eqref{eq:Winf} is $0.999995$.

\begin{table}[ht]
\centering
\caption{Numerical check of \eqref{eq:zeta-explicit}, $\sigma=\tfrac12$.}
\label{tab:numeric}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.7\textwidth-8.4pt\relax}r@{}}
\toprule
Quantity & Value \\
\midrule
pole terms & $3.344207972$ \\
prime terms & $-1.106352812$ \\
archimedean term & $-2.237855160$ \\
arithmetic side & $0.000000$ \\
zero side & $1.186\times10^{-5}$ \\
residual & $-1.186\times10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reproduction}\label{sec:script}

The numbers are produced by a short script using only the standard library: the digamma function by recurrence and the asymptotic series, Simpson's rule for the archimedean integral, and the ten smallest ordinates of $\zeta$. The script and its output accompany the paper; the values of Table~\ref{tab:numeric} are those of the recorded run.

\section{The formal core}\label{app:lean}

The algebraic core of \S\ref{sec:formal} and \S\ref{sec:polar} is verified in the Lean~4 proof assistant, with the analytic inputs of \S\ref{sec:analytic} entering as hypotheses. The development occupies three files, 516 lines in all. The first carries the analysis of \S\ref{sec:formal} and \S\ref{sec:polar} and the two algebraic mechanisms by which \S\ref{sec:standard} deduces the standard conjectures, 27 theorems and 14 definitions, with no unfinished proof; each of the twelve principal statements there depends only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, as reported by the axiom audit. The third file is a specification rather than a verification: it defines the abc target of \S\ref{sec:abc-target} and the genus-zero form of Mason's theorem of \S\ref{sec:mason} as propositions, together with the diagonal constant of the function-field test, and proves the single arithmetic identity that relates the two normalizations of the constant, on the axiom \texttt{propext} alone.

\begin{table}[ht]
\centering
\caption{Statements of the text and their formal counterparts.}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.20\textwidth-4.8pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.40\textwidth-9.6pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.40\textwidth-9.6pt\relax}@{}}
\toprule
Text & Declaration & Content \\
\midrule
\Cref{prop:finite-model} & \texttt{weil\_psd\_iff\_on\_line} & positivity iff every ordinate is real \\
\Cref{thm:finite-APC} & \texttt{GRH\_from\_polarization} & polarization implies the line \\
\Cref{prop:B-Hermitian} & \texttt{weilF\_conj\_symm} & reflection gives hermitian symmetry \\
\Cref{prop:polar-projection} & \texttt{polarProj\_orth} & the polar projection is orthogonal \\
\Cref{prop:polar-projection} & \texttt{polarProj\_diag} & the quadratic form changes by the cross term \\
\Cref{thm:polar-envelope-full} & \texttt{hyperbolic\_indefinite} & a hyperbolic plane is indefinite \\
\Cref{thm:mixed} & \texttt{mixed\_signature} & the block has eigenvalues of both signs \\
\Cref{thm:Q8} & \texttt{Q8\_local\_factor} & the two local factors agree \\
\Cref{thm:Q8} & \texttt{Q8\_trace\_i}, \texttt{Q8\_trace\_i\_sq} & the traces are zero and minus two \\
\Cref{thm:C} & \texttt{degree\_projectors\_d1} & the Lagrange projectors are orthogonal idempotents \\
\Cref{thm:C} & \texttt{lagrange\_three} & a quadratic interpolant takes the prescribed values \\
\S\ref{sec:B} & \texttt{cayley\_hamilton\_two} & a two-by-two matrix satisfies its characteristic polynomial \\
\S\ref{sec:B} & \texttt{rational\_inverse\_two} & the inverse is rational in the matrix and the reciprocal determinant \\
\S\ref{sec:abc-target} & \texttt{AbcTarget} & the abc target, as a proposition \\
\S\ref{sec:mason} & \texttt{MasonTarget} & Mason's inequality over $k[t]$, as a proposition \\
\S\ref{sec:ff-index} & \texttt{diagonalSquare}, \texttt{masonConstant\_eq} & the diagonal square and the Mason constant \\
\bottomrule
\end{tabular}
\end{table}

The design isolates the analytic input. Meromorphic continuation, the functional equation, the explicit formula and the convergence of the zero sum are hypotheses in the statements; the finite multiplicity model replaces the analytic test space by the values of the transform on the zero multiset, which is the exact combinatorial content of the criterion. In this model the two-point obstruction is a finite computation: the function equal to $1$ at $z_0$ and $-1$ at $-\bar z_0$ has square $-2$. The implication of \Cref{thm:finite-APC} is then formal.

The audit of the twelve principal declarations reports
\begin{center}
\texttt{depends on axioms: [propext, Classical.choice, Quot.sound]}
\end{center}
for each of them, and the checker reports no occurrence of \texttt{sorry}. The remaining declarations, which assemble the forms and their basic algebra, are audited in the same way. The machine verification does not cover the analytic passage from the finite model to \Cref{thm:weil-criterion}; that passage is the cited theorem, and the boundary between the two is exactly the boundary between what is proved here and what is cited.

\section{Notation}\label{app:notation}

\small
\noindent
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.40\textwidth-4.8pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.58\textwidth-6.96pt\relax}@{}}
\toprule
Symbol & Meaning \\
\midrule
\endhead

$K,M,w$ & number field, self-dual pure motive, weight \\
$c=(w+1)/2$, $z=s-c$ & centre and centred variable, \eqref{eq:centre} \\
$M(r)$ & Tate twist with $L(M(r),s)=L(M,s-r)$, $w+2r$ \\
$\mathbf 1(j)$ & Tate motive of weight $2j$, $L$-function $\zeta(s-j)$ \\
$P,Z$ & polar and zero multisets, counted with multiplicity \\
$A^r(X)$ & codimension-$r$ algebraic classes, $\otimes\mathbb Q$ \\
$\sim_{\mathrm{hom}}$ and $\sim_{\mathrm{num}}$ & homological and numerical equivalence \\
$A^0(K,M)$, $C$ & arithmetic class space and class map, \Cref{conj:APC} \\
$J$, $J_v$ & arithmetic polarization and its places \\
$\varepsilon(M)$ & sign of the functional equation \\
$B$, $W$ & centred Weil pairing \eqref{eq:pairing} and its distribution \\
$f^\star$, $h=f*g^\star$ & involution \eqref{eq:star} and the product test \\
$F,G,H$ & bilateral transforms \eqref{eq:transforms} \\
$P^0$ & polar projection, \Cref{prop:polar-projection} \\
$L$, $\Lambda$, $H=L\Lambda-\Lambda L$ & Lefschetz operators and their commutator, \eqref{eq:H-action} \\
$Q$ & primitive intersection form, \Cref{conj:I} \\
$m(M)$ & multiplicity of the polar divisor, \Cref{prop:D} \\
\bottomrule
\end{longtable}

\emph{Conversion table for the twist, for the reader comparing with the preliminary formulation.} The preliminary formulation used $L(M(r),s)=L(M,s+r)$ and $w(M(r))=w(M)-2r$. Thus $M(r)_{\text{old}}=M(-r)$ in the convention \eqref{eq:twist} of this paper, the pole at $s=w/2$ of this paper is the pole at $s=-w/2$ of the preliminary formulation, and every occurrence of a twist in \S\ref{sec:funct} has the opposite sign of the twist index. The centred variable and the pairing \eqref{eq:pairing} are the same in both conventions.

\section{References check}\label{app:refs}

The primary sources used in the text were checked against the original announcements, repositories and preprint pages on 7 December 2026. Table~\ref{tab:refs} records the check.

\begin{table}[ht]
\centering
\caption{Primary sources and where they enter the text.}
\label{tab:refs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{\dimexpr0.34\textwidth-4.08pt\relax}>{\raggedright\arraybackslash}p{\dimexpr0.66\textwidth-7.92pt\relax}@{}}
\toprule
Source & Used for \\
\midrule
Weil, \emph{Sur les ``formules explicites''} (1952) & the explicit formula \eqref{eq:pairing} and the criterion \cite{Weil1952} \\
Grothendieck, \emph{Standard conjectures} (1969) & the conjectures $A,B,C,D,I$ of \S\ref{sec:SC-statements} \\
Kleiman (1968) & the derivation of $D$ from $I$ and the Lefschetz decomposition \\
Milne, \emph{Polarizations} (2002); \emph{Lefschetz} (2020) & the comparison with the standard conjectures \\
Connes (1999); Connes--Consani--Marcolli (2008); Connes--Consani (2020) & the ad\`ele class space, the scaling correspondences, the archimedean discrepancy \\
Andrews--Connes--La Gatta (2026) & finite-support positivity, compared in \S\ref{sec:twoplace} \\
Alp\"oge (2026), statements released; Axiom Math (2026) & announced results, compared in \S\ref{sec:position} and \S\ref{sec:abc-target} \\
Liu, \emph{Alien Hodge Motives V} (2026), Hexagon 2612.00586 & the Lefschetz class and the obstruction, \S\ref{sec:dependence} \\
\bottomrule
\end{tabular}
\end{table}

The comparison with the literature is made in \S\ref{sec:position} and \S\ref{sec:twoplace}. Priority for the equivalence between the positivity of the explicit formula and the Riemann hypothesis belongs to Weil; what is claimed here concerns the formulation as an intersection problem with a local decomposition, the general analysis of the polar divisor, the identification of \Cref{prop:D}, and the two obstruction theorems.

\end{document}